\documentclass[11pt,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6in,textheight=9in,centering]{geometry}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{mathrsfs}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,
  urlcolor=blue!55!black,pdftitle={Two smooth summands for every large integer},
  pdfauthor={Will Howe, Grant Huffman, Jensen Kohlmeyer, Liam Kruer}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathcal P}
\newcommand{\SSS}{\mathcal S}
\newcommand{\BB}{\mathcal B}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ee}[1]{e\!\left(#1\right)}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}

\newcommand{\ip}[2]{\left\langle#1,#2\right\rangle}

\DeclareMathOperator{\Var}{Var}
\allowdisplaybreaks[2]
\title[Two smooth summands]{Two smooth summands for every large integer}
\author[W. Howe, G. Huffman, J. Kohlmeyer, and L. Kruer]{Will Howe, Grant Huffman, Jensen Kohlmeyer, and Liam Kruer}
\date{November 13, 2026}
\thanks{All authors contributed equally.}
\thanks{\raggedright Electronic addresses.
\mbox{\href{mailto:howew@purdue.edu}{\texttt{howew@purdue.edu}} (W.~Howe)},
\mbox{\href{mailto:huffma97@purdue.edu}{\texttt{huffma97@purdue.edu}} (G.~Huffman)},
\mbox{\href{mailto:jenwin@purdue.edu}{\texttt{jenwin@purdue.edu}} (J.~Kohlmeyer)}, and
\mbox{\href{mailto:kruerl@purdue.edu}{\texttt{kruerl@purdue.edu}} (L.~Kruer)}.}
\begin{document}
\begin{abstract}
For every $\varepsilon>0$, every sufficiently large integer $N$ is a sum
of two positive integers all of whose prime factors are at most
$N^\varepsilon$. We prove this smooth-summand conjecture of Erd\H{o}s
using weighted dilation graphs, a uniform character-energy estimate and
a positive marked principal term.
\end{abstract}
\maketitle

\section{The smooth-summand theorem}\label{sec:main-statement}

Erd\H{o}s asked whether every sufficiently large integer is a sum of two
positive integers whose prime factors are smaller than any prescribed
fixed power of that integer \cite[p.~272]{erdos}. We prove the following
form of this conjecture.

\begin{theorem}\label{thm:main}
For every $\varepsilon>0$ there is an integer $N_0(\varepsilon)$ such that
every integer $N\ge N_0(\varepsilon)$ admits positive integers $a,b$ with
\[
 N=a+b,\qquad
 p\mid ab\Longrightarrow p\le N^\varepsilon
 \quad\text{for every prime }p.
\]
\end{theorem}

For every fixed $\alpha>0$, applying the theorem with
$\varepsilon=1/(2\alpha)$ gives the strict bound $p<N^{1/\alpha}$ once
$N>1$. This is the original formulation. The threshold formulation in
\cite[p.~55]{erdos82} and the uniform formulation in
\cite[Problem~59]{green} are equivalent by absorbing the finitely many
initial targets into the smoothness threshold.

The proof uses the uniform Dirichlet zero-free half-plane theorem of
OpenAI \cite{qrh} and the weighted-dilation methods developed in
\cite{graphs}. The reflected shift in the argument is the target $-N$.
The prime-sum estimates, graph moment estimate and character-energy
estimates below retain uniformity in this shift and in the corresponding
moduli.

Throughout, a threshold may depend on fixed parameters chosen earlier in
the argument. Every assertion of uniformity specifies the data allowed
to vary after that threshold. We write $L=\log N$ when the target $N$ is
fixed.
\section{Reduction to rough targets}\label{sec:rough-reduction}

For a positive integer $a>1$, let $P^+(a)$ denote its largest prime factor,
and put $P^+(1)=1$. A positive integer is $y$-smooth if all its prime
divisors are at most $y$, and is $y$-rough if all its prime divisors are
greater than $y$. The integer $1$ satisfies both conditions.

\begin{lemma}\label{lem:smooth-target-split}
Let $y\ge1$. Every $y$-smooth integer $N\ge2$ is a sum of two positive
$y$-smooth integers.
\end{lemma}

\begin{proof}
Choose a prime divisor $p$ of $N$ and write $a=N/p$. Then
\[
 N=a+(p-1)a.
\]
Both summands are positive. Every prime divisor of $a$ divides $N$,
and every prime divisor of $p-1$ is at most $p-1<p\le y$.
Thus both summands are $y$-smooth.
\end{proof}

\begin{lemma}\label{lem:rough-reduction}
Suppose that for every fixed $0<\eta<1/4$ there is $R_0(\eta)$ such that
every $r\ge R_0(\eta)$ which is $r^\eta$-rough has a representation
\[
 r=u+v,\qquad u,v\ge1,\qquad P^+(uv)\le r^\eta.
\]
Then, for every fixed $\varepsilon>0$, every sufficiently large integer
$N$ is the sum of two positive $N^\varepsilon$-smooth integers.
\end{lemma}

\begin{proof}
Fix $\varepsilon>0$ and set
\[
 \eta=\min\{\varepsilon/2,1/8\}.
\]
Then $0<\eta<1/4$ and $\eta\le\varepsilon$. Take $N\ge2$ sufficiently
large that $N^\eta\ge R_0(\eta)$. Separate the prime factors of $N$ at
$N^\eta$, with multiplicity, by writing
\[
 d=\prod_{p\le N^\eta}p^{v_p(N)},\qquad r=N/d.
\]
Here $d$ is $N^\eta$-smooth, while every prime divisor of $r$ exceeds
$N^\eta$.

If $r=1$, then $N=d$ is $N^\eta$-smooth and
Lemma~\ref{lem:smooth-target-split} gives the required representation.
If $r>1$, choose a prime divisor $p$ of $r$. We have
\[
 r\ge p>N^\eta\ge R_0(\eta).
\]
Moreover, $r\le N$, so each prime divisor of $r$ exceeds
$N^\eta\ge r^\eta$. The hypothesis therefore gives positive integers
$u,v$ with $r=u+v$ and $P^+(uv)\le r^\eta$. Consequently
\[
 N=du+dv.
\]
Every prime divisor of either summand divides $d$, $u$, or $v$, and is
therefore at most $N^\eta\le N^\varepsilon$. This proves the claim.
\end{proof}
\section{Prime-sum estimates}
\label{ai:section}

Write $e(t)=\exp(2\pi i t)$. Dirichlet characters are extended to all
integers by zero on the nonunits of their modulus. The principal character
modulo $q$ is denoted by $\chi_0$. Every prime sum below contains all primes
in its displayed interval, with the lower endpoint excluded and the upper
endpoint included. All absolute constants may be increased from one
occurrence to the next.

\subsection{The classical prime number theorem with a smooth weight}

Let $\Lambda$ be the von Mangoldt function, and put
\[
 \psi(x)=\sum_{n\le x}\Lambda(n),\qquad
 \vartheta(x)=\sum_{p\le x}\log p.
\]
The classical prime number theorem gives absolute constants $C,c>0$ such
that, for sufficiently large $x$,
\begin{equation}\label{ai:strong-pnt}
 |\psi(x)-x|\le Cx\exp(-c\sqrt{\log x}).
\end{equation}
We use this form of the theorem from \cite{davenport}.
The same estimate holds with $\vartheta$ in place of $\psi$. Indeed,
Chebyshev's upper bound $\vartheta(t)\ll t$ gives
\[
 0\le\psi(x)-\vartheta(x)
   =\sum_{k\ge2}\vartheta(x^{1/k})\ll\sqrt x.
\]
Here the terms with $k\ge3$ are
$O(x^{1/3}\log(2x))$, which are $O(\sqrt x)$, and
$\sqrt x\le x\exp(-c\sqrt{\log x})$ once $x$ is sufficiently large.
Thus, after increasing $C$,
\begin{equation}\label{ai:theta-error}
 |\vartheta(x)-x|\le Cx\exp(-c\sqrt{\log x}).
\end{equation}

\begin{lemma}[Weighted prime replacement]\label{ai:weighted-pnt}
There are absolute constants $C,c>0$ and $a_0\ge e$ such that the
following holds. Let $a_0\le a\le b$, let $W\colon[a,b]\to\C$ be
continuously differentiable, and suppose $M\ge0$ and $|W(t)|\le M$ on $[a,b]$.
Then
\begin{align}
 \left|\sum_{a<p\le b}W(p)-\int_a^b\frac{W(t)}{\log t}\,dt\right|
 \le{}& Cb\exp(-c\sqrt{\log a})\notag\\
 &\quad\cdot\left(2M+\int_a^b|W'(t)|\,dt
                         +M\log(b/a)\right).
 \label{ai:weighted-pnt-bound}
\end{align}
The threshold $a_0$ is independent of $b$ and $W$.
\end{lemma}

\begin{proof}
Set $E(t)=\vartheta(t)-t$. Stieltjes integration by parts, with the
right-continuous function $\vartheta$, gives
\begin{align*}
 \sum_{a<p\le b}W(p)-\int_a^b\frac{W(t)}{\log t}\,dt
 ={}&\frac{W(b)E(b)}{\log b}-\frac{W(a)E(a)}{\log a}\\
 &-\int_a^b E(t)
     \left(\frac{W'(t)}{\log t}
               -\frac{W(t)}{t(\log t)^2}\right)\,dt.
\end{align*}
By \eqref{ai:theta-error}, throughout $[a,b]$ one has
$|E(t)|\le Cb\exp(-c\sqrt{\log a})$.
Since $\log a\ge1$, the two endpoint terms contribute at most $2M$
times this bound. The derivative terms contribute at most
\[
 \int_a^b|W'(t)|\,dt+M\int_a^b\frac{dt}{t}
   =\int_a^b|W'(t)|\,dt+M\log(b/a).
\]
This proves \eqref{ai:weighted-pnt-bound}, including $a=b$.
\end{proof}

\subsection{Uniform Dirichlet nonvanishing}

For $\operatorname{Re}s>1$, use the normalization
\[
 L(s,\chi)=\sum_{n\ge1}\frac{\chi(n)}{n^s}.
\]
The following zero-free theorem is due to OpenAI.

\begin{theorem}[OpenAI, \cite{qrh}, Theorem 1.1]\label{ai:zero-free}
For every positive modulus $q$ and every Dirichlet character $\chi$
modulo $q$, the continued function $L(s,\chi)$ has no zero in
$\operatorname{Re}s>7/8$. For the principal character its pole at $s=1$
is excluded from this assertion.
\end{theorem}

For a nonprincipal character put
\[
 \mathcal H(q,\tau)=1+\log\bigl((q+2)(|\tau|+3)\bigr).
\]

\begin{lemma}[Logarithmic derivative]\label{ai:log-derivative}
Uniformly over all positive moduli, nonprincipal characters, and complex
$s$ with $22/25\le\operatorname{Re}s\le2$,
\begin{equation}\label{ai:log-derivative-bound}
 \left|\frac{L'}{L}(s,\chi)\right|
   \ll\mathcal H(q,\operatorname{Im}s).
\end{equation}
\end{lemma}

\begin{proof}
The character sum over one complete period is zero. Hence
$A_\chi(x)=\sum_{n\le x}\chi(n)$ satisfies $|A_\chi(x)|\le q+1$.
Partial summation, followed by analytic continuation from
$\operatorname{Re}s>1$, gives
\[
 L(s,\chi)=s\int_1^\infty A_\chi(t)t^{-s-1}\,dt
 \qquad(\operatorname{Re}s>0).
\]
In particular,
\begin{equation}\label{ai:L-growth}
 |L(s,\chi)|\le2(q+1)|s|
 \qquad(\operatorname{Re}s\ge1/2).
\end{equation}

Fix $t\in\R$ and center a disk at $z_t=2+it$. Let
\[
 R_0=\frac98-\frac2{1600},\qquad
 R_1=\frac98-\frac3{1600},\qquad
 R_2=\frac98-\frac8{1600}=\frac{28}{25}.
\]
The disk of radius $R_0$ lies in the half-plane in
Theorem~\ref{ai:zero-free}. It therefore has a holomorphic logarithm
$G$ of $L(s,\chi)$. Normalize it at $z_t$ using the absolutely convergent
Euler logarithm
\[
 G(z_t)=\sum_p\sum_{k\ge1}\frac{\chi(p)^k}{k p^{kz_t}}.
\]
Its absolute value is bounded by $\log\zeta(2)$, independently of $q,t$.
On the disk of radius $R_1$, \eqref{ai:L-growth} gives
\[
 \operatorname{Re}G(s)=\log|L(s,\chi)|
 \le\log\bigl(4(q+2)(|t|+3)\bigr).
\]
Borel--Carath\'eodory on concentric intermediate disks and Cauchy's
estimate for the derivative now give
\[
 |G'(s)|\ll 1+\log\bigl((q+2)(|t|+3)\bigr)
 \qquad(|s-z_t|\le R_2).
\]
All radius gaps are positive absolute constants. The real segment
$22/25\le\operatorname{Re}s\le2$, $\operatorname{Im}s=t$, lies in this
last disk, and $G'=L'/L$. This proves the lemma.
\end{proof}

\subsection{Twisted prime sums}

\begin{lemma}[Smoothed and sharp twisted sums]\label{ai:twisted-prefix}
Let $q\ge1$, $\chi\ne\chi_0$ modulo $q$, and $\tau\in\R$.
For $x\ge1$,
\begin{equation}\label{ai:triangular-bound}
 \left|\sum_{n\le x}\Lambda(n)\chi(n)n^{i\tau}
                           \left(1-\frac nx\right)\right|
 \ll\mathcal H(q,\tau)x^{63/64}.
\end{equation}
For $x\ge2$,
\begin{equation}\label{ai:prime-log-bound}
 \left|\sum_{p\le x}\chi(p)p^{i\tau}\log p\right|
 \ll\mathcal H(q,\tau)x^{255/256}.
\end{equation}
Both constants are absolute.
\end{lemma}

\begin{proof}
Write $a_n=\Lambda(n)\chi(n)n^{i\tau}$ and
$T(x)=\sum_{n\le x}a_n(1-n/x)$.
For $\operatorname{Re}s>1$ the logarithmic derivative of the Euler
product gives
\[
 \sum_{n\ge1}\frac{a_n}{n^s}
       =-\frac{L'}{L}(s-i\tau,\chi).
\]
The triangular Perron kernel gives the absolutely convergent identity
\begin{equation}\label{ai:triangular-perron}
 T(x)=\frac1{2\pi i}\int_{3/2-i\infty}^{3/2+i\infty}
       -\frac{L'}{L}(s-i\tau,\chi)
                     \frac{x^s}{s(s+1)}\,ds.
\end{equation}
Indeed, the inverse integral for a single term is $(1-n/x)_+$.
Its value at $n=x$ is zero. Absolute convergence of the Dirichlet
series on the line $\operatorname{Re}s=3/2$ justifies termwise
integration.

Move the line in \eqref{ai:triangular-perron} to
$\sigma_0=63/64$. Theorem~\ref{ai:zero-free} and
$\chi\ne\chi_0$ make the integrand holomorphic throughout the intervening
strip. Lemma~\ref{ai:log-derivative} and
\[
 \mathcal H(q,t-\tau)
   \le\mathcal H(q,\tau)+\log(1+|t|)
\]
give the uniform majorant
\[
 \left|-\frac{L'}{L}(\sigma+it-i\tau,\chi)
                   \frac{x^{\sigma+it}}{(\sigma+it)(\sigma+1+it)}\right|
 \ll x^{3/2}\frac{\mathcal H(q,\tau)+\log(1+|t|)}{1+t^2}
 \quad(\sigma_0\le\sigma\le3/2).
\]
The horizontal integrals tend to zero and both vertical integrals
converge absolutely. On the new line, replace $x^{3/2}$ in this
majorant by $x^{63/64}$. Its integral is
$O(\mathcal H(q,\tau)x^{63/64})$, proving
\eqref{ai:triangular-bound}.

To remove the triangular weight, set
$h=\lceil x^{127/128}\rceil$. The exact identity
\[
 \frac{(x+h)T(x+h)-xT(x)}h
 =\sum_{n\le x}a_n+
   \sum_{x<n\le x+h}a_n\frac{x+h-n}{h}
\]
holds for every real $x\ge1$. Since $|a_n|\le\log n$,
$x^{127/128}\le h\le2x^{127/128}$ and $x+h\le3x$,
\eqref{ai:triangular-bound} yields
\begin{equation}\label{ai:sharp-mangoldt}
 \left|\sum_{n\le x}\Lambda(n)\chi(n)n^{i\tau}\right|
 \ll x^{127/128}\bigl(\mathcal H(q,\tau)+\log(3x)\bigr).
\end{equation}
The discarded higher prime powers contribute at most
\[
 \sum_{\substack{p^k\le x\\k\ge2}}\log p
       \ll\sqrt x\bigl(\log(2x)\bigr)^2.
\]
Using $\log(3x)\ll x^{1/256}$ and $\mathcal H(q,\tau)\ge1$ in
\eqref{ai:sharp-mangoldt} proves \eqref{ai:prime-log-bound}.
\end{proof}

\begin{lemma}[Uniform reciprocal prime intervals]\label{lem:twisted-primes}
There is an absolute constant $C>0$ such that, for every positive
integer $q$, every nonprincipal character $\chi$ modulo $q$, every
$\tau\in\R$, and all real $2\le a\le b$,
\begin{equation}\label{ai:reciprocal-bound}
 \left|\sum_{a<p\le b}\frac{\chi(p)p^{i\tau}}p\right|
 \le C\mathcal H(q,\tau)a^{-1/256}.
\end{equation}
The upper endpoint $b$ is unrestricted.
\end{lemma}

\begin{proof}
Let $A(t)=\sum_{p\le t}\chi(p)p^{i\tau}\log p$ and
$v(t)=1/(t\log t)$. Stieltjes integration by parts gives
\[
 \sum_{a<p\le b}\frac{\chi(p)p^{i\tau}}p
   =v(b)A(b)-v(a)A(a)-\int_a^b v'(t)A(t)\,dt.
\]
By \eqref{ai:prime-log-bound}, the two endpoint terms are bounded by
$C\mathcal H(q,\tau)a^{-1/256}$.
For $t\ge2$,
\[
 |v'(t)|=\frac{\log t+1}{t^2(\log t)^2}\ll t^{-2}.
\]
Thus the integral is bounded by
\[
 C\mathcal H(q,\tau)\int_a^\infty t^{-257/256}\,dt
     =256C\mathcal H(q,\tau)a^{-1/256}.
\]
The same right-continuous convention at both endpoints proves the
assertion when an endpoint is a prime, as well as when $a=b$.
\end{proof}

\begin{corollary}[The ranges used below]\label{ai:twisted-ranges}
Fix $\kappa>0$. For all sufficiently large $L$, uniformly for
\[
 q\le e^{2L},\qquad |\tau|\le e^{3L},\qquad
 e^{L^\kappa}\le a\le b,\qquad \chi\ne\chi_0\pmod q,
\]
one has
\begin{equation}\label{ai:exponential-prime-saving}
 \left|\sum_{a<p\le b}\frac{\chi(p)p^{i\tau}}p\right|
      \le\exp(-L^\kappa/512).
\end{equation}
Moreover,
\begin{equation}\label{ai:ordinary-prime-saving}
 \left|\sum_{a<p\le b}\chi(p)p^{i\tau}\right|
      \le2b\exp(-L^\kappa/512).
\end{equation}
For fixed $D_1,D_2,A>0$, the bound in
\eqref{ai:reciprocal-bound} is at most $L^{-A}$ when
$q\le L^{D_1}$, $|\tau|\le L^{D_2}$ and $a\ge e^{L^\kappa}$,
once the threshold in $L$ is increased.
\end{corollary}

\begin{proof}
For $L\ge1$ in the stated range,
$\mathcal H(q,\tau)\le C(1+L)$. Hence
\[
 C\mathcal H(q,\tau)a^{-1/256}
 \le C'(1+L)\exp(-L^\kappa/256)
 \le\exp(-L^\kappa/512)
\]
for sufficiently large $L$. This proves
\eqref{ai:exponential-prime-saving} uniformly in both endpoints.
Put $B(t)=\sum_{a<p\le t}\chi(p)p^{i\tau}/p$ for $a\le t\le b$.
A second partial summation gives
\[
 \sum_{a<p\le b}\chi(p)p^{i\tau}
      =bB(b)-\int_a^b B(t)\,dt.
\]
The uniform bound for $B(t)$ proves \eqref{ai:ordinary-prime-saving}.
The last assertion follows because a fixed polynomial in $L$ is
smaller than $\exp(L^\kappa/512)$ for sufficiently large $L$.
\end{proof}

In particular, let $h>0$, $R>0$, $j\in\Z$, and $2\le a_g\le b_g$.
Freezing positive prime labels with product $R$ in a logarithmic cell
restricts the remaining prime to the interval
\[
 \left(\max\{a_g,e^{(j-1)h}/R\},
       \min\{b_g,e^{jh}/R\}\right].
\]
If this interval is empty, its sum is zero. Otherwise
its lower endpoint is at least $a_g$, so
Lemma~\ref{lem:twisted-primes} gives the bound with $a_g^{-1/256}$.
Its constant and threshold are uniform in $j$ and $R$.
For two distinct primitive characters of conductor at most $Q_0$, their
quotient on the least common multiple of the conductors is nonprincipal
and has modulus at most $Q_0^2$. Thus the last assertion of
Corollary~\ref{ai:twisted-ranges} supplies the off-diagonal cell estimates
when $Q_0$ is bounded by a fixed power of $L$. The large-modulus estimates
\eqref{ai:exponential-prime-saving}--\eqref{ai:ordinary-prime-saving}
also give the uniform input for the reciprocal character energy in
Section~\ref{ce:section}.
\section{The invariant center and principal cancellation}
\label{pc:section}

Throughout this section, $0<\varepsilon<1/4$ and $0<d_0<1/2$ are fixed.
For a sufficiently large integer $N$ put
\begin{equation}\label{pc:parameters}
 \begin{gathered}
 L=\log N,\qquad y=\exp(\varepsilon L),\qquad Q=\exp(L^{d_0}),\\
 D_Q=\prod_{p\le Q}(1-p^{-1}),\qquad
 D_*=\exp\bigl(L^{d_0}(\log L)^2\bigr).
 \end{gathered}
\end{equation}
All accuracy exponents, frequency exponents and support constants in this
section are fixed as $N$ tends to infinity. Constants in the estimates may
depend on these fixed parameters.

For $n\ge1$ define its smooth and rough parts by
\[
 n^\flat=\prod_{p\le Q}p^{v_p(n)},\qquad
 n^\sharp=\prod_{p>Q}p^{v_p(n)},\qquad n=n^\flat n^\sharp.
\]
Thus $n^\flat$ is $Q$-smooth and every prime divisor of $n^\sharp$ exceeds
$Q$. We use the convention $P^+(1)=1$. Write
\[
 h_0(n)=\ind_{n=n^\sharp},\qquad
 f_y(n)=\ind_{P^+(n)\le y},\qquad
 b_0(a)=\mu(a)\ind_{P^+(a)\le Q}.
\]
The function $b_0$ is supported on the divisors of the product of the primes
at most $Q$. In particular,
\begin{equation}\label{pc:sieve-identities}
 h_0(n)=\sum_{a\mid n}b_0(a),\qquad
 D_Q=\sum_{a\ge1}\frac{b_0(a)}a.
\end{equation}

\subsection{Rough integers and reciprocal tails}

\begin{lemma}\label{pc:rough-count}
For every fixed $A>0$,
\begin{equation}\label{pc:smooth-tail}
 \sum_{\substack{a>D_*\\P^+(a)\le Q}}\frac1a\ll_A L^{-A}.
\end{equation}
If $R_Q(x)=\sum_{1\le n\le x}h_0(n)$, then, for $x\ge0$,
\begin{equation}\label{pc:rough-discrepancy}
 |R_Q(x)-D_Qx|
 \le \lceil D_*\rceil+1+
 x\sum_{\substack{a>D_*\\P^+(a)\le Q}}\frac1a.
\end{equation}
Consequently, for every fixed $\alpha>0$ and $A>0$,
\begin{equation}\label{pc:relative-discrepancy}
 \sup_{0\le x\le X}|R_Q(x)-D_Qx|\ll_{A,\alpha} XL^{-A}
 \qquad\bigl(X\ge e^{\alpha L}\bigr).
\end{equation}
Furthermore,
\begin{equation}\label{pc:harmonic-rough}
 H_Q(X):=\sum_{1\le m\le X}\frac{h_0(m)}m
 =D_Q\log X+O\bigl(L^{d_0}(\log L)^2\bigr)
 \qquad(1\le X\le e^{2L}).
\end{equation}
\end{lemma}

\begin{proof}
Set $\delta=1/\log Q=L^{-d_0}$. Rankin's inequality gives
\[
 \sum_{\substack{a>D_*\\P^+(a)\le Q}}\frac1a
 \le D_*^{-\delta}\prod_{p\le Q}(1-p^{-1+\delta})^{-1}.
\]
The shifted product is $O(\log Q)$. To see this, compare its logarithm
with that of $\prod_{p\le Q}(1-p^{-1})^{-1}$. The terms of degree one
are bounded by
\[
 \sum_{p\le Q}\frac{p^\delta-1}{p}
 \le e\delta\sum_{p\le Q}\frac{\log p}{p}\ll1,
\]
since $0\le\delta\log p\le1$. For large $N$, $\delta\le1/4$, and the
terms of degree at least two are bounded by a convergent series, uniformly
in $Q$. Mertens' formula therefore proves the assertion about the product.
As $D_*^{-\delta}=\exp(- (\log L)^2)$, this proves
\eqref{pc:smooth-tail}. We also obtain
\begin{equation}\label{pc:euler-mass}
 D_Q^{-1}\asymp\log Q=L^{d_0},\qquad
 \sum_{P^+(a)\le Q}\frac1a=D_Q^{-1}.
\end{equation}

For an integer $j\ge0$, \eqref{pc:sieve-identities} gives
\[
 R_Q(j)-D_Qj
 =\sum_{a\ge1}b_0(a)\bigl(\lfloor j/a\rfloor-j/a\bigr).
\]
For $a\le D_*$ bound each rounding error by one. There are at most
$\lceil D_*\rceil$ such positive integers. For $a>D_*$ use
$|\lfloor j/a\rfloor-j/a|\le j/a$, and then enlarge the absolute
coefficient sum to the sum over all $Q$-smooth integers. Replacing
$j$ by $\lfloor x\rfloor$ costs at most $D_Q\le1$. This proves
\eqref{pc:rough-discrepancy}.
Since $\log D_*=o(L)$, the quantity $D_*+2$ is smaller than
$e^{\alpha L}L^{-A}$ for every fixed $\alpha,A>0$ and sufficiently
large $N$. Increasing the accuracy in \eqref{pc:smooth-tail} proves
\eqref{pc:relative-discrepancy}.

Partial summation gives, for $X\ge1$,
\[
 H_Q(X)=\frac{R_Q(X)}X+\int_1^X\frac{R_Q(t)}{t^2}\,dt.
\]
Here $0\le R_Q(t)\le t$ and $0<D_Q\le1$, so
$|R_Q(t)-D_Qt|\le t$. On $1\le t\le D_*$ this contributes at most
$\log D_*$ to the integral of the discrepancy divided by $t^2$.
For $D_*\le t\le X\le e^{2L}$, use
\eqref{pc:rough-discrepancy} with the tail bounded by $L^{-3}$.
The two resulting contributions are $O(1)$ and
$O(L^{-3}\log X)=O(1)$. The endpoint $R_Q(X)/X$ is at most one.
The same argument with an empty second range covers $X<D_*$ and proves
\eqref{pc:harmonic-rough}.
\end{proof}

\subsection{The density and its point values}

Let $h(t)=1/t$ for $t\ge1$ and $h(t)=0$ otherwise.
Define $A_1=h$ and, recursively,
\[
 A_{k+1}(u)=\int_{\R}A_k(u-t)h(t)\,dt.
\]
Each such integral is over a bounded interval when $u$ is fixed.
Thus $A_k=h^{*k}$, with the right-continuous value at the jump of $A_1$.
Define also
\[
 I_k(u)=\int_{\substack{t_1,\ldots,t_k\ge1\\t_1+\cdots+t_k\le u}}
          \frac{dt_1\cdots dt_k}{t_1\cdots t_k},
 \qquad I_0(u)=\ind_{[0,\infty)}(u).
\]
Then $I_k(u)=\int_{-\infty}^u A_k(t)\,dt$ for $k\ge1$.
In particular,
\begin{equation}\label{pc:A-one}
 A_1(u)=\begin{cases}0,&u<1,\\1/u,&u\ge1.\end{cases}
\end{equation}
For $k\ge2$, eliminating the last variable gives the pointwise formula
\[
 A_k(u)=
 \int_{\substack{t_1,\ldots,t_{k-1}\ge1\\
                 t_1+\cdots+t_{k-1}\le u-1}}
 \frac{dt_1\cdots dt_{k-1}}
 {t_1\cdots t_{k-1}(u-t_1-\cdots-t_{k-1})}.
\]
The convolution identity and symmetry of these coordinates give
\begin{equation}\label{pc:simplex-recurrence}
 uA_k(u)=kI_{k-1}(u-1)\qquad(u>0).
\end{equation}
Indeed, set $t_k=u-\sum_{j<k}t_j$ in the preceding integral and
multiply by $u=\sum_jt_j$. Cancelling the factor $t_k$ gives
$I_{k-1}(u-1)$. Permuting the $k$ variables preserves the integration
domain and the coordinate measure, so the other $k-1$ summands have the
same value. Formula
\eqref{pc:A-one} gives the case $k=1$, including its endpoint value.
The functions $A_k$ vanish below $k$. They are bounded and of bounded
variation on every fixed interval $(-\infty,U]$. Indeed,
\eqref{pc:simplex-recurrence} expresses them, on $u\ge1$, as the product
of the bounded increasing function $kI_{k-1}(u-1)$ and $1/u$.
The convolutions $A_k$ are continuous for $k\ge2$. On any compact
$u$-interval one may truncate $h$ to a bounded, integrable function.
Continuity then follows from continuity of translations in $L^1$ and
the boundedness of the other convolution factor.

For $x>0$ define
\begin{equation}\label{pc:exact-density}
 g_0(x)=D_Q+
 \sum_{k\ge1}\frac{(-1)^k}{k!\log y}
 \sum_{m\ge1}\frac{h_0(m)}m
 A_k\!\left(\frac{\log(x/m)}{\log y}\right).
\end{equation}
Both sums are locally finite. A nonzero summand requires $y^km\le x$.
Thus $g_0$ is right-continuous at every positive point, with the value in
\eqref{pc:A-one} retained when $x=my$.

\begin{lemma}\label{pc:model-properties}
Uniformly on $e^{L/2}\le x\le e^{2L}$,
\begin{equation}\label{pc:dickman-approximation}
 \frac{g_0(x)}{D_Q}
 =\rho\!\left(\frac{\log x}{\log y}\right)
   +O_{\varepsilon,d_0}\bigl(L^{2d_0-1}(\log L)^2\bigr),
\end{equation}
where $\rho$ is the Dickman function. Moreover,
\begin{equation}\label{pc:model-variation}
 \Var_{[e^{L/2},e^{2L}]}(g_0/D_Q)\ll_{\varepsilon,d_0}1.
\end{equation}
For sufficiently large $N$, $g_0(x)/D_Q$ lies in $[0,1]$ throughout this
interval.
\end{lemma}

\begin{proof}
Put $\ell=\log y$ and $U=2/\varepsilon$, and choose a fixed integer
$K>U$. The bounded-variation norms of $A_1,\ldots,A_K$ on
$(-\infty,U]$ are constants depending only on $\varepsilon$.
Write $E_Q=C L^{d_0}(\log L)^2$, increasing $C$ so that $E_Q\ge1$ and the
error in \eqref{pc:harmonic-rough} is at most $E_Q$.

Apply Stieltjes partial summation to the harmonic cumulative function
$H_Q(t)$ and the kernel $A_k(u-\log t/\ell)$, where
$u=\log x/\ell\le U$. Its support in $t\ge1$ is bounded by $x$,
and its supremum and variation are bounded in terms of $\varepsilon$.
Replacing $H_Q(t)$ by $D_Q\log t$ therefore gives
\begin{equation}\label{pc:harmonic-kernel}
 \sum_{m\ge1}\frac{h_0(m)}m A_k\!\left(u-\frac{\log m}{\ell}\right)
 =D_Q\int_1^\infty A_k\!\left(u-\frac{\log t}{\ell}\right)\frac{dt}{t}
   +O_\varepsilon(E_Q)
 =D_Q\ell I_k(u)+O_\varepsilon(E_Q).
\end{equation}
For continuous bounded-variation kernels the error bound follows directly
by integrating the discrepancy in \eqref{pc:harmonic-rough}.
For $k=1$, put $Y=x/y$ and $s(t)=(u-\log t/\ell)^{-1}$ on $[1,Y]$.
The sum terminates at $Y$, with that endpoint included. Writing
$E(t)=H_Q(t)-D_Q\log t$, ordinary partial summation gives its error as
\[
 E(Y)s(Y)-\int_1^Y E(t)s'(t)\,dt.
\]
Here $s(Y)=1$, $s$ is increasing, and
$\int_1^Y s'(t)\,dt\le1$, so the error is at most $2E_Q$.
This calculation retains the displayed value of $A_1$ at an integer
endpoint. In the range under consideration $Y>1$.

Substitution into \eqref{pc:exact-density} gives
\[
 \frac{g_0(x)}{D_Q}
 =\sum_{k\ge0}\frac{(-1)^k}{k!}I_k(u)
   +O_\varepsilon\!\left(\frac{E_Q}{D_Q\ell}\right).
\]
Denote the finite sum by $\sigma(u)$. It is one on $[0,1]$, and
\eqref{pc:simplex-recurrence} gives
\[
 u\sigma'(u)
 =\sum_{k\ge1}\frac{(-1)^k}{(k-1)!}I_{k-1}(u-1)
 =-\sigma(u-1)\qquad(u>1).
\]
Successive integration on the intervals $[j,j+1]$ identifies $\sigma$
with the Dickman function $\rho$.
Together with \eqref{pc:euler-mass}, this proves
\eqref{pc:dickman-approximation}.

For the variation assertion, use the finite expression in
\eqref{pc:exact-density} on the whole interval under consideration.
The variation of each composition of $A_k$ with
$\log(x/m)/\ell$ is at most the variation of $A_k$ on
$(-\infty,U]$. All coefficients in the absolute variation bound are
nonnegative. Consequently,
\[
 \Var_{[e^{L/2},e^{2L}]}(g_0/D_Q)
 \le \frac{H_Q(e^{2L})}{D_Q\ell}
       \sum_{k=1}^{K}\frac{\Var_{(-\infty,U]}A_k}{k!}
 \ll_\varepsilon 1+\frac{E_Q}{D_Q\ell}
 \ll_{\varepsilon,d_0}1.
\]
Finally, $u\in[1/(2\varepsilon),2/\varepsilon]$, a fixed compact
subinterval of $(1,\infty)$. The Dickman function is continuous, positive
and strictly below one on this interval. Its delay equation gives
$u\rho(u)=\int_{u-1}^{u}\rho(t)\,dt$ for $u>1$.
The two sides agree at $u=1$ and have equal derivatives for $u>1$.
A first zero would contradict this identity, since $\rho=1$ on $[0,1]$
and the integral at that zero would be positive. The delay equation then
shows that $\rho$ is strictly decreasing on $(1,\infty)$.
Since $2d_0-1<0$, the error in \eqref{pc:dickman-approximation} tends to
zero. The final assertion follows.
\end{proof}

Define the bounded extension
\begin{equation}\label{pc:model-extension}
 \mathcal M(x)=
 \begin{cases}
  g_0(x)/D_Q,& e^{L/2}\le x\le e^{2L},\\
  \rho(1/\varepsilon),&\text{otherwise},
 \end{cases}
 \qquad
 F(n)=f_y(n^\sharp)-\mathcal M(n^\sharp)\quad(n\ge1).
\end{equation}
For large $N$, $|F(n)|\le1$. Unique smooth--rough factorization gives
\begin{equation}\label{pc:invariance}
 F(an)=F(n)\qquad\bigl(a\text{ is }Q\text{-smooth},\ n\ge1\bigr).
\end{equation}
Also $f_y(n^\sharp)=f_y(n)$ once $Q\le y$.

\subsection{Right-continuous Stieltjes comparison}

\begin{lemma}\label{pc:stieltjes}
Let $X>0$, and let $v\colon\R\to\C$ be right-continuous, of bounded
variation, and compactly supported in $(0,X)$. Then
\begin{equation}\label{pc:stieltjes-bound}
 \begin{gathered}
 \left|\sum_{1\le n\le X}h_0(n)v(n)-D_Q\int_0^Xv(x)\,dx\right|
 \le \Delta_Q(X)\bigl(2\|v\|_\infty+\Var_{\R}v\bigr),\\
 \Delta_Q(X)=\sup_{0\le x\le X}|R_Q(x)-D_Qx|.
 \end{gathered}
\end{equation}
The sum uses the specified right-continuous values of $v$ at all atoms.
\end{lemma}

\begin{proof}
Define
\[
 \begin{gathered}
 R_{Q,X}(t)=\sum_{1\le n\le X}h_0(n)\ind_{n\le t},\qquad
 c_X(t)=\max(0,\min(X,t)),\\
 E(t)=R_{Q,X}(t)-D_Qc_X(t).
 \end{gathered}
\]
The function $E$ is right-continuous and of bounded variation on $\R$.
It vanishes below zero, is constant above $X$, and satisfies
$\sup_{t\in\R}|E(t)|\le\Delta_Q(X)$. Its Stieltjes measure is
\[
 dE=\sum_{1\le n\le X}h_0(n)\delta_n
      -D_Q\ind_{(0,X)}(t)\,dt.
\]
For two right-continuous bounded-variation functions, the product rule on
a closed interval gives
\begin{equation}\label{pc:right-ibp}
 \int_{[a,b]}v(t)\,dE(t)
 =v(b)E(b)-v(a-)E(a-)-\int_{[a,b]}E(t-)\,dv(t).
\end{equation}
At a jump, the identity is
$\Delta(vE)=v\,\Delta E+E_-\,\Delta v$, which verifies the one-sided
conventions in \eqref{pc:right-ibp}. Both endpoint terms are included.
The left limits of $E$ have modulus at most $\Delta_Q(X)$ as well.
Taking absolute values in \eqref{pc:right-ibp} proves
\eqref{pc:stieltjes-bound}. For the stated support one can choose endpoints
where both boundary values of $v$ vanish. The atomic integral is exactly
the sum of $h_0(n)v(n)$, including every threshold atom.
\end{proof}

Fix a support constant $C\ge1$. We use complex $C^1$ test functions on
$\R$ satisfying
\begin{equation}\label{pc:test-bounds}
 \operatorname{supp}w\subset[Z/C,CZ],\qquad
 \|w\|_\infty\le L^B,\qquad
 \int_{\R}|w'(x)|\,dx\le L^B,
\end{equation}
where $B\ge0$ is fixed. In particular $\Var_{\R}w\le L^B$.
All such tests are allowed to depend on $N$ and $Z$.

\begin{lemma}\label{pc:model-test}
For every fixed $A>0$ and $B\ge0$, uniformly over \eqref{pc:test-bounds} and
\begin{equation}\label{pc:inner-band}
 e^{5L/8}\le Z\le e^{11L/8},
\end{equation}
one has
\begin{equation}\label{pc:model-test-equation}
 \sum_{n\ge1}h_0(n)\mathcal M(n)w(n)
 =\int_0^\infty g_0(x)w(x)\,dx+O_{A,B,C,\varepsilon,d_0}(ZL^{-A}).
\end{equation}
\end{lemma}

\begin{proof}
For large $N$, $[Z/C,CZ]$ lies strictly inside
$[e^{L/2},e^{2L}]$. Extend $g_0/D_Q$ from this latter interval by its
left endpoint value on the left and its right endpoint value on the
right. Call the resulting function $\widetilde{\mathcal M}$.
It is right-continuous, bounded by one in modulus, and has uniformly
bounded total variation by Lemma~\ref{pc:model-properties}.
The function $v=\widetilde{\mathcal M}w$ is right-continuous and satisfies
\[
 \|v\|_\infty\le L^B,\qquad
 \Var_{\R}v\le \|w\|_\infty\Var_{\R}\widetilde{\mathcal M}
                   +\|\widetilde{\mathcal M}\|_\infty\Var_{\R}w
 \ll_{\varepsilon,d_0}L^B.
\]
It agrees with $\mathcal M w$ everywhere.
Take $X=\lceil2CZ\rceil$. Then $X\asymp_C Z$, the support of $v$ lies
inside $(0,X)$, and $X\ge e^{L/2}$ for large $N$.
Apply Lemma~\ref{pc:stieltjes} and
\eqref{pc:relative-discrepancy}, choosing its accuracy after $A$ and $B$.
On the support of $w$ the identity $D_Q\mathcal M=g_0$ is exact, giving
\eqref{pc:model-test-equation}.
\end{proof}

\subsection{The uncentered prime expansion}

\begin{lemma}\label{pc:uncentered-test}
Under \eqref{pc:test-bounds} and \eqref{pc:inner-band}, for every fixed
$A>0$,
\begin{equation}\label{pc:uncentered-test-equation}
 \sum_{n\ge1}h_0(n)f_y(n)w(n)
 =\int_0^\infty g_0(x)w(x)\,dx+O_{A,B,C,\varepsilon,d_0}(ZL^{-A}).
\end{equation}
\end{lemma}

\begin{proof}
Put $X=\lceil2CZ\rceil$ and fix an integer $K>2/\varepsilon$.
For large $N$, $y\le X\le e^{2L}$ and $Q\le y$.
An integer at most $X$ has at most $K$ distinct prime divisors greater
than $y$. Finite inclusion--exclusion therefore gives
\begin{equation}\label{pc:prime-ie}
 \sum_n h_0(n)f_y(n)w(n)
 =\sum_{k=0}^{K}\frac{(-1)^k}{k!}
   \sum_{\substack{y<p_1,\ldots,p_k\le X\\p_1,\ldots,p_k\ \mathrm{distinct}}}
   \sum_{m\ge1}h_0(m)w(mp_1\cdots p_k).
\end{equation}
Removing a selected prime exceeding $y\ge Q$ preserves the roughness
condition. The residual integer $m$ in this formula may itself be
divisible by a selected prime.

Write $H=1+\log X\ll L$. For $k\ge2$, allowing repeated prime
coordinates in \eqref{pc:prime-ie} introduces an error bounded by
\begin{align*}
 L^B\binom{k}{2}X
 \left(\sum_{y<p\le X}\frac1{p^2}\right)
 \left(\sum_{y<p\le X}\frac1p\right)^{k-2}
 &\le L^B\binom{k}{2}\frac Xy H^{k-1}\\
 &\ll_{\varepsilon,A,B} XL^{-A}.
\end{align*}
Indeed, after fixing the prime coordinates the number of possible positive
$m$ is at most $X/(p_1\cdots p_k)$. The union over the chosen repeated
pair covers every tuple with a repetition, and the factor $1/k!\le1$
has been discarded in this upper bound. The last inequality follows
from $y=e^{\varepsilon L}$ and the fixed bound $k\le K$.

For the prime replacement, let
\[
 \nu_{\rm d}=\sum_{y<p\le X}\delta_p,\qquad
 d\nu_{\rm c}(t)=\ind_{(y,X]}(t)\frac{dt}{\log t}.
\]
The classical prime number theorem with its exponential remainder,
followed by partial summation, gives, for $2\le a\le b$ and a complex $C^1$
function $W$,
\begin{equation}\label{pc:one-prime}
 \left|\sum_{a<p\le b}W(p)-\int_a^b\frac{W(t)}{\log t}\,dt\right|
 \ll b e^{-c\sqrt{\log a}}
 \left(2\|W\|_\infty+\int_a^b|W'(t)|\,dt
             +\|W\|_\infty\log(b/a)\right).
\end{equation}
Here the supremum is taken on $[a,b]$, and $c>0$ is absolute.
To obtain this form, write
$E_\pi(t)=\pi(t)-\int_2^t ds/\log s$. The prime number theorem gives
$E_\pi(t)\ll t\exp(-c\sqrt{\log t})$ for $t\ge2$, and partial
summation gives the exact identity
\[
 \sum_{a<p\le b}W(p)-\int_a^b\frac{W(t)}{\log t}\,dt
 =W(b)E_\pi(b)-W(a)E_\pi(a)-\int_a^bE_\pi(t)W'(t)\,dt.
\]
Since $|E_\pi(t)|\ll b\exp(-c\sqrt{\log a})$ on $[a,b]$, this
proves \eqref{pc:one-prime}. The prime number theorem used here is given
in \cite{davenport}.

Expand $\nu_{\rm d}^{\otimes k}-\nu_{\rm c}^{\otimes k}$ as the sum
of $k$ products containing one factor $\nu_{\rm d}-\nu_{\rm c}$, with
the preceding factors discrete and the following factors continuous.
Fix $m$ and all prime coordinates except that distinguished factor, and
put $U=m\prod_{j\ne i}p_j$. Its test is the original function $W(t)=w(Ut)$.
The support restricts $t$ to $t\le X/U$. If $X/U\le y$, this term is zero.
Otherwise \eqref{pc:one-prime}, with $a=y$ and $b=X/U$, applies and
\[
 \|W\|_\infty\le L^B,\qquad
 \int_y^{X/U}|W'(t)|\,dt\le\int_{\R}|w'(x)|\,dx\le L^B.
\]
Its error is at most
\[
 \frac XU L^{B+1}\exp(-c_\varepsilon\sqrt L).
\]
Both remaining prime measures have reciprocal mass at most $H$.
Summing $m^{-1}$ for $m\le X$ costs at most $H$ as well.
Consequently the total replacement error, summed over all the fixed
orders $k\le K$, is
\[
 \ll_{\varepsilon,C}XL^{B+K+2}\exp(-c_\varepsilon\sqrt L)
 \ll_{A,B,C,\varepsilon}XL^{-A}.
\]
Every application of \eqref{pc:one-prime} is made to $w(Ut)$ before
integrating the other coordinates. Fubini's theorem applies because the
coordinates are restricted to bounded intervals and the integrands are
absolutely integrable.

It remains to identify the continuous density. The support of $w$ and
$m\ge1$ imply that every contributing prime variable is at most $CZ<X$.
Thus the upper truncation at $X$ may be removed from the continuous
integrals. With $\ell=\log y$, set
$p_j=e^{\ell t_j}$. Then
\[
 \prod_{j=1}^k\frac{dp_j}{\log p_j}
 =e^{\ell(t_1+\cdots+t_k)}\prod_{j=1}^k\frac{dt_j}{t_j}.
\]
The pushforward of $\prod_j\ind_{t_j\ge1}\,dt_j/t_j$ under addition
has density $A_k$. Next put $x=m e^{\ell u}$. The two substitutions give
\begin{equation}\label{pc:pushforward}
 \int_{p_1,\ldots,p_k>y}w(mp_1\cdots p_k)
                   \prod_{j=1}^k\frac{dp_j}{\log p_j}
 =\frac1{m\ell}\int_0^\infty
      A_k\!\left(\frac{\log(x/m)}\ell\right)w(x)\,dx.
\end{equation}
The boundary hyperplanes have zero Lebesgue measure. The factor $1/k!$
continues to come from the ordered inclusion--exclusion expansion in
\eqref{pc:prime-ie}.
Every contributing residual satisfies $m\le X$. All $k$ and $m$ sums
meeting the compact support are therefore finite, so they may be
interchanged with the final integral. The term $k=0$ is
$D_Q\int w+O_A(XL^{-A})$ by Lemma~\ref{pc:stieltjes}, applied to $v=w$.
Combining these facts with \eqref{pc:exact-density} proves
\eqref{pc:uncentered-test-equation}.
\end{proof}

Subtracting Lemma~\ref{pc:model-test} from
Lemma~\ref{pc:uncentered-test} gives the following rough-integer estimate.
\begin{corollary}\label{pc:rough-cancellation}
For every fixed $A>0$, uniformly under \eqref{pc:test-bounds} and
\eqref{pc:inner-band},
\begin{equation}\label{pc:rough-cancellation-equation}
 \sum_{n\ge1}h_0(n)F(n)w(n)\ll_{A,B,C,\varepsilon,d_0} ZL^{-A}.
\end{equation}
\end{corollary}

\subsection{Arbitrary smooth-part coefficients}

\begin{theorem}\label{pc:principal-cancellation}
Let $A>0$, $B\ge0$ and $C\ge1$ be fixed. Suppose that $b$ is any complex
function on the positive $Q$-smooth integers with $|b(a)|\le L^B$.
Uniformly for tests satisfying \eqref{pc:test-bounds} and scales
\begin{equation}\label{pc:outer-band}
 e^{3L/4}\le Z\le e^{5L/4},
\end{equation}
one has
\begin{equation}\label{pc:weighted-cancellation}
 \sum_{n\ge1}F(n)b(n^\flat)w(n)
 \ll_{A,B,C,\varepsilon,d_0} ZL^{-A}.
\end{equation}
The function $b$ and the test $w$ may depend arbitrarily on $N$, $Z$ and
additional parameters subject to the stated uniform bounds.
\end{theorem}

\begin{proof}
Unique smooth--rough factorization and \eqref{pc:invariance} give the exact
identity
\begin{equation}\label{pc:small-part-identity}
 \sum_{n\ge1}F(n)b(n^\flat)w(n)
 =\sum_{\substack{a\ge1\\P^+(a)\le Q}}b(a)
      \sum_{m\ge1}h_0(m)F(m)w(am).
\end{equation}
For $a\le D_*$, the test $w_a(t)=w(at)$ has support in
$[(Z/a)/C,C(Z/a)]$, and
\[
 \|w_a\|_\infty\le L^B,\qquad
 \int_{\R}|w_a'(t)|\,dt=\int_{\R}|w'(x)|\,dx\le L^B.
\]
Since $\log D_*=o(L)$, for large $N$ the outer band
\eqref{pc:outer-band} and $1\le a\le D_*$ imply
\[
 e^{5L/8}\le Z/a\le e^{11L/8}.
\]
Apply Corollary~\ref{pc:rough-cancellation} with accuracy
$A_0>A+B+d_0+1$, retaining the same $Q,y,L$ and center. The contribution
of $a\le D_*$ to \eqref{pc:small-part-identity} is at most
\[
 \ll ZL^{B-A_0}
       \sum_{P^+(a)\le Q}\frac1a
 \ll ZL^{B+d_0-A_0}\ll ZL^{-A}.
\]
For $a>D_*$, use $|F|\le1$, $|w|\le L^B$, and the exact bound
$\#\{m\ge1:am\le CZ\}=\lfloor CZ/a\rfloor\le CZ/a$.
The remaining contribution is at most
\[
 CZL^{2B}\sum_{\substack{a>D_*\\P^+(a)\le Q}}\frac1a
 \ll_A ZL^{-A}
\]
by \eqref{pc:smooth-tail}, with its accuracy chosen after $A$ and $B$.
This proves \eqref{pc:weighted-cancellation}.
\end{proof}

\subsection{The external target-unit restriction}

\begin{lemma}\label{pc:nonunit-count}
Let $M$ and $N$ be positive integers, and suppose that every prime divisor
of $N$ exceeds $P>0$. Then
\begin{equation}\label{pc:initial-nonunit-count}
 \#\{1\le n\le M:(n,N)>1\}
 \le\sum_{p\mid N}\lfloor M/p\rfloor
 \le \omega(N)M/P,
\end{equation}
where $\omega(N)$ counts distinct prime factors.
For a finite set $S\subset [a,b]\cap\N$, with $0\le a\le b$, and
$|c_n|\le H$ on $S$, one also has
\begin{equation}\label{pc:nonunit-square-mass}
 \sum_{\substack{n\in S\\(n,N)>1}}|c_n|^2
 \le H^2\omega(N)\left(\frac{b-a}{P}+1\right).
\end{equation}
The latter estimate also holds when every prime divisor of $N$ is at
least $P$.
\end{lemma}

\begin{proof}
Every nonunit has a common prime divisor with $N$. The union bound over
these distinct primes gives the first inequality in
\eqref{pc:initial-nonunit-count}. The count for one prime is exactly
$\lfloor M/p\rfloor$. For the interval version, any two consecutive
multiples of $p$ are separated by at least $p$. If there are $j$ such
multiples in $[a,b]$, then $(j-1)p\le b-a$. Summing this count over
$p\mid N$ and multiplying by $H^2$ proves
\eqref{pc:nonunit-square-mass}.
\end{proof}

\begin{theorem}\label{pc:principal-unit-cancellation}
In addition to the hypotheses of Theorem~\ref{pc:principal-cancellation},
fix $\eta>0$ and $D\ge0$, and let $r$ be a positive integer such that
\[
 P^-(N)>N^\eta,\qquad 1\le r\le L^D.
\]
Here $P^-(N)$ denotes the least prime factor of $N$.
Then, for every fixed $A>0$,
\begin{equation}\label{pc:unit-cancellation}
 \sum_{\substack{n\ge1\\(n,Nr)=1}}F(n)b(n^\flat)w(n)
 \ll_{A,B,C,D,\varepsilon,d_0,\eta} ZL^{-A},
\end{equation}
uniformly in $r$, $b$, $w$ and the outer scale band
\eqref{pc:outer-band}.
\end{theorem}

\begin{proof}
For large $N$, $L^D\le Q$, so $r$ is $Q$-smooth and
$(r,n^\sharp)=1$. Therefore
\[
 (n,r)=1\quad\Longleftrightarrow\quad(n^\flat,r)=1.
\]
The coefficient $b_r(a)=b(a)\ind_{(a,r)=1}$ has the same bound as $b$.
Theorem~\ref{pc:principal-cancellation} applied to $b_r$ estimates the
sum restricted by $(n,r)=1$.

The hypothesis on the least prime factor gives $\omega(N)<1/\eta$,
by comparing the product of the distinct prime divisors with $N$.
Take $M=\lceil2CZ\rceil\le3CZ$, which contains the support of the sum.
Lemma~\ref{pc:nonunit-count} shows that imposing $(n,N)=1$ changes this
sum in modulus by at most
\[
 L^{2B}\#\{1\le n\le M:(n,N)>1\}
 \le \frac{3C}{\eta}ZL^{2B}N^{-\eta}
 \ll_{A,B,C,\eta}ZL^{-A}.
\]
Increasing the accuracy used for the first sum proves
\eqref{pc:unit-cancellation}.
\end{proof}

\begin{corollary}\label{pc:oscillatory-tests}
Let $\psi\in C_c^1((0,\infty);\C)$ and $\eta>0$ be fixed.
For fixed nonnegative $B,E,D$ and every fixed $A>0$, suppose that
$P^-(N)>N^\eta$, that $r$ is a positive integer with $r\le L^D$, and that
$Z$ lies in \eqref{pc:outer-band}. Then
\[
 \sum_{\substack{n\ge1\\(n,Nr)=1}}
 F(n)b(n^\flat)\psi(n/Z)\ee{\beta n}n^{i\zeta}
 \ll_{A,B,E,D,\psi,\varepsilon,d_0,\eta} ZL^{-A},
\]
uniformly for $|b(a)|\le L^E$ and real $\beta,\zeta$ satisfying
$|\beta|\le L^B/Z$ and $|\zeta|\le L^B$.
\end{corollary}

\begin{proof}
Choose a fixed $C\ge1$ such that
$\operatorname{supp}\psi\subset[1/C,C]$.
Put $w(x)=\psi(x/Z)\ee{\beta x}x^{i\zeta}$ for $x>0$ and $w(x)=0$
for $x\le0$. The cutoff vanishes near zero, so this function is $C^1$ on
$\R$. Its supremum is at most $\|\psi\|_\infty$, and differentiation on
its positive support gives
\[
 \int_{\R}|w'(x)|\,dx
 \le \int_0^\infty|\psi'(t)|\,dt
      +2\pi|\beta|Z\int_0^\infty|\psi(t)|\,dt
      +|\zeta|\int_0^\infty\frac{|\psi(t)|}{t}\,dt.
\]
Thus both test bounds are at most $L^{B+1}$ for sufficiently large $N$.
Use Theorem~\ref{pc:principal-unit-cancellation} with common exponent
$\max(E,B+1)$.
\end{proof}

\begin{corollary}\label{pc:totient-normalization}
Fix $\eta>0$. Under $P^-(N)>N^\eta$, for sufficiently large $N$ and
every positive integer $r$,
\[
 \frac{N}{\varphi(N)}\le2,\qquad
 \frac{Nr}{\varphi(Nr)}\le2r.
\]
In particular the second ratio is at most $2L^D$ for $r\le L^D$.
\end{corollary}

\begin{proof}
Applying \eqref{pc:initial-nonunit-count} with $M=N$ gives
$N-\varphi(N)\le\eta^{-1}N^{1-\eta}$, and hence
$\varphi(N)\ge N/2$ for large $N$. The Euler product gives
\[
 \frac{Nr}{\varphi(Nr)}
 \le \frac{N}{\varphi(N)}\frac{r}{\varphi(r)}
 \le2r,
\]
since $\varphi(r)\ge1$.
\end{proof}
\section{Constructed dilation graphs and their moments}\label{sec:graph-moment}

The weighted-dilation and residual-kernel methods used here come from
\cite{graphs}.
In this section
\[
 q=\frac1{256},\qquad \ell=1,\qquad
 (a,b,c,d)=\left(\frac{27}{100},\frac{36}{100},
                    \frac{39}{100},\frac{46}{100}\right).
\]
The parameter \(L\) tends to infinity. Write \(T=\log L\). For
\(\alpha<\beta\), put
\[
 \begin{gathered}
 s_{\alpha,\beta}=\lfloor(\beta-\alpha)T\rfloor,\qquad
 x_{\alpha,j}=\exp\!\bigl(\exp(\alpha T+j)\bigr),\\
 \PP_{\alpha,j}=(x_{\alpha,j},x_{\alpha,j+1}]\cap\mathbb P
 \quad(0\le j<s_{\alpha,\beta}).
 \end{gathered}
\]
The small groups \(\SSS\) are the groups with \((\alpha,\beta)=(a,b)\).
The big groups \(\BB\) are those with \((\alpha,\beta)=(c,d)\).
Set
\[
 s_S=|\SSS|,\quad s_B=|\BB|,\quad s=s_S+s_B,\qquad
 V_g=\sum_{p\in\PP_g}\frac1p,\qquad
 \mu_g(p)=\frac1{V_gp}.
\]
The prime number theorem, or the corresponding form of Mertens' theorem,
gives, for sufficiently large \(L\),
\begin{equation}\label{eq:gm-group-data}
 \frac12\le V_g\le\frac32,\qquad
 \frac9{200}T\le s_S\le\frac9{100}T,\qquad
 \frac7{200}T\le s_B\le\frac7{100}T.
\end{equation}
Every small prime is at most \(\exp(L^{36/100})\), and every big prime
exceeds
\[
 P_*=\exp(L^{39/100}).
\]
All prime intervals have the displayed endpoint convention. Thus their
prime sets are pairwise disjoint.

\subsection{The two row operators}

Fix \(J\ge1\) and put \(M=J+1\). Slots are numbered \(1,\ldots,M\).
A pattern \(\nu\) specifies a set \(C_{\nu,g}\subseteq\{1,\ldots,J\}\).
Its shared and unshared slots are
\[
 S_{\nu,g}=\{1,\ldots,J\}\setminus C_{\nu,g},\qquad
 U_{\nu,g}=\{1,\ldots,M\}\setminus S_{\nu,g},\qquad
 t_{\nu,g}=|U_{\nu,g}|=1+|C_{\nu,g}|.
\]
We always require \(C_{\nu,g}=\varnothing\) for \(g\in\SSS\).
For an array \(\mathbf p=(p_{g,i})\) and a free array
\(\mathbf r=(r_{g,i})_{i\in C_{\nu,g}}\), define
\begin{equation}\label{eq:gm-dilation}
 D_\nu(\mathbf p,\mathbf r)
 =\prod_g\left(\prod_{i\in S_{\nu,g}}p_{g,i}
                     \prod_{i\in C_{\nu,g}}r_{g,i}\right).
\end{equation}
Its big-group part is denoted by \(D_{\nu,B}\). Repetition is allowed
in every free array.

The ideal Hilbert space is
\[
 \mathcal H_B=L^2\!\left(\prod_{g\in\BB}\PP_g^M,
                       \bigotimes_{g\in\BB}\mu_g^{\otimes M}\right).
\]
For fixed source labels, the ideal row operation sums over the target
labels in \(U_{\nu,g}\) and the free labels in \(C_{\nu,g}\), using their
product laws \(\mu_g\). Shared target labels equal the source labels.
The summand is multiplied by
\[
 c_\nu(\mathbf p_B,\mathbf p'_B,\mathbf r_B)
 D_{\nu,B}^{\,i\zeta}e(\Theta D_{\nu,B}).
\]
Let \(S\) average all slot permutations independently in each big group.
It is the orthogonal projection onto the symmetric vectors of
\(\mathcal H_B\). The complete ideal operator is the sum of the preceding
row operations, with \(S\) applied at both ends. Denote it by
\(\mathcal T_\zeta(\Theta)\).

For a finite set \(\mathcal W\subset\Z\), the physical vertices are
\[
 \mathcal V_{\mathcal W}
 =\left\{(z,\mathbf p)\colon z\in\mathcal W,\quad
       p_{g,i}\in\PP_g,\quad p_{g,i}\mid z,\quad
       p_{g,1},\ldots,p_{g,M}\ \hbox{are distinct for every }g\right\}.
\]
Every vertex has mass
\[
 \tau=\prod_g V_g^{-M}.
\]
The physical Hilbert space is \(L^2(\mathcal V_{\mathcal W},\tau)\).
For \(x=(z,\mathbf p)\), set
\[
 d_q(x)=q^{(\omega_{\PP}(z)-Ms)/2}.
\]
Here \(\omega_{\PP}(z)=\sum_g\sum_{p\in\PP_g}\ind_{p\mid z}\).
The vertex conditions imply \(\omega_{\PP}(z)\ge Ms\).

For \(y=(z',\mathbf p')\), the raw row kernel of pattern \(\nu\) is
\begin{align}
 K_{\nu,k}^{\zeta,\theta}(x,y)
 ={}&d_q(x)d_q(y)\prod_gV_g^{-t_{\nu,g}}
 \sum_{\mathbf r}
       \left(\prod_g\prod_{i\in C_{\nu,g}}\mu_g(r_{g,i})\right)
        \notag\\
 &\quad\times c_\nu(\mathbf p_B,\mathbf p'_B,\mathbf r_B)
       D_\nu(\mathbf p,\mathbf r)^{i\zeta}
       e\!\left(\theta kD_\nu(\mathbf p,\mathbf r)\right)
       \mathcal I_\nu(x,y,\mathbf r),                         \label{eq:gm-physical-kernel}
\end{align}
where \(\mathcal I_\nu\) is the indicator of the conditions
\[
 z'=z+kD_\nu(\mathbf p,\mathbf r),\qquad
 p'_{g,i}=p_{g,i}\ (i\in S_{\nu,g}),\qquad
 r_{g,i}\ne p_{g,j},p'_{g,j}\quad\hbox{for all applicable }g,i,j.
\]
Each sum is over the full ordered free-array space.
Average the source and target slot permutations independently and
uniformly, and sum over \(\nu\). The resulting row operator is
\(\mathcal A_k^{\zeta,\theta}\). A row kernel acts by
\((Af)(x)=\sum_yK(x,y)f(y)\).
For \(z\in\Z\), let \(u_z=\ind_{\{\operatorname{position}=z\}}\) in the
physical Hilbert space. Equivalently, in ordinary Euclidean coordinates,
\(u_z\) has value \(\sqrt\tau\) on that fibre.

\subsection{The residual ideal estimate}

Split \(\BB=\BB_1\sqcup\BB_2\) into two blocks whose cardinalities differ
by at most one. Once \(m\ge1\) and \(J\ge m\), let \(I_1\) and \(I_2\)
be the first \(m\) slots in the groups of the respective blocks.
The pattern index set is
\[
 \{0\}\ \sqcup\
 \{(A,B)\colon \varnothing\ne A\subseteq I_1,\ 
                         \varnothing\ne B\subseteq I_2\}.
\]
The raw pattern \(0\) has \(C_{0,g}=\varnothing\) and coefficient \(1\).
The pattern \((A,B)\) replaces \(A\cup B\). Thus
\(|C_{\nu,g}|\le m\). Its coefficient will be
\begin{equation}\label{eq:gm-signed-coefficient}
 c_{A,B}(\mathbf p,\mathbf p',\mathbf r)
 =-(-1)^{|A|+|B|}
     \mathcal K_A(P_A(\mathbf r),P_A(\mathbf p'))
     \mathcal K_B(P_B(\mathbf r),P_B(\mathbf p)),
\end{equation}
where \(P_A\) and \(P_B\) mean the indicated products.

Choose positive exponents \(q_*,h_*,x_*\), and put
\[
 Q_0=\lceil L^{q_*}\rceil,\qquad h=L^{-h_*},\qquad \xi=L^{-x_*}.
\]
For every nonempty selected coordinate set \(A\), define
\[
 j(v)=\left\lceil\frac{\log v}{h}\right\rceil,\qquad
 \nu_{A,j}=\Pr\bigl(j(P_A)=j\bigr).
\]
The cells are \(((j-1)h,jh]\) in logarithmic coordinates.
Let \(\mathcal C(Q_0)\) be the primitive Dirichlet characters with
conductor at most \(Q_0\), including the character of conductor one.
Set
\begin{equation}\label{eq:gm-cell-kernel}
 \mathcal K_A(D,X)=
 \begin{cases}
 \displaystyle\frac1{\nu_{A,j(X)}}
       \sum_{\chi\in\mathcal C(Q_0)}
                   \overline{\chi(D)}\chi(X),
       &j(D)=j(X),\quad \nu_{A,j(X)}\ge\xi,\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
This definition uses the probabilities of the full ordered product
spaces.

\begin{lemma}[Cell comparison]\label{lem:gm-cell-comparison}
Fix \(m\), \(A_0>0\), and \(z_0\ge0\). The exponents
\(q_*,h_*,x_*\) can be chosen before \(J\) so that the following holds
for all sufficiently large \(L\).
For nonempty \(A\subseteq I_1\), \(B\subseteq I_2\), let
\(\mathbf X_A,\mathbf X_B,\mathbf D_A,\mathbf D_B\) be independent
tuples with their original product laws. Write
\(X_A=P_A(\mathbf X_A)\), \(X_B=P_B(\mathbf X_B)\),
\(D_A=P_A(\mathbf D_A)\), and \(D_B=P_B(\mathbf D_B)\).
For arbitrary tests \(f\) and \(g\) on the full selected tuple
spaces of \(B\) and \(A\), every \(\alpha\in\R\), and
\(|\zeta|\le L^{z_0}\),
\begin{align}
 \Bigl|\E\overline{f(\mathbf X_B)}g(\mathbf X_A)
 \bigl\{&(X_AX_B)^{i\zeta}e(\alpha X_AX_B) \notag\\
 &-\mathcal K_A(D_A,X_A)\mathcal K_B(D_B,X_B)
             (D_AD_B)^{i\zeta}e(\alpha D_AD_B)\bigr\}\Bigr|
 \le L^{-A_0}\norm f_2\norm g_2.                         \label{eq:gm-cell-comparison}
\end{align}
The tests may depend on every coordinate of the indicated tuples.
\end{lemma}

\begin{proof}
Write \(v_-=1/2\), \(C_0=7/100\), and
\[
 \kappa=C_0\{\log(m!)+m\log\max(1,v_-^{-1})\}.
\]
Unique factorization gives
\begin{equation}\label{eq:gm-product-atoms}
 \Pr(P_A=n)\le \frac{L^\kappa}{n}.
\end{equation}
Indeed, within a group the number of orderings of a prescribed
multiset is at most \(m!\), and the reciprocal product contributes
exactly \(1/n\). The normalizing factors cost at most
\(\max(1,v_-^{-1})^m\) per group. Disjoint prime groups identify the
group of each factor.
Consequently, for a test \(f\) supported on \(U\le P_A<2U\),
\begin{equation}\label{eq:gm-fibre-energy}
 \sum_n\left|\E\bigl(f\ind_{P_A=n}\bigr)\right|^2
       \le \frac{L^\kappa}{U}\norm f_2^2.
\end{equation}
This is Cauchy--Schwarz separately on each product fibre.

We record the character estimate used in the cells. If
\(\chi\ne\chi'\) are primitive of conductor at most \(Q_0\), their
quotient on a common modulus is nonprincipal. Freeze all selected
labels except a prime \(p\), and call the product of the frozen
labels \(R_0\). The condition \(j(pR_0)=j\) cuts out the prime interval
\[
 \left(\max\{a_g,e^{(j-1)h}/R_0\},
       \min\{b_g,e^{jh}/R_0\}\right].
\]
Partial summation in the reciprocal-prime form of
Lemma~\ref{lem:twisted-primes} shows that, for every fixed \(D_0>0\),
the unnormalized off-diagonal cell Gram entry is at most
\(\rho_0=L^{-D_0}\), uniformly in the cell and in the frozen labels.
All the relevant moduli are bounded by a fixed power of \(L\).
For large \(L\), the group primes are coprime to these moduli, so
each diagonal Gram entry is exactly \(\nu_{A,j}\).

There are at most \(Q_0^2\) characters in \(\mathcal C(Q_0)\).
On a cell of mass at least \(\xi\), the normalized Gram matrix
therefore has norm at most \(1+Q_0^2\rho_0/\xi\).
Choose \(D_0\) so that \(Q_0^2\rho_0\le\xi\).
The integral operator with kernel \(\mathcal K_A\) has norm at most
\(2\). Its transpose has the same bound. Distinct cells are
orthogonal. Directly from the definition,
\begin{align}
 |\mathcal K_A(D,X)|&\le Q_0^2\xi^{-1},&
 \E_D|\mathcal K_A(D,X)|&\le Q_0^2, \label{eq:gm-cell-size}\\
 \left|\E_D\mathcal K_A(D,X)\chi(D)-\chi(X)\right|
       &\le Q_0^2\xi^{-1}\rho_0                         \label{eq:gm-cell-reproduction}
\end{align}
on a retained cell. The last estimate also holds for a character
modulo \(r\le Q_0\), by passing to its primitive inducer.

The selected products have at most \(O_m(L^{d+1})\) dyadic ranges.
Fix ranges \(X_A\asymp U\), \(X_B\asymp V\), and a parameter
\(S_0=L^{s_*}\). Dirichlet approximation gives
\[
 \alpha=a_0/r+\beta,\qquad (a_0,r)=1,\qquad
 r\le UV/S_0,\qquad |\beta|\le r^{-2},\qquad
 |\beta|UV\le2S_0/r.
\]
For \(r>Q_0\), the elementary bilinear geometric-sum estimate,
together with \eqref{eq:gm-fibre-energy}, bounds the contribution by
\[
 C_mL^\kappa
 \left(\frac1V+\frac1r+
       \frac{1+\log(2r)}U+
       \frac{r(1+\log(2r))}{UV}\right)^{1/2}
       \norm f_2\norm g_2.
\]
To obtain this estimate, apply Cauchy--Schwarz in one integer
variable and sum its geometric progression. Split the difference
variable into intervals of length at most \(r/2\). The frequencies
in each interval are \(1/(2r)\)-separated, and their contribution is
\(O(U+r\log(2r))\). For the term containing the two cell kernels,
move each kernel onto its test first. Their operator norms are at
most \(2\), and matched cells enlarge a dyadic support by at most a
fixed factor when \(h\le\log2\). Formula \eqref{eq:gm-fibre-energy}
then gives the same bound.

For \(r\le Q_0\), expand \(e(a_0n/r)\) on the units modulo \(r\)
in multiplicative characters. Parseval bounds the sum of the
absolute values of its coefficients by \(\sqrt{\phi(r)}\le\sqrt{Q_0}\).
Discarded cells have total probability at most
\[
 C_m L^{d+2+h_*}\xi.
\]
Cauchy--Schwarz bounds their contribution by the square root of
this quantity times \(\norm f_2\norm g_2\).
On retained cells the two logarithmic products change by at most
\(2h\). Replacing the phase at the free product by its value at the
test product costs at most
\[
 2h\bigl(L^{z_0}+16\pi S_0\bigr)Q_0^4.
\]
This follows by differentiating
\(\exp(i\zeta u)e(\beta e^u)\) and using
\eqref{eq:gm-cell-size}. Formula \eqref{eq:gm-cell-reproduction}
then gives a further error at most
\[
 3\sqrt{Q_0}\,Q_0^2\xi^{-1}\rho_0.
\]
These pointwise errors pair with the tests at cost
\(\norm f_2\norm g_2\).

For clarity, all choices can be made successively. Put
\(D=A_0+2(d+1)+1\), and choose
\[
 q_*=2(D+\kappa+2),\qquad s_*=d+2+q_*,
\]
\[
 h_*=z_0+s_*+4(q_*+1)+D+4,\qquad
 x_*=d+2+h_*+2D+4.
\]
Choose \(D_0>x_*+3(q_*+1)+D+4\).
The minor-arc bound, the discarded-cell bound, the phase error and
the reproduction error are \(O_m(L^{-D})\) on each pair of dyads.
The margins absorb their fixed constants. Summing the
\(O_m(L^{2(d+1)})\) pairs proves
\eqref{eq:gm-cell-comparison}.
\end{proof}

\begin{theorem}[Residual ideal estimate]\label{thm:gm-ideal}
For every \(D>0\), there are \(m\ge1\) and positive
\(q_*,h_*,x_*,C_1\), all independent of \(J\), with the following
property. For every fixed \(J\ge m\), the coefficients
\eqref{eq:gm-signed-coefficient} satisfy, for sufficiently large \(L\),
\begin{equation}\label{eq:gm-ideal-bound}
 \sup_{\Theta\in\R}\norm{\mathcal T_\zeta(\Theta)}
       \le L^{-D}\qquad (|\zeta|\le L^2),
 \qquad
 \sum_\nu\norm{c_\nu}_\infty\le L^{C_1}.
\end{equation}
One may take
\[
 C_1=\frac{7m}{100}\log2+4(q_*+1)+2x_*+1.
\]
The partition and coefficient family are fixed before \(\zeta\)
and \(\Theta\).
\end{theorem}

\begin{proof}
Let \(E_i\) average coordinate \(i\), and let \(E_{\rm tail}\)
average slot \(M\) in every group. For a symmetric vector \(F\),
write \(F'=E_{\rm tail}F\), and define \(H'\) similarly. Put
\[
 \Pi_j=\prod_{i\in I_j}(1-E_i),\qquad j=1,2.
\]
In a group, consider the \(m\) probe coordinates together with its
tail coordinate. The \(m+1\) projections
\[
 E_i\prod_{j\ne i}(1-E_j)
\]
are pairwise orthogonal. Symmetry makes the squared norms of their
images of \(F\) equal. Applying this observation successively in
the disjoint groups gives
\begin{equation}\label{eq:gm-endpoint-projection}
 \norm{\Pi_1F'}_2\le(m+1)^{-|\BB_1|/2}\norm F_2,\qquad
 \norm{\Pi_2H'}_2\le(m+1)^{-|\BB_2|/2}\norm H_2.
\end{equation}
The remaining tail averages are commuting contractions.

Let \(\mathcal R(F',H')\) be the raw pairing, including its
multiplicative and additive phases. Its norm is at most one.
In the pairing for \((A,B)\), the source coordinates in \(A\)
occur only in \(F'\), and the target coordinates in \(B\) occur
only in \(H'\). Integrating them replaces the tests by
\(E_AF'\) and \(E_BH'\).
Fix the shared first-\(J\) labels outside \(A\cup B\), whose
product is \(C\). The remaining source, target and free tuples
have precisely the product laws in Lemma~\ref{lem:gm-cell-comparison}.
Apply that lemma with \(\alpha=\Theta C\), and multiply by
\(C^{i\zeta}\). Cauchy--Schwarz in the fixed shared labels gives
an error at most \(L^{-A_0}\norm F_2\norm H_2\).

This identification uses the full arrays. A label alphabet can
equivalently be embedded in the ambient coordinate alphabet by
extending every test by zero. The weighted inner product is
preserved by this extension, as is integration in each coordinate.
Inverse slot permutations preserve the product measure. Thus
averaging the two endpoint permutations gives exactly the
orthogonal projection \(S\) at each end of the stated ideal row
operator.

The commuting-projection identities
\[
 \sum_{\varnothing\ne A\subseteq I_1}(-1)^{|A|}E_A=\Pi_1-1,
 \qquad
 \sum_{\varnothing\ne B\subseteq I_2}(-1)^{|B|}E_B=\Pi_2-1
\]
now give
\begin{align*}
 \mathcal R(F',H')
 -\sum_{A,B\ne\varnothing}(-1)^{|A|+|B|}
                         \mathcal R(E_AF',E_BH')
 =\mathcal R(\Pi_1F',H')
  +\mathcal R((1-\Pi_1)F',\Pi_2H').
\end{align*}
Since \(1-\Pi_1\) is an orthogonal projection, the norm of the
constructed residual operator is at most
\[
 (m+1)^{-|\BB_1|/2}+(m+1)^{-|\BB_2|/2}
                  +2^{ms_B}L^{-A_0}.
\]
For sufficiently large \(L\), each block has at least
\((7/600)\log L\) groups. Choose \(m\) so that
\((7/1200)\log(m+1)>D+2\), and then choose
\(A_0>D+(7m/100)\log2+2\).
Lemma~\ref{lem:gm-cell-comparison} supplies its remaining parameters
with \(z_0=2\). The displayed norm is at most \(L^{-D}\)
after increasing the threshold.

Finally, \eqref{eq:gm-cell-size} and the number of selected subsets give
\[
 \sum_\nu\norm{c_\nu}_\infty
 \le1+2^{ms_B}Q_0^4\xi^{-2}
 \le L^{(7m/100)\log2+4(q_*+1)+2x_*+1}.
\]
Every choice made here precedes \(J\).
\end{proof}

\subsection{Finite memory estimates}

We give the quantitative estimates used to pass from the ideal
operator to physical moments. From now on set
\[
 R=\lceil L^{13/25}\rceil,\qquad n=2R,
\]
and define
\[
 d_j=\ind_{j<n}+\ind_{0<j},\qquad
 \eta_j=1-q^{d_j/2}\quad(0\le j\le n).
\]
For a big prime \(p\), its absent-prime term and tilted mass are
\begin{equation}\label{eq:gm-lifespan-mass}
 b_p=1-\frac1p\sum_{j=0}^n\eta_j,\qquad
 m_p=\frac1{pb_p},\qquad
 \nu_g(p)=\frac{m_p}{V_g},\qquad
 \beta=\prod_{g\in\BB}\prod_{p\in\PP_g}b_p.
\end{equation}
For \(2(n+1)\le P_*\), these quantities satisfy
\begin{equation}\label{eq:gm-tilt-bounds}
 \frac12\le b_p\le1,\quad
 1\le b_p^{-1}\le1+\frac{2(n+1)}{P_*},\quad
 1\le\sum_{p\in\PP_g}\nu_g(p)\le2,\quad
 \nu_g(p)\le\frac4{P_*}.
\end{equation}

The finite memory expansion follows from two elementary residue
identities. With \(H_j(r)=\ind_{r+h_j=0\bmod p}\),
\begin{align}
 \frac1p\sum_{r\bmod p}\prod_{j=0}^n(1-\eta_jH_j(r))
 ={}&b_p+\frac1p\sum_{i<j}\eta_i\eta_j\ind_{h_i=h_j\bmod p}
             \prod_{i<t<j}(1-\eta_t\ind_{h_i=h_t\bmod p}).
                                                        \label{eq:gm-orphan-expansion}
\end{align}
If \(A\) is a nonempty set of active visits and \(a_0\in A\), then
\begin{align}
 \frac1p\sum_{r\bmod p}
       \prod_{j\in A}H_j(r)\prod_{j\notin A}(1-\eta_jH_j(r))
 =\frac{\ind_{h_j=h_{a_0}\bmod p\ (j\in A)}}p
       \prod_{j\notin A}
            (1-\eta_j\ind_{h_j=h_{a_0}\bmod p}).             \label{eq:gm-active-expansion}
\end{align}
To prove \eqref{eq:gm-orphan-expansion}, apply
\[
 \prod_j(1-x_j)
 =1-\sum_jx_j+
       \sum_{i<j}x_ix_j\prod_{i<t<j}(1-x_t)
\]
with \(x_j=\eta_jH_j(r)\), and then average \(r\).
Formula \eqref{eq:gm-active-expansion} follows by fixing
\(r=-h_{a_0}\).

Process these identities in the order of the visits.
A pending particle is a pair \((p,r)\), with its group determined
by \(p\). It records an open lifespan and its current residue.
Translation adds the complete edge displacement to its residue.
The memory is a multiset. A store and a retrieval at an edge of
big dilation \(D_B\) carry, respectively, the factors
\[
 \ind_{p\nmid D_B},\qquad V_g^{-1}\ind_{p\nmid D_B}.
\]
The fresh law is \(\nu_g(p)\).
Fix the memory damping \(\varrho=1/2\).
At visit \(j\), the one-particle ghost coefficients are
\[
 A_j(p,r)=
   \frac{1-\eta_j\ind_{r=0}}{\varrho^{\,2\ind_{r=0}}},
 \qquad
 D_j(p,r)=-\frac{\eta_j\ind_{r=0}}{\varrho},
 \qquad
 C_j(p,r)=-\frac{\eta_jV_{g(p)}\ind_{r=0}}{\varrho}.
\]
A common cutoff \(B_0\) is imposed at each intermediate memory
state, including the state after all stores and before retrieval.
At a visit, a pending multiplicity \(m_u\) has a retention choice
\(0\le r_u\le m_u\). A fresh batch is an ordered tuple
\((u_1,\ldots,u_b)\). Its contribution to a ghost transition is
\[
 \left\{\prod_u\binom{m_u}{r_u}
           A_j(u)^{r_u}D_j(u)^{m_u-r_u}\right\}
       \frac1{b!}\prod_{\ell=1}^b
                 C_j(u_\ell)\nu_{g(u_\ell)}(p(u_\ell)).
\]
The target multiset is
\(\sum_u r_u[u]+\sum_{\ell=1}^b[u_\ell]\).
The order of the fresh tuple specifies its birth addresses.
The factors \(\varrho\) in the adjacent store blocks cancel the
displayed ghost denominators, recovering
\eqref{eq:gm-orphan-expansion} and
\eqref{eq:gm-active-expansion}.

\subsubsection{The weighted store and retrieval kernels}

We give the coordinate calculation for the memory edge. Throughout this
calculation the tilted laws \(\nu_g(p)=m_p/V_g\) are those in
\eqref{eq:gm-lifespan-mass}. For a big group \(g\), put
\[
 \begin{gathered}
 \Omega_g=\{(p,r)\colon p\in\PP_g,\ r\in\mathbb Z/p\mathbb Z\},
 \qquad e_g(p)=(p,0),\\
 \nu_g(p,r)=\nu_g(p),\qquad N_g=\sum_{p\in\PP_g}\nu_g(p).
 \end{gathered}
\]
Each residue of a fixed prime has weight \(\nu_g(p)\). The factor
\(1/p\) has already entered \(m_p\).
A memory \(s\) is a multiset on \(\Omega=\bigsqcup_{g\in\BB}\Omega_g\).
Write \(s_g\) for its restriction to \(\Omega_g\), and set
\[
 |s|=\sum_{u\in\Omega}s(u),\qquad
 Z_g(s)=\sum_{p\in\PP_g}s_g(e_g(p)),\qquad
 Z(s)=\sum_{g\in\BB}Z_g(s),
\]
\begin{equation}\label{eq:gm-factorial-memory-mass}
 \pi(s)=\prod_{g\in\BB}\prod_{u\in\Omega_g}
                  \frac{\nu_g(u)^{s_g(u)}}{s_g(u)!}.
\end{equation}
For an active big-label array \(\mathbf a\), the mass of the full
mixed state \(x=(x_S,\mathbf a,s)\) is
\begin{equation}\label{eq:gm-mixed-factorial-mass}
 m_X(x)=\tau_S
       \left(\prod_{g\in\BB}\prod_{i=1}^M\nu_g(a_{g,i})\right)\pi(s).
\end{equation}
Here \(x_S\) is the small physical vertex, whose position and labels
are part of the state. The cutoff is \(|s|\le B_0\). To calculate
the local kernels we first allow all active arrays, with their
product mass. The original distinct-label condition is imposed by
restriction to the corresponding states.

Kernels act by ordinary finite sums,
\[
 (Kf)(x)=\sum_y K(x,y)f(y),\qquad
 \langle f,h\rangle_{m_X}=\sum_xm_X(x)\overline{f(x)}h(x).
\]
Consequently the weighted adjoint has kernel
\begin{equation}\label{eq:gm-weighted-adjoint-kernel}
 K^*(x,y)=\frac{m_X(y)}{m_X(x)}\overline{K(y,x)}.
\end{equation}

Fix one group, suppress its subscript, and write \(\pi_g\) for
its factor in \eqref{eq:gm-factorial-memory-mass}. For one active
slot, a parameter \(\alpha>0\), and a real coefficient
\(b(p)\ge0\), define
\begin{equation}\label{eq:gm-slot-store-kernel}
 S_{\alpha,b}((a,s),(a',t))
  =\nu(a')\alpha^{Z_g(s)}
       \left(\ind_{t=s}+b(a)\ind_{t=s+[e(a)]}\right).
\end{equation}
Both memories in this formula belong to the cutoff space. Thus a
store that would exceed the cutoff contributes zero. On a complete
array, this kernel also contains the indicator that every other
active slot is fixed. The term \(t=s\) drops the old active label.
The term \(t=s+[e(a)]\) stores that label at residue zero. The new
active label \(a'\) has weight \(\nu(a')\) in either case.

The elementary factorial identity
\begin{equation}\label{eq:gm-factorial-balance}
 \pi_g(s+[u])\bigl(s(u)+1\bigr)=\nu(u)\pi_g(s)
\end{equation}
determines the reverse kernel. With the one-slot mass
\(\nu(a)\pi_g(s)\), formula
\eqref{eq:gm-weighted-adjoint-kernel} gives
\begin{align}
 S_{\alpha,b}^*((a,s),(a',t))
 ={}&\nu(a')\alpha^{Z_g(s)}\ind_{t=s}
 \notag\\
 &+b(a')s(e(a'))\alpha^{Z_g(t)}
                       \ind_{s=t+[e(a')]}.                 \label{eq:gm-slot-retrieval-kernel}
\end{align}
Indeed, the drop terms on the two sides of weighted adjointness
are both
\(\nu(a)\nu(a')\pi_g(s)\alpha^{Z_g(s)}\).
For a store term, \eqref{eq:gm-factorial-balance} replaces
\(\nu(a')\pi_g(t)\) by
\(\pi_g(s)s(e(a'))\), giving the second term of
\eqref{eq:gm-slot-retrieval-kernel}. The masses of all the other
active slots cancel. This proves the formula on the full array
space as well.

Thus retrieval either samples a fresh active label with weight
\(\nu(a')\), or removes one pending zero-residue copy of the target
label with weight \(b(a')s(e(a'))\). The latter multiplicity is
evaluated in the memory immediately before that removal. This
description includes repeated numerical labels and arbitrary pending
multiplicities.

\subsubsection{A block with one damping factor}

Let \(i_1,\ldots,i_t\) be the unshared slots of one group in their
original increasing order. They are distinct. Let
\(S_{i,\alpha,b}\) denote the full-array version of
\eqref{eq:gm-slot-store-kernel}, and let
\[
 (D_\lambda f)(\mathbf a,s)=\lambda^{Z_g(s)}f(\mathbf a,s).
\]
The source block in an edge is exactly
\begin{equation}\label{eq:gm-once-damped-store-block}
 \mathcal S_{\varrho,\mathbf b}
     =D_{\varrho}S_{i_1,1,b_1}\cdots S_{i_t,1,b_t},
 \qquad \varrho=\tfrac12.
\end{equation}
It applies one factor \(\varrho^{Z_g(s)}\), evaluated in the source
memory. Its adjoint is
\begin{equation}\label{eq:gm-once-damped-retrieval-block}
 \mathcal S_{\varrho,\mathbf b}^{*}
     =S_{i_t,1,b_t}^{*}\cdots S_{i_1,1,b_1}^{*}D_{\varrho}.
\end{equation}
The target slots are therefore processed in decreasing original
order, and the damping factor is evaluated in the final pending
memory. Both formulas retain the cutoff after each individual store
or removal.

Here is the exact distribution of the single damping factor used
in the estimates. For \(0<\vartheta<1\) and an integer \(r\ge0\),
the two alternatives in \eqref{eq:gm-slot-store-kernel} give
\begin{equation}\label{eq:gm-damping-intertwining}
 S_{i,\vartheta,b\vartheta^{-r}}D_{\vartheta^r}
       =D_{\vartheta^{r+1}}S_{i,1,b}.
\end{equation}
For a drop, \(Z_g(t)=Z_g(s)\). For a store,
\(Z_g(t)=Z_g(s)+1\), and the additional \(\vartheta^r\) is
canceled by \(\vartheta^{-r}\). Multiplying
\eqref{eq:gm-damping-intertwining} for the successive slots yields
\begin{equation}\label{eq:gm-distributed-damping}
 \prod_{j=1}^{t}S_{i_j,\vartheta,
                         b_j\vartheta^{-(t-j)}}
       =D_{\vartheta^t}\prod_{j=1}^{t}S_{i_j,1,b_j}.
\end{equation}
Products of operators here and below are ordered from left to right
in increasing \(j\), as in the row action of the chronological
kernel. If \(t\le T_0\) and \(\varrho\le\vartheta^{T_0}\), then
\(0<\varrho/\vartheta^t\le1\). Hence
\eqref{eq:gm-once-damped-store-block} equals the left side of
\eqref{eq:gm-distributed-damping} preceded by the diagonal
contraction \(D_{\varrho/\vartheta^t}\).

The one-slot estimates follow directly from
\eqref{eq:gm-slot-store-kernel} and
\eqref{eq:gm-slot-retrieval-kernel}. Use the positive weight
\(w(s)=v^{|s|}\), with \(v=16\). For \(b=1\), the weighted row
sum is at most \(N_g(1+v)w(s)\). The weighted column sum, divided
by the target mass and \(w(t)\), is at most
\[
 N_g\vartheta^{Z_g(t)}
       +\frac{Z_g(t)\vartheta^{Z_g(t)-1}}v
 \le N_g+\frac1{v(1-\vartheta)}.
\]
The removal term is zero when \(Z_g(t)=0\). For a positive integer
\(k\), its bound follows from
\[
 k\vartheta^{k-1}\le\sum_{j=0}^{k-1}\vartheta^j
                         \le\frac1{1-\vartheta}.
\]
If \(0\le b\le A\) and \(A\ge1\), both estimates acquire a factor
at most \(A\), by termwise comparison with the kernel for \(b=1\).
These estimates are independent of the number of other active slots
and of the cutoff.

Take \(T_0=m+1\), \(\vartheta=1-1/(2T_0)\), and
\(\Lambda=\max_p b_p^{-1}\), with the notation of the complete-edge estimate below.
Then \(1\le N_g\le\Lambda\) and
\(\vartheta^{T_0}\ge1/2=\varrho\).
Indeed, \(\nu_g(p)=b_p^{-1}\mu_g(p)\), and Bernoulli's inequality
gives \((1-1/(2T_0))^{T_0}\ge1-T_0/(2T_0)=1/2\).
If \(0\le b_j\le2\), each compensating coefficient in
\eqref{eq:gm-distributed-damping} is at most
\(2\vartheta^{-T_0}\). The source block has weighted row and
column bounds \(R_0^t\) and \(C_0^t\), where
\begin{equation}\label{eq:gm-store-block-schur-constants}
 R_0=2\vartheta^{-T_0}\Lambda(1+16),\qquad
 C_0=2\vartheta^{-T_0}
            \left(\Lambda+\frac1{16(1-\vartheta)}\right).
\end{equation}
Its weighted adjoint has row bound \(C_0^t\) and column bound
\(R_0^t\).

\subsubsection{Translation and the auxiliary-label normalization}

Fix an integer displacement \(\delta\). Translation acts on each
particle by
\[
 T_\delta(p,r)=(p,r+\delta\bmod p),\qquad
 (U_\delta f)(\mathbf a,s)=f(\mathbf a,T_\delta s).
\]
This map preserves \(|s|\) and \(\pi(s)\), since the particle
weight depends only on its prime. It therefore preserves the
weighted norm and the weight \(16^{|s|}\).

For one group define the normalized memory edge by
\begin{equation}\label{eq:gm-store-translate-retrieve}
 \mathcal E_g
   =N_g^{-t}\mathcal S_{\varrho,\mathbf b_s}
                   U_\delta\mathcal S_{\varrho,\mathbf b_r}^{*}.
\end{equation}
Since \(U_\delta^*=U_{-\delta}\), this definition gives the exact
identity
\begin{equation}\label{eq:gm-memory-edge-adjoint}
 \mathcal E_g(\mathbf b_s,\mathbf b_r,\delta)^*
       =\mathcal E_g(\mathbf b_r,\mathbf b_s,-\delta).
\end{equation}
The factor \(N_g^{-t}\) has an exact finite-sum origin. In the
source block each selected slot is replaced by an auxiliary active
label of weight \(\nu_g\). These auxiliary labels range over the
full product alphabet. The physical distinctness restrictions are
applied at the original source and final target of the edge.
The retrieval kernel
\eqref{eq:gm-slot-retrieval-kernel} is independent of its input
active label. Thus the auxiliary label at each selected slot is
summed freely, giving
\[
 \sum_{d_1,\ldots,d_t\in\PP_g}\prod_{j=1}^{t}\nu_g(d_j)
       =N_g^t.
\]
This cancels the prefactor in
\eqref{eq:gm-store-translate-retrieve}.
The distinctness of \(i_1,\ldots,i_t\) ensures that every source
store reads its original active label. The memory cutoff depends
only on the store mask and the source memory. The final coefficient
depends on the final target array and memory. Both therefore remain
fixed during the auxiliary-label sums. This proves the cancellation
with an arbitrary coefficient on the complete final state.

More explicitly, choose a store mask
\(\epsilon\in\{0,1\}^{t}\) and put
\[
 s_\epsilon=s+\sum_{j=1}^{t}\epsilon_j[e(a_{i_j})].
\]
This choice contributes
\(\prod_{j:\epsilon_j=1}b_{s,j}(a_{i_j})\), subject to
\(|s_\epsilon|\le B_0\). Start the reverse retrieval at
\(u_t=T_\delta s_\epsilon\). For \(j=t,t-1,\ldots,1\), fix the
target label \(a'_{i_j}\) and choose a fresh flag \(f_j\). Set
\begin{equation}\label{eq:gm-retrieval-trace-weight}
 \begin{array}{c|c|c}
 f_j & u_{j-1} & q_j\\ \hline
 1 & u_j & \nu_g(a'_{i_j})\\[2pt]
 0 & u_j-[e(a'_{i_j})]
       &b_{r,j}(a'_{i_j})u_j(e(a'_{i_j})).
 \end{array}
\end{equation}
Removal of an unavailable copy gives zero weight. The terminal
memory is \(u_0\). The edge kernel is exactly
\begin{align}
 \mathcal E_g((\mathbf a,s),(\mathbf a',s'))
 ={}&\ind_{a_i=a'_i\ (i\notin\{i_1,\ldots,i_t\})}
       \varrho^{Z_g(s)+Z_g(s')}
 \notag\\
 &\quad\times
   \sum_{\epsilon\in\{0,1\}^{t}}
       \ind_{|s_\epsilon|\le B_0}
       \left(\prod_{j:\epsilon_j=1}b_{s,j}(a_{i_j})\right)
       \sum_{\mathbf f\in\{0,1\}^{t}}
                \ind_{u_0=s'}\prod_{j=1}^{t}q_j.
                                                        \label{eq:gm-exact-edge-traces}
\end{align}
Expanding the source kernels, using
\eqref{eq:gm-slot-retrieval-kernel} in reverse order, and summing
the auxiliary active labels proves
\eqref{eq:gm-exact-edge-traces}. All sums are finite, so this
calculation also applies after multiplication by arbitrary complex
endpoint coefficients.

For several big groups use the product of these kernels with the
single total cutoff \(\sum_g|s_g|\le B_0\). Equivalently, insert
the corresponding coordinate projection before the source block,
at its output, and after the retrieval block. During source storage
the total memory size is nondecreasing, so its largest value is the
fully stored value. Translation preserves this value and every
retrieval decreases it or leaves it fixed. Thus the cutoff in the
multigroup version of \eqref{eq:gm-exact-edge-traces} is exactly
\begin{equation}\label{eq:gm-full-store-cutoff}
 \left|s+\sum_{g\in\BB}\sum_{j=1}^{t_g}
                   \epsilon_{g,j}[e_g(a_{g,i_j})]\right|\le B_0.
\end{equation}
This also enforces every intermediate source-store cutoff, even
when a later retrieval would lower the memory size.

The weighted row and column estimates compose through translation.
Since \(N_g^{-t_g}\le1\),
\eqref{eq:gm-store-block-schur-constants} gives a common bound
\((R_0C_0)^{t_g}\) for both sums in group \(g\). Restricting the
positive memory kernels to the total-cutoff states preserves these
bounds. Their product over the big groups is at most
\[
 \left[
   \max\left\{1,(2\vartheta^{-T_0})^2
       \Lambda(1+16)
       \left(\Lambda+\frac1{16(1-\vartheta)}\right)\right\}
 \right]^{T_0s_B}=C_{\rm mem}.
\]
This proves the stated memory constant with one source damping
factor and one final retrieval damping factor per edge.

\subsubsection{The original mixed edge}

Fix an original choice consisting of a pattern \(\nu\), its full
ordered free tuple \(\mathbf r\), and the independent source and
target slot permutations \(\sigma,\tau\). Write
\(\mathbf a=\mathbf p^{\sigma}\),
\(\mathbf a'=\mathbf p'^{\tau}\),
\(D=D_\nu(\mathbf a,\mathbf r)\), and let \(D_B\) be its big
part. For the forward edge, \(\delta=kD\). The exact store and
retrieval coefficients in a big group are
\begin{equation}\label{eq:gm-physical-store-retrieval-coefficients}
 b_{s,g,j}(p)=\ind_{p\nmid D_B},\qquad
 b_{r,g,j}(p)=V_g^{-1}\ind_{p\nmid D_B}.
\end{equation}
They satisfy \(0\le b_s\le1\) and \(0\le b_r\le2\).
The dilation uses only shared source slots and free labels.
Consequently \(D\), \(D_B\), and the translation are fixed while
the unshared slots are processed.

Because the prime groups are disjoint and \(p\nmid k\),
\(p\nmid D_B\) implies \(\delta\ne0\pmod p\). A newly stored
particle \((p,0)\) therefore becomes \((p,\delta)\) with nonzero
residue. This proves directly that it contributes zero to every
zero-residue retrieval in the same edge. On an endpoint satisfying
the original distinct-label, shared-label and free-label guards,
each unshared source or target prime is coprime to \(D_B\).
The coefficients in
\eqref{eq:gm-physical-store-retrieval-coefficients} then give a
source-store factor \(1\), a fresh-target weight \(m_p/V_g\), and
a retrieval weight \(V_g^{-1}\) for each available pending copy.

Let \(\Pi=\prod_g\operatorname{Sym}([M])\), and evaluate
\(\mathcal I_\nu\) using the displayed label and integer conditions
in \eqref{eq:gm-physical-kernel}.
For this fixed forward choice, the scalar multiplying the memory
kernel is
\begin{align}
 \kappa_{\nu,\sigma,\tau,\mathbf r}(x,y)
 ={}&\frac{d_{q,S}(x_S)d_{q,S}(y_S)}{|\Pi|^2}
       \left(\prod_{g\in\SSS}V_g^{-t_{\nu,g}}\right)
       \left(\prod_g\prod_{i\in C_{\nu,g}}\mu_g(r_{g,i})\right)
 \notag\\
 &\quad\times c_\nu(\mathbf a_B,\mathbf a'_B,\mathbf r_B)
       D^{i\zeta}e(\theta kD)\,
       \mathcal I_\nu(x^{\sigma},y^{\tau},\mathbf r).
                                                        \label{eq:gm-original-mixed-scalar}
\end{align}
Here \(d_{q,S}\) denotes the damping from the small groups, and
the guard includes the exact integer equation
\(\operatorname{position}(y)=\operatorname{position}(x)+kD\).
The complete forward mixed edge is the finite sum of
\eqref{eq:gm-original-mixed-scalar} times the multigroup kernel
\eqref{eq:gm-exact-edge-traces}, over precisely these original
choices. Shared labels are fixed by the kernel. Restricting its
endpoint arrays imposes the original distinct-label conditions.
The full free tuple and both independent permutation averages
remain in this formula.

Every changed big target slot already contributes its inverse
group mass through its fresh weight \(\nu_g=m_p/V_g\) or its
retrieval coefficient \(V_g^{-1}\). This accounts for the big
target normalization removed in
\eqref{eq:gm-original-mixed-scalar}. Similarly, the initial active
product in \eqref{eq:gm-mixed-factorial-mass} supplies the tilted
initial factors. Expanding the finite sums establishes this
identity before taking absolute values of any signed pattern
coefficient.

For a reversed edge the scalar is the complex conjugate of the
forward scalar with the endpoints interchanged. The memory
translation becomes \(T_{-\delta}\), the source and target
permutations interchange, and the store and retrieval coefficient
families interchange. Formula
\eqref{eq:gm-weighted-adjoint-kernel} then proves the exact
weighted adjoint identity on the mixed state space. In particular,
the reverse row estimate is the required mass-weighted column
estimate for the forward edge.

Finally, the placement of the two damping factors agrees with the
ghost coefficients. At a zero-residue visit,
\[
 \varrho^2 A_j(p,0)=1-\eta_j,\qquad
 \varrho D_j(p,0)=-\eta_j,\qquad
 \varrho C_j(p,0)\nu_g(p)=-\eta_jm_p.
\]
A retained pending copy receives the factors from the adjacent
incoming and outgoing edges. A destroyed copy receives the
incoming factor, and a newborn copy receives the outgoing factor.
Off zero, every such damping factor is one. These identities
recover the corresponding lifespan terms with the initial and
terminal pending memories empty.

For use below, let \(E\) denote one complete edge on this weighted
memory space, including the small physical labels, both endpoint
permutations, the original free-array sum and its coefficients.
Let \(E(\beta_s,\beta_r)\) display its store and retrieval factors.
Write
\[
 C=E(0,0),\qquad
 P=E(\beta_s,\beta_r)-E(\beta_s,0),\qquad
 S_1=E(\beta_s,0)-E(0,0).
\]
These are classes of traces on the same space, and \(E=C+P+S_1\).
Define
\[
 \Lambda=\max_{p\in\bigcup_{g\in\BB}\PP_g}b_p^{-1},\quad
 K=\sum_\nu\norm{c_\nu}_\infty,\quad t=(m+1)s_B,
\]
\[
 C_{\rm cond}=\prod_{g\in\SSS}\frac1{(1-q)V_g},\qquad
 C_{\rm row}=\prod_{g\in\SSS}\frac1{(1-\sqrt q)V_g}.
\]
Put \(T_0=m+1\), \(\vartheta=1-1/(2T_0)\), and
\[
 \mathfrak C(\Lambda,\vartheta)
 =\left[
  \max\left\{1,\,
      (2\vartheta^{-T_0})^2
       \Lambda(1+16)
       \left(\Lambda+\frac1{16(1-\vartheta)}\right)\right\}
    \right]^{T_0},\qquad
 C_{\rm mem}=\mathfrak C(\Lambda,\vartheta)^{s_B}.
\]

\begin{lemma}[Complete-edge estimate]\label{lem:gm-complete-edge}
Suppose \(\norm{\mathcal T_\zeta(\Theta)}\le\epsilon\) for every
\(\Theta\in\R\), and \(p\nmid k\) for every big prime.
For the actual two-scale groups, sufficiently large \(L\) gives
\begin{align}
 \norm E\le{}&
 C_{\rm cond}\left\{\epsilon+K(\Lambda^t-1)
                           +K\Lambda^t b_{\rm col}\right\}
       +4K C_{\rm row} C_{\rm mem}
                      \sqrt{\frac{B_0}{(J+1)^{s_S}}},       \label{eq:gm-complete-edge}\\
 b_{\rm col}={}&\frac{2m(J+m+2)s_B}{P_*}.
\end{align}
The estimate holds for both orientations and for every finite position
window.
\end{lemma}

\begin{proof}
\medskip\noindent\emph{The weighted completion map.}

We describe the clean edge in the notation of
Lemma~\ref{lem:gm-complete-edge}. Here \(M=J+1\), the fresh law is
\(\nu_g(p)=\mu_g(p)b_p^{-1}\), and the memory cutoff is \(B_0\).
Let
\[
 \mathcal A_B=\prod_{g\in\BB}\PP_g^M,\qquad
 w_B(\mathbf a)=\prod_{g\in\BB}\prod_{i=1}^M\nu_g(a_{g,i}),
\]
and let \(\mathcal A_B^{\rm inj}\) be the subset on which the entries
in each group are distinct. A memory \(\mathfrak m\) is a multiset of
pairs \((p,r)\), with \(p\) in a big group and \(r\in\Z/p\Z\), whose
cardinality is at most \(B_0\). Write
\[
 \pi(\mathfrak m)=
 \prod_{g\in\BB}\prod_{p\in\PP_g}\prod_{r\bmod p}
       \frac{\nu_g(p)^{\mathfrak m(p,r)}}{\mathfrak m(p,r)!},
 \qquad Z(\mathfrak m)=\sum_{g\in\BB}\sum_{p\in\PP_g}\mathfrak m(p,0).
\]
The small physical space \(\mathcal V_S\) consists of
\(u=(z,\mathbf p_S)\), where \(z\in\mathcal W\), all the labels divide
\(z\), and the \(M\) labels in each small group are distinct. Put
\[
 \tau_S=\prod_{g\in\SSS}V_g^{-M},\qquad
 \alpha_S=\prod_{g\in\SSS}V_g^{-1},\qquad
 d_S(u)=q^{(\omega_S(z)-Ms_S)/2}.
\]
Thus the joint state space and its mass are
\[
 \mathcal X=\mathcal V_S\times\mathcal A_B^{\rm inj}\times\mathcal M_{B_0},
 \qquad
 m_X(u,\mathbf a,\mathfrak m)=\tau_S w_B(\mathbf a)\pi(\mathfrak m).
\]
All inner products below are conjugate-linear in the first variable.
In particular,
\[
 \langle f,g\rangle_X=
 \sum_{u,\mathbf a,\mathfrak m}
 \tau_S w_B(\mathbf a)\pi(\mathfrak m)
 \overline{f(u,\mathbf a,\mathfrak m)}g(u,\mathbf a,\mathfrak m).
\]

Record the first \(J\) small labels by
\[
 \mathbf d(u)=(p_{g,i})_{g\in\SSS,\ 1\le i\le J},\qquad
 \Xi=\prod_{g\in\SSS}\PP_g^J,\qquad
 d(\mathbf d)=\prod_{g\in\SSS}\prod_{i=1}^Jd_{g,i}.
\]
The ambient prefix space \(\Xi\) contains every ordered tuple.

We choose an exact position circle before defining the target space.
Let \(\Delta\) be the finite set of all integers
\(\pm kD_\nu(\mathbf p,\mathbf r)\), with \(\nu\) ranging over the complete
pattern family and \(\mathbf p,\mathbf r\) over their full ordered label
spaces. Set
\[
 N=1+\max_{z,z'\in\mathcal W,\ \delta\in\Delta\cup\{0\}}
                    |z'-z-\delta|,
\]
where the maximum of an empty set is zero. For every relevant edge,
\begin{equation}\label{eq:gm-completion-no-alias}
 z'=z+\delta\pmod N\quad\Longleftrightarrow\quad z'=z+\delta.
\end{equation}
Indeed, the difference is divisible by \(N\) and has absolute value less
than \(N\). The case \(\delta=0\) also proves that
\(\iota\colon\mathcal W\to\Z/N\Z\), \(z\mapsto z\bmod N\), is injective.
The set \(\Delta\) includes the arrays introduced by zero extension and
both endpoint permutation averages.

The completion target is
\[
 \mathcal T=\Xi\times\Z/N\Z\times\mathcal A_B\times\mathcal M_{B_0},
 \qquad
 m_T(\mathbf d,\bar z,\mathbf a,\mathfrak m)=w_B(\mathbf a)\pi(\mathfrak m).
\]
Prefix and position carry counting measure. Define
\begin{equation}\label{eq:gm-completion-map}
 (\mathcal Jf)(\mathbf d,\bar z,\mathbf a,\mathfrak m)=
 \sqrt{\tau_S\alpha_S}
 \sum_{\substack{u\in\mathcal V_S\colon\ \mathbf d(u)=\mathbf d\\
                                      \iota(z(u))=\bar z}}
       d_S(u)f(u,\mathbf a,\mathfrak m)
\end{equation}
when \(\mathbf a\in\mathcal A_B^{\rm inj}\), and give it value zero for
other \(\mathbf a\). Empty fibres also have value zero. This formula
keeps the small-label divisibility and distinctness conditions inside
the summation. The weighted adjoint is
\begin{equation}\label{eq:gm-completion-adjoint}
 (\mathcal J^*F)(u,\mathbf a,\mathfrak m)=
       \sqrt{\frac{\alpha_S}{\tau_S}}\,d_S(u)
       F(\mathbf d(u),\iota(z(u)),\mathbf a,\mathfrak m).
\end{equation}
Indeed, direct expansion gives
\[
 \sum_{t\in\mathcal T}m_T(t)\overline{(\mathcal Jf)(t)}F(t)
 =\sum_{x\in\mathcal X}m_X(x)\overline{f(x)}
       \sqrt{\frac{\alpha_S}{\tau_S}}d_S(u)F(\operatorname{tag}x),
\]
since \(m_X=\tau_Sm_T\) on the fibre of the displayed tag.
In particular, if \(U(t,t')\) is a row kernel on \(\mathcal T\), then
\begin{equation}\label{eq:gm-completion-kernel}
 (\mathcal J^*U\mathcal J)(x,x')=
    \alpha_S d_S(u)d_S(u')\,U(\operatorname{tag}x,\operatorname{tag}x').
\end{equation}
Thus the two completion factors give exactly the original small target
normalization and the two small endpoint damping factors.

For a fixed \((\mathbf d,\bar z)\), the position \(z\) is unique if the
fibre is nonempty. Put \(n_g=\omega_{\PP_g}(z)-J\). There are \(n_g\)
choices for the final label in group \(g\), and, for an admissible prefix, consequently
\[
 \sum_{u\text{ in the fibre}}d_S(u)^2
       =\prod_{g\in\SSS}n_gq^{n_g-1}.
\]
For \(n\ge1\),
\[
 nq^{n-1}\le\sum_{r=0}^{n-1}q^r\le\frac1{1-q}.
\]
If one of the required choices is absent, the fibre contributes zero.
It follows that
\begin{equation}\label{eq:gm-completion-fibre}
 \alpha_S\sum_{u\text{ in the fibre}}d_S(u)^2
       \le\prod_{g\in\SSS}\frac1{(1-q)V_g}=C_{\rm cond}.
\end{equation}
Cauchy--Schwarz in each fibre, followed by summation with the unchanged
weights \(w_B(\mathbf a)\pi(\mathfrak m)\), now gives
\begin{equation}\label{eq:gm-completion-energy}
 \|\mathcal Jf\|_T^2\le C_{\rm cond}\|f\|_X^2,
 \qquad \|\mathcal J\|^2\le C_{\rm cond}.
\end{equation}
\medskip\noindent\emph{The exact clean kernel on the completion space.}

Let \(\Pi_B\) and \(\Pi_S\) be the products of the slot-permutation
groups over the big and small groups, and put \(\Pi_G=\Pi_S\times\Pi_B\). For an array \(\mathbf a\), write
\(\mathbf a^\sigma_{g,i}=a_{g,\sigma_g(i)}\).
The independent big endpoint averages remain inside the following
kernel. Fix \(\mathbf d\in\Xi\), and write \(d=d(\mathbf d)\).
For a pattern \(\nu\), put
\[
 w_\nu(\mathbf r)=\prod_{g\in\BB}\prod_{i\in C_{\nu,g}}\mu_g(r_{g,i}),
 \qquad
 \nu_{U_\nu}(\mathbf b)=
       \prod_{g\in\BB}\prod_{i\in U_{\nu,g}}\nu_g(b_{g,i}).
\]
Let \(G_\nu(\mathbf a,\mathbf b,\mathbf r)\) be the indicator that all
shared big coordinates agree and that every free label differs from
every source and target label in its group. It imposes the original
free-label exclusions and allows free labels to repeat one another.
Let \(T_h\) translate a position by \(h\bmod N\) and each residue of a
pending particle \((p,r)\) by \(h\bmod p\), with multiplicities preserved.
Define the row kernel
\begin{align}
 U_{\mathbf d}\bigl((\bar z,\mathfrak m,\mathbf a),
                    (\bar z',\mathfrak m',\mathbf b)\bigr)
 ={}&\frac1{|\Pi_B|^2}
 \sum_{\sigma,\tau\in\Pi_B}\sum_\nu\sum_{\mathbf r}
 w_\nu(\mathbf r)\nu_{U_\nu}(\mathbf b^\tau)
 G_\nu(\mathbf a^\sigma,\mathbf b^\tau,\mathbf r)\notag\\
 &\quad\cdot c_\nu(\mathbf a^\sigma,\mathbf b^\tau,\mathbf r)
 (dD)^{i\zeta}e(\theta kdD)
  \ind_{(\bar z',\mathfrak m')=T_{kdD}(\bar z,\mathfrak m)}.
                                                        \label{eq:gm-completion-core}
\end{align}
Here \(D=D_{\nu,B}(\mathbf a^\sigma,\mathbf r)\) in each summand.
The full operator \(U\) is the direct sum of these kernels over
\(\mathbf d\). Its mass on each component is
\(w_B(\mathbf a)\pi(\mathfrak m)\), with counting measure in \(\bar z\).

Let \(P_S\) average the small-label slot permutations on \(\mathcal X\),
and let \((D_\varrho f)(x)=\varrho^{Z(\mathfrak m)}f(x)\).
Both are contractions for the displayed mass. The exact clean identity is
\begin{equation}\label{eq:gm-clean-exact-completion}
                 C=D_\varrho P_S\mathcal J^*U\mathcal J P_S D_\varrho.
\end{equation}
To check it, expand the two factors \(P_S\), the two factors in
\eqref{eq:gm-completion-kernel}, and the kernel
\eqref{eq:gm-completion-core}. Equality of the prefix indices is the
small shared-coordinate condition. The full dilation equals
\(d(\mathbf d)D_{\nu,B}\), since small groups have empty replacement
sets. Their free-label spaces are singletons and contribute weight one.
The big target factor is precisely the ordered fresh law
\(\nu_{U_\nu}\). The two factors from \(D_\varrho\) are the original pending-zero
damping factors. Formula~\eqref{eq:gm-completion-no-alias} recovers the
integer position equation from the torus equation. Finally,
\(|\Pi_S|^{-2}|\Pi_B|^{-2}=|\Pi_G|^{-2}\), so every original endpoint
permutation and its normalization is present.
The all-fresh trace leaves the pending cardinality unchanged. Hence its
intermediate cutoff is the same \(B_0\) throughout this identity.

\medskip\noindent\emph{An explicit isometric Fourier lift.}

Choose a positive integer \(N_1\) divisible by \(N\) and by every big
prime, for example \(N_1=N\prod_{g\in\BB}\prod_{p\in\PP_g}p\).
Put \(A_{N_1}=\Z/N_1\Z\) and
\(Y=(\Z/N\Z)\times\mathcal M_{B_0}\).
Then \(T_a\), \(a\in A_{N_1}\), is a well-defined action on \(Y\), and
\begin{equation}\label{eq:gm-action-mass}
 T_{a+b}=T_bT_a,\qquad
 \pi(T_a\mathfrak m)=\pi(\mathfrak m).
\end{equation}
The second equality follows by permuting the residue classes of each
fixed prime. The numerator and the multiplicity factorials are both
preserved.

Let \(\mathcal H_\nu=L^2(\mathcal A_B,w_B)\), and regard a function on
\(Y\times\mathcal A_B\) as a function on \(Y\) with values in
\(\mathcal H_\nu\). The orbit lift is
\[
 (\mathcal L F)(a,y)=F(T_a y),\qquad a\in A_{N_1}.
\]
Give \(A_{N_1}\) the probability measure \(N_1^{-1}\) and \(Y\) the mass
\(\pi(y)=\pi(\mathfrak m)\). Direct reindexing gives
\begin{equation}\label{eq:gm-orbit-isometry}
 \frac1{N_1}\sum_{a\in A_{N_1}}\sum_{y\in Y}\pi(y)
       \|F(T_a y)\|_{\mathcal H_\nu}^2
   =\sum_{y\in Y}\pi(y)\|F(y)\|_{\mathcal H_\nu}^2.
\end{equation}
For an \(\mathcal H_\nu\)-valued function \(F\) on \(A_{N_1}\), use
\[
 \widehat F(\chi)=\frac1{N_1}\sum_{a\in A_{N_1}}\overline{\chi(a)}F(a).
\]
For \(a,b\in A_{N_1}\), the geometric sum gives
\[
 \sum_{j=0}^{N_1-1} e\!\left(\frac{j(a-b)}{N_1}\right)
     =N_1\ind_{a=b}.
\]
Expanding squared norms and using this identity gives
\begin{equation}\label{eq:gm-normalized-parseval}
 \sum_\chi\|\widehat F(\chi)\|_{\mathcal H_\nu}^2
       =\frac1{N_1}\sum_a\|F(a)\|_{\mathcal H_\nu}^2,
 \qquad
 \widehat{F(\cdot+h)}(\chi)=\chi(h)\widehat F(\chi).
\end{equation}
These formulas apply to every orbit, with its actual stabilizer and
multiplicity, because the calculation sums over all \(a\in A_{N_1}\).

Slice the complete signed, independently averaged big-label kernel by
its integer dilation \(D\). Denote by \(B_D\) the row operator whose
kernel is
\begin{align*}
 B_D(\mathbf a,\mathbf b)
 =\frac1{|\Pi_B|^2}\sum_{\sigma,\tau\in\Pi_B}\sum_\nu\sum_{\mathbf r}
 &w_\nu(\mathbf r)\nu_{U_\nu}(\mathbf b^\tau)
 G_\nu(\mathbf a^\sigma,\mathbf b^\tau,\mathbf r)\,
 c_\nu(\mathbf a^\sigma,\mathbf b^\tau,\mathbf r)\,D^{i\zeta}\\
 &\hspace{25mm}\cdot\ind_{D_{\nu,B}(\mathbf a^\sigma,\mathbf r)=D}.
\end{align*}
Only finitely many positive \(D\) occur. Formula
\eqref{eq:gm-completion-core} becomes the operator identity
\[
 (U_{\mathbf d}F)(y)
     =\sum_D d^{i\zeta}e(\theta kdD)B_D F(T_{kdD}y).
\]
Applying \(\mathcal L\), relation~\eqref{eq:gm-action-mass} changes the
argument to \(a+kdD\). The Fourier block at a character
\(\chi(a)=e(ja/N_1)\) is therefore exactly
\begin{align}
 \mathcal B_{\mathbf d,\chi}
   &=d^{i\zeta}\sum_D e(\theta kdD)\chi(kdD)B_D\notag\\
   &=d^{i\zeta}\,
       \widetilde{\mathcal T}^{\rm allow}_\zeta
           \!\left(kd\left(\theta+\frac j{N_1}\right)\right).
                                                        \label{eq:gm-exact-fourier-block}
\end{align}
Here \(\widetilde{\mathcal T}^{\rm allow}\) is the literal ideal row
operation with fresh law \(\nu_g\), the original free exclusions, and
both endpoint averages. All pattern terms have already been summed in
this block. The scalar \(d^{i\zeta}\) has modulus one.

The Fourier components of a physical test are
\begin{equation}\label{eq:gm-explicit-J-components}
 \mathcal J_{\mathbf d,\chi,y}f
   =\frac1{N_1}\sum_{a\in A_{N_1}}\overline{\chi(a)}
       (\mathcal J P_S D_\varrho f)(\mathbf d,T_a y,\cdot)
       \quad\hbox{in }\mathcal H_\nu.
\end{equation}
Equations~\eqref{eq:gm-clean-exact-completion}--
\eqref{eq:gm-exact-fourier-block} give the exact pairing
\begin{equation}\label{eq:gm-clean-fourier-pairing}
 \langle f,Cg\rangle_X
   =\sum_{\mathbf d\in\Xi}\sum_\chi\sum_{y\in Y}\pi(y)
       \left\langle \mathcal J_{\mathbf d,\chi,y}f,
         \mathcal B_{\mathbf d,\chi}
           \mathcal J_{\mathbf d,\chi,y}g\right\rangle_{\mathcal H_\nu}.
\end{equation}
Moreover, the exact isometry and Parseval identities give
\begin{equation}\label{eq:gm-J-components-energy}
 \sum_{\mathbf d,\chi,y}\pi(y)
       \|\mathcal J_{\mathbf d,\chi,y}f\|_{\mathcal H_\nu}^2
       =\|\mathcal J P_S D_\varrho f\|_T^2
       \le C_{\rm cond}\|f\|_X^2.
\end{equation}
This is the normalization used at both ends of the pairing.

\medskip\noindent\emph{The tilted law and the original free exclusions.}

Put \(r_g(p)=b_p^{-1}\), and
\(r(\mathbf a)=\prod_{g,i}r_g(a_{g,i})\).
The map
\[
 (\mathcal V F)(\mathbf a)=\sqrt{r(\mathbf a)}F(\mathbf a)
\]
is an isometry from \(\mathcal H_\nu\) to the harmonic space
\(\mathcal H_B\), and commutes with every slot permutation.
On the shared-coordinate support, conjugation by \(\mathcal V\) changes
a pattern's harmonic row kernel by the multiplier
\begin{align*}
 \sqrt{\frac{r(\mathbf a)}{r(\mathbf b)}}
       \prod_{g\in\BB}\prod_{i\in U_{\nu,g}}r_g(b_{g,i})
   &=\sqrt{\prod_{g\in\BB}\prod_{i\in U_{\nu,g}}
                       r_g(a_{g,i})r_g(b_{g,i})}.
\end{align*}
The shared-coordinate factors cancel exactly. The multiplier lies in
\([1,\Lambda^t]\), with \(t=(m+1)s_B\), so its difference from one has
weighted row and reversed-column bounds at most
\(K(\Lambda^t-1)\).

For the exclusion error, fix a source array. A free draw in group \(g\)
can coincide with one of its \(M\) source coordinates or one of the
\(t_{\nu,g}\) newly integrated target coordinates. The remaining target
coordinates are copied source coordinates. Under the harmonic laws,
each of these events has probability at most
\(\kappa_g=\max_{p\in\PP_g}\mu_g(p)\).
The union bound gives
\[
 b_{\rm col}\ge
 \max_\nu\sum_{g\in\BB}|C_{\nu,g}|(M+t_{\nu,g})\kappa_g.
\]
The same calculation with source and target interchanged gives the
reversed-column estimate. The tilt multiplier adds a factor at most
\(\Lambda^t\). Weighted Schur estimates therefore show, uniformly in
\(\Theta\),
\begin{equation}\label{eq:gm-tilted-allowed-comparison}
 \left\|\mathcal V\widetilde{\mathcal T}^{\rm allow}_\zeta(\Theta)
                  \mathcal V^{-1}-\mathcal T_\zeta(\Theta)\right\|
 \le K(\Lambda^t-1)+K\Lambda^t b_{\rm col}.
\end{equation}
Consequently, the ideal estimate and
\eqref{eq:gm-clean-fourier-pairing}--\eqref{eq:gm-J-components-energy}
give
\[
 \|C\|\le C_{\rm cond}
       \{\epsilon+K(\Lambda^t-1)+K\Lambda^t b_{\rm col}\}.
\]

The opposite orientation is the adjoint for the original mass. For a
row kernel on \(\mathcal X\), that adjoint has coefficient
\[
 K^*(x,y)=\frac{m_X(y)}{m_X(x)}\overline{K(y,x)}.
\]
On the shared-coordinate support one has the exact active-mass identities
\[
 w_B(\mathbf a)\nu_{U_\nu}(\mathbf b)
       =w_B(\mathbf b)\nu_{U_\nu}(\mathbf a),\qquad
 D_{\nu,B}(\mathbf a,\mathbf r)
       =D_{\nu,B}(\mathbf b,\mathbf r).
\]
The first follows by separating the shared and unshared factors in
\(w_B\). The second follows because every source label occurring in
\(D_{\nu,B}\) is shared. The free-exclusion indicator is symmetric in
the two endpoint arrays. Slot permutations preserve \(w_B\), and
\(\pi(T_h\mathfrak m)=\pi(\mathfrak m)\). These equalities verify the
weighted-adjoint formula term by term, including the original free law.
Swapping endpoints conjugates the coefficient and phase, interchanges
the two independent endpoint averages, and changes \(T_h\) to \(T_{-h}\).
Thus the reverse Fourier block is explicitly
\[
 \mathcal B^-_{\mathbf d,\chi}
  =d^{-i\zeta}\sum_D e(-\theta kdD)\overline{\chi(kdD)}B_D^*
  =(\mathcal B^+_{\mathbf d,\chi})^*.
\]
It has the same norm, and the same completion and Parseval estimates
therefore give the identical clean bound in both orientations.

For \(P\), freeze the pattern, the free labels, the big part of the
source permutation, and the entire target permutation. The remaining
small source permutations choose one omitted slot in each small
group, uniformly among \((J+1)^{s_S}\) choices.
Let \(U\) be the product of the omitted primes, and let \(S_S\) be
the product of all small source labels. A pending particle
\((p,z)\), eligible at big dilation \(D_B\), can reach residue zero
only if
\[
 zU+(\pm k)D_BS_S=0\pmod p.
\]
The second term is nonzero. Every omission product is below \(p\),
since
\[
 U\le\exp(s_SL^{36/100})<\exp(L^{39/100})\le p.
\]
Unique factorization and the distinct small labels make these
omission products distinct. Each eligible pending particle
therefore permits at most one omission choice. A multiset of size
at most \(B_0\) permits at most \(B_0\) choices.
Newly stored particles have nonzero translated residue and supply
no additional promotion choices.

The positive full edge and its zero-retrieval version each have
the row and reversed column bounds just computed. Their difference
costs a factor \(2\). Averaging the source-supported kernels gives
a row bound multiplied by \(B_0/(J+1)^{s_S}\), while preserving
the column bound. Schur's test gives
\[
 \norm P\le2K C_{\rm row}C_{\rm mem}
                 \sqrt{B_0/(J+1)^{s_S}}.
\]
The mass-weighted adjoint swaps store and retrieval factors and
reverses the edge orientation. Applying the same argument to it
gives the identical bound for \(S_1\). Adding the three bounds
proves \eqref{eq:gm-complete-edge}.
\end{proof}

For fixed \(m,C_1\), \eqref{eq:gm-tilt-bounds} gives
\(\Lambda^t-1=L^{O(1)}e^{-L^{39/100}}\) and the same type of bound
for \(b_{\rm col}\). Also
\[
 C_{\rm cond},C_{\rm row}\le L^{1/5},\qquad
 C_{\rm mem}\le L^{C_m},\qquad
 C_m=\frac7{100}(m+1)\log\bigl(68(m+17)\bigr).
\]
The last bound follows by substituting
\(\vartheta^{m+1}\ge1/2\) and \(\Lambda\le2\) in the Schur constant.
If \(B_0=\lceil L^2\rceil\), the final term in
\eqref{eq:gm-complete-edge} is at most
\[
 4\sqrt2\,L^{C_1+1/5+C_m+1-(9/400)\log(J+1)}.
\]
Consequently, for every prescribed \(G>0\), a sufficiently large
fixed \(J\), chosen after \(m,C_1,G\), gives
\begin{equation}\label{eq:gm-good-edge}
 \norm E\le L^{-G}
 \quad\hbox{if}\quad
 \sup_\Theta\norm{\mathcal T_\zeta(\Theta)}
                         \le L^{-(G+3)}.
\end{equation}
For example it suffices to require
\[
 \frac9{400}\log(J+1)
       \ge G+\max(C_1,0)+\frac15+C_m+4.
\]
The constants governing the powers of \(L\) have already been fixed.

\subsection{The signed expansion and its boundary mass}

Use \(B_0=\lceil L^2\rceil\), and let
\[
 \mathcal I=(\BB\times\{1,\ldots,M\})
       \sqcup(\{0,\ldots,n-1\}\times\BB\times\{1,\ldots,M\})
       \sqcup(\{0,\ldots,n\}\times\{0,\ldots,B_0-1\}).
\]
The three parts label initial births, fresh edge births in original
slots, and ordered fresh ghost births.
A history follows the order
\[
 G_0,E_0,G_1,E_1,\ldots,E_{n-1},G_n.
\]
It records each full edge choice and its store mask, both endpoint
permutations, the original free tuple, the complete target labels
and every fresh or retrieval choice. Each ghost records all retention
counts and its ordered fresh batch.
Stored, retained and retrieved occurrences preserve their earlier
birth. The corresponding addresses record precisely the fresh
occurrences.

Assign a distinct symbol \(\bot_a\) to every unused address \(a\).
For a history \(h\), let \(\widehat p_h(a)\) be its performed tagged
prime, or \(\bot_a\) when unused. Define
\[
 \Delta_\sigma(h)=
   \prod_{a\in\mathcal I}
       \ind_{\widehat p_h(\sigma a)=\widehat p_h(a)},\qquad
 r(\sigma)=|\mathcal I|-\#\{\text{cycles of }\sigma\}.
\]
The cycle count includes the fixed points.
The determinant identity gives
\begin{equation}\label{eq:gm-determinant}
 \sum_{\sigma\in\operatorname{Sym}(\mathcal I)}
         \operatorname{sgn}(\sigma)\Delta_\sigma(h)
 =\ind_{\text{all performed birth primes are distinct}}.
\end{equation}
Indeed, the matrix with entries
\(\ind_{\widehat p_h(a)=\widehat p_h(b)}\) is the identity when
all values are distinct, and has two equal rows otherwise.
The unused symbols contribute identity rows.

Let
\[
 Q_S=\prod_{g\in\SSS}\prod_{p\in\PP_g}p,\qquad
 \tau_S=\prod_{g\in\SSS}V_g^{-M}.
\]
For each \(z\in[0,Q_S)\cap\Z\), let \(W_\sigma(z)\) be the sum of
the original history weights multiplied by \(\Delta_\sigma\),
with initial coefficient
\[
 L_z(x)=\ind_{\operatorname{position}(x)=z}
        \ind_{\mathrm{pending}(x)=\varnothing}
        \prod_{p\text{ initially active}}\frac{m_p}{V_{g(p)}}
\]
and terminal coefficient
\[
 R_z(x)=\ind_{\operatorname{position}(x)=z}
                         \ind_{\mathrm{pending}(x)=\varnothing}.
\]
The terminal active labels and the terminal set of previously used
primes are summed freely.
Each \(W_\sigma(z)\) retains the operational zero guards and the
factor \(\Delta_\sigma\). Global distinctness of performed births is
supplied by \eqref{eq:gm-determinant} after the signed sum.
Write
\begin{equation}\label{eq:gm-normalized-rank}
 w_\sigma=\beta\frac{\tau_S}{Q_S}
                  \sum_{0\le z<Q_S}W_\sigma(z),\qquad
 \mathfrak p_n=\sum_\sigma\operatorname{sgn}(\sigma)w_\sigma.
\end{equation}
Equations \eqref{eq:gm-orphan-expansion} and
\eqref{eq:gm-active-expansion}, followed by
\eqref{eq:gm-determinant}, identify \(\mathfrak p_n\) with the
capped memory expansion of the original independent-residue moment.

Here is the boundary normalization in \eqref{eq:gm-normalized-rank}.
For this calculation suppose
\([0,Q_S)\cap\Z\subseteq\mathcal W\), as the window below will satisfy.
Let \(C_z\) count the small physical label arrays at \(z\), and put
\[
 S_0=\sum_{\substack{\mathbf p_B\\
                  \text{distinct within each group}}}
              \prod_{g\in\BB}\prod_{i=1}^M\nu_g(p_{g,i}).
\]
For the row-kernel convention used here, the initial Hilbert vector is
\(\overline{L_z(x)/m_X(x)}\), where \(m_X\) is the state mass.
At empty pending memory this is \(\tau_S^{-1}R_z(x)\).
The terminal Hilbert vector is \(R_z\).
The two boundary vectors therefore have squared norms
\(\tau_S^{-1}S_0C_z\) and \(\tau_SS_0C_z\), respectively.
Their product is \(S_0C_z\).
Averaging the small divisibility conditions over their complete
period gives
\begin{equation}\label{eq:gm-boundary}
 \frac{\tau_S}{Q_S}\sum_{0\le z<Q_S}C_z
   =\prod_{g\in\SSS}
      \sum_{\substack{p_1,\ldots,p_M\in\PP_g\\\text{distinct}}}
             \prod_{i=1}^M\mu_g(p_i)\le1.
\end{equation}
Thus the normalized product of boundary norms is at most
\(\beta S_0\le S_0\).
Moreover, \eqref{eq:gm-tilt-bounds} gives
\begin{equation}\label{eq:gm-initial-two}
 S_0\le
       \left(1+\frac{2(n+1)}{P_*}\right)^{Ms_B}\le2
\end{equation}
for each fixed \(J\) and sufficiently large \(L\).

\begin{lemma}[Rank bounds]\label{lem:gm-rank-bounds}
Fix \(m,C_1\), and choose a constant \(C_a\ge0\), independent of \(J\),
large enough to dominate the absolute edge row bounds and the
phase-modified edge bounds. Put \(C_h=C_a+8\).
For each fixed \(J\), sufficiently large \(L\) gives
\begin{align}
 |w_\sigma|
    &\le2L^{C_h(n+1)}
                 \left(\frac{64}{P_*}\right)^{r(\sigma)}, \label{eq:gm-high-rank}\\
 |w_\sigma|
    &\le L\,L^{(-G+8)n+8+2r(\sigma)(G+C_a)}
       \quad\hbox{under \eqref{eq:gm-good-edge}}.           \label{eq:gm-low-rank}
\end{align}
All thresholds are uniform in the finite coefficient family subject to
its stated bound, in the phases, and in the permitted translations.
\end{lemma}

\begin{proof}
Put \(T_0=m+1\), \(v=16\), and \(\varrho=1/2\). We use the
nonnegative weight
\[
 \mathfrak w(x)=v^{|S(x)|},
\]
where \(S(x)\) is the pending multiset of the memory state \(x\).
The active labels and the small physical vertex remain part of \(x\).
All sums below retain the original finite choice spaces. In particular,
a complete edge choice specifies both endpoint permutations, its
pattern, its ordered free array, its target, its source-store mask,
and each target-slot fresh or retrieval decision.

\paragraph{Chronological pivots and performed addresses.}
Fix an order on the big groups. Order the potential birth addresses
by placing all initial addresses first, followed by
\[
 G_0,E_0,G_1,E_1,\ldots,E_{n-1},G_n.
\]
Within an edge, use the fixed group order and decreasing original
unshared-slot order. Within a ghost, use increasing position in its
ordered fresh batch. This is the order in which the corresponding
fresh choices are made.

In every nontrivial cycle \(C\) of \(\sigma\), choose its least address
\(a_C\). Define
\[
 \mathcal D_\sigma=\bigcup_{|C|>1}(C\setminus\{a_C\}),\qquad
 \operatorname{piv}(a)=a_C\quad(a\in C\setminus\{a_C\}).
\]
Then
\begin{equation}\label{eq:gm-hr-dependent-count}
 |\mathcal D_\sigma|=\sum_C(|C|-1)=r(\sigma),\qquad
 \operatorname{piv}(a)<a\quad(a\in\mathcal D_\sigma).
\end{equation}
On the event \(\Delta_\sigma=1\), every moved address is performed.
Indeed, the value of an unused address is its own symbol \(\bot_a\),
which occurs at that address alone. The performed tagged prime is
constant on each nontrivial cycle.

The initial labels are distinct within every group, and the prime
groups are disjoint. Their tagged values are consequently all
distinct. If a cycle contains two initial addresses, its contribution
to \(W_\sigma(z)\) is zero. For every remaining \(\sigma\), a cycle
containing an initial address has that address as its pivot. Thus
every member of \(\mathcal D_\sigma\) belongs to a fresh edge or ghost
birth. Write
\[
 r_i^{E}=|\mathcal D_\sigma\cap\mathcal I(E_i)|,
 \qquad r_j^{G}=|\mathcal D_\sigma\cap\mathcal I(G_j)|.
\]
These integers depend on \(\sigma\) and the potential address sets,
and satisfy
\begin{equation}\label{eq:gm-hr-owner-count}
 \sum_{i=0}^{n-1}r_i^{E}+\sum_{j=0}^nr_j^{G}=r(\sigma).
\end{equation}

A record \(\mathcal R\) stores the tagged prime at each earlier
performed address. Initialize it with all the initial labels. After
a fresh draw at address \(a\), first test the required equality and
then write its value at \(a\). All earlier entries remain available
through stores, translations, retentions, retrievals and deaths.

For an operation \(o\), its conditional guard \(\mathcal G_o\)
requires every address in
\(\mathcal D_\sigma\cap\mathcal I(o)\) to be performed. At each such
fresh address \(a\), it also requires
\begin{equation}\label{eq:gm-hr-record-test}
 p(a)=\mathcal R\bigl(\operatorname{piv}(a)\bigr),
\end{equation}
using the record immediately before that draw. The test fails if its
pivot entry is unavailable or belongs to a different group. On a
history with nonzero original coefficient, induction through the
chronological order shows that \(\Delta_\sigma=1\) implies all these
conditional guards. Histories with zero coefficient contribute zero
to the estimate.

The performed requirement fixes the number of prescribed draws in
every contributing local sum. For an edge, a dependent original slot
must lie in that pattern's unshared set and must use the fresh
alternative. For a ghost of length \(b\), every dependent ghost
address must have index less than \(b\). In either case an omitted
dependent address makes the conditional contribution zero.

\paragraph{One target-slot sum.}
For a big group \(g\), let
\[
 \mathcal Z_g=\{(p,r):p\in\PP_g,\ r\in\Z/p\Z\},\qquad
 z_g(S)=\sum_{p\in\PP_g}S(p,0).
\]
In this one-group calculation, \(S\) denotes the component of the
pending multiset in \(\mathcal Z_g\). The exact fresh weight is
\(\nu_g(p)=m_p/V_g\). By
\eqref{eq:gm-tilt-bounds},
\begin{equation}\label{eq:gm-hr-fresh-mass}
 \sum_{p\in\PP_g}\nu_g(p)\le2,
 \qquad \nu_g(p)\le\frac4{P_*}.
\end{equation}
For a fixed displacement, the store and retrieval factors satisfy
\[
 \beta_s(p)=\ind_{p\nmid D_B},\qquad
 \beta_r(p)=V_g^{-1}\ind_{p\nmid D_B},\qquad
 0\le\beta_s(p),\beta_r(p)\le2.
\]
Set
\[
 \vartheta=1-\frac1{2(T_0+1)},\qquad
 \Phi_k(S)=\vartheta^{kz_g(S)}v^{|S|},\qquad 0\le k\le T_0.
\]
Bernoulli's inequality gives
\(\vartheta^{T_0}\ge1-T_0/(2(T_0+1))>1/2=\varrho\).

At an unprescribed target slot, the exact two alternatives, applied
to a nonnegative future function \(F\), are
\begin{equation}\label{eq:gm-hr-slot-action}
 \sum_{p\in\PP_g}\left\{
   \nu_g(p)F(S,\mathcal R[a\mapsto p])
   +\beta_r(p)S(p,0)
       F(S-[(p,0)],\mathcal R)\right\}.
\end{equation}
Terms with \(S(p,0)=0\) in the second summand are zero. The
multiplicity \(S(p,0)\) is the original retrieval multiplicity.
At a prescribed slot, the sum consists of the fresh term with the
value in \eqref{eq:gm-hr-record-test}.

The fresh part of \eqref{eq:gm-hr-slot-action}, with future weight
\(\Phi_{k+1}\), is at most \(2\Phi_k(S)\). Each one-slot application
has \(0\le k<T_0\). For the retrieval part,
write \(h=z_g(S)\). If \(h\ge1\), then
\begin{align}
 &\sum_p\beta_r(p)S(p,0)\Phi_{k+1}(S-[(p,0)]) \notag\\
 &\hspace{12mm}\le
  2h\vartheta^{(k+1)(h-1)}v^{|S|-1}
  \le\frac{2\vartheta^{-k}}{v(1-\vartheta)}\Phi_k(S).
                                                        \label{eq:gm-hr-retrieval}
\end{align}
For the last inequality, use
\[
 h\vartheta^{h-1}
   \le\sum_{a=0}^{h-1}\vartheta^a\le\frac1{1-\vartheta}.
\]
When \(h=0\), the retrieval sum is zero. Hence every unprescribed
slot costs at most
\begin{equation}\label{eq:gm-hr-slot-constant}
 H_{T_0}=2+\frac{2\vartheta^{-T_0}}{v(1-\vartheta)}.
\end{equation}
A prescribed slot costs at most
\[
 \nu_g\!\left(\mathcal R(\operatorname{piv}(a))\right)
       \Phi_{k+1}(S)
 \le\delta\Phi_k(S),\qquad
 \delta=\frac{64}{P_*},
\]
by \eqref{eq:gm-hr-fresh-mass}. These inequalities also apply when the
future function depends on all the active labels and on the entire
updated record. Namely, first bound that future function uniformly by
a constant times \(\Phi_{k+1}\), and then apply the displayed sums.
The record in a prescription is fixed before the corresponding fresh
sum is taken.

\paragraph{The complete conditional edge row.}
Fix the chronological source, the two endpoint permutations, the
pattern, and the full free tuple. The displacement uses only the
shared labels and that free tuple. Retain the shared-label and
position guards at this stage. On a nonzero original scalar they
identify the shared labels at the two endpoints. In particular, a
reversed edge has the same source-determined displacement after
interchanging its endpoint permutations and replacing \(k\) by
\(-k\). Thus both the translation by the full displacement and the
eligibility product \(D_B\) are fixed before any target fresh draw.

For the chosen pattern, list its unshared original slots increasingly
and write \(t_g\le T_0\) for their number. A source-store mask
\(\alpha=(\alpha_{g,a})\) inserts the indicated old source labels at
residue zero. If \(S^\alpha\) is the resulting multiset, then
\[
 |S^\alpha|=|S|+\sum_{g,a}\alpha_{g,a}.
\]
Translate this multiset by the full displacement and process the
target slots in decreasing original order, group by group. Translation
preserves its cardinality. The terminal damping of group \(g\)
satisfies
\[
 \varrho^{z_g(S')}v^{|S'|}\le\Phi_{t_g}(S').
\]
Pulling this inequality backwards through the \(t_g\) exact slot
sums, using \eqref{eq:gm-hr-retrieval}, gives
\begin{equation}\label{eq:gm-hr-group-slot-product}
 v^{|S^\alpha|}
 \prod_g\prod_{a=1}^{t_g}
 \begin{cases}
  \delta,&\text{the original address is dependent},\\
  H_{T_0},&\text{otherwise}.
 \end{cases}
\end{equation}
The source damping is at most one. Each intermediate cutoff and
each original zero coefficient is still included in the local
choice sum. Enlarging the nonnegative sum by removing a cutoff
preserves this upper bound.

Summing the original source-store masks gives the exact identity
\begin{align}
 &\sum_\alpha
   \left(\prod_{g,a}\beta_s(p^{\rm src}_{g,a})^{\alpha_{g,a}}\right)
        v^{|S|+\sum_{g,a}\alpha_{g,a}} \notag\\
 &\hspace{15mm}=
   v^{|S|}\prod_{g,a}\bigl(1+v\beta_s(p^{\rm src}_{g,a})\bigr)
   \le v^{|S|}\prod_g(1+2v)^{t_g}.                       \label{eq:gm-hr-store-sum}
\end{align}
Here the product convention gives factor one when a slot is not
stored. Repeated particles in the pending multiset keep their full
multiplicities throughout \eqref{eq:gm-hr-retrieval} and
\eqref{eq:gm-hr-store-sum}.

If the conditional guard is possible for this pattern, the number
of prescribed positions in \eqref{eq:gm-hr-group-slot-product} equals
the fixed owner count \(r_i^{E}\). Consequently the memory part of the
edge row is at most
\begin{equation}\label{eq:gm-hr-memory-edge}
 \delta^{r_i^{E}}v^{|S|}K_{T_0}^{s_B},\qquad
 K_{T_0}=
 \left[33\max\left\{1,
       2+\frac{2\vartheta^{-T_0}}{16(1-\vartheta)}\right\}\right]^{T_0}.
\end{equation}
If a dependent original address is absent from the pattern, or its
fresh alternative is absent, the guarded contribution is zero.

It remains to sum the physical data fixed at the start of this
calculation. A complete memory trace fixes the selected target array.
For fixed endpoint permutations, the map from a compatible target
to its small physical vertex and selected target array is injective.
Thus the remaining target sum is bounded by the small-label completion
sum at the source-determined target position.

In a small group there is one unshared slot. If \(h\) eligible primes
divide the target position outside the fixed shared labels, the sum
of its target damping and normalization is at most
\[
 \frac{h(\sqrt q)^{h-1}}{V_g}
 \le\frac1{(1-\sqrt q)V_g}\le\frac{32}{15}.
\]
For \(h=0\) the sum is zero. We may therefore use the uniform bound
\(C_S=(47/15)^{s_S}\), in agreement with the sum of the zeroth and
first target-completion terms.

Bound the original coefficient by \(K_i(\nu)\). The phase has
absolute value one. After the source displacement has been fixed
as above, removing the free-label exclusions enlarges a nonnegative
sum. The original free law and both permutation averages satisfy
\begin{equation}\label{eq:gm-hr-outer-choice-normalization}
 \sum_{\pi_s,\pi_t}\frac1{(M!)^{2s}}
 \sum_\nu K_i(\nu)
 \sum_{\mathbf r}\prod_g\prod_{a\in C_{\nu,g}}\mu_g(r_{g,a})
 =\sum_\nu K_i(\nu).
\end{equation}
The free sum in this formula uses its original ordered space for
each pattern. Combining \eqref{eq:gm-hr-memory-edge}--
\eqref{eq:gm-hr-outer-choice-normalization} proves, for every source
\(x\) and every incoming record \(\mathcal R\),
\begin{equation}\label{eq:gm-hr-complete-edge-row}
 \sum_{c\in\mathcal C_i(x)}
   \mathcal G_{E_i}(x,\mathcal R,c)\,
   |a_i(x,c)|\,\mathfrak w(x_i')
 \le E_i\delta^{r_i^{E}}\mathfrak w(x),\qquad
 E_i=\left(\sum_\nu K_i(\nu)\right)C_SK_{T_0}^{s_B}.
\end{equation}
Here \(a_i\) is the full original edge coefficient, including all
its operational zero guards, and \(x_i'\) is its original next state.
The estimate is uniform in the target-dependent coefficient and
in the incoming active labels and record.

\paragraph{The complete conditional ghost row.}
Put \(\mathcal Z=\bigsqcup_{g\in\BB}\mathcal Z_g\).
Write \(u=(p,r)\), and let \(s_u\) be the incoming multiplicity of
\(u\). For retained counts \(0\le k_u\le s_u\), put
\[
 \mathcal B_j(s,k)=
   \prod_u\binom{s_u}{k_u}A_j(u)^{k_u}D_j(u)^{s_u-k_u}.
\]
For a nonnegative future function \(F\), the original ordered ghost
action is
\begin{equation}\label{eq:gm-hr-ordered-ghost-action}
 \sum_{0\le k\le s}\mathcal B_j(s,k)
 \sum_{b=0}^{B_0-|k|}\frac1{b!}
 \sum_{(u_0,\ldots,u_{b-1})\in\mathcal Z^b}
    \left(\prod_{a=0}^{b-1}C_j(u_a)\nu_{g(u_a)}(p(u_a))\right)
       F\!\left(k+\sum_{a<b}[u_a]\right).
\end{equation}
The other physical coordinates are preserved. The sum includes
repetitions. A fresh histogram \((h_u)\), of total size \(b\), has
\(b!/\prod_uh_u!\) ordered representatives. Thus the factor \(1/b!\)
in \eqref{eq:gm-hr-ordered-ghost-action} gives precisely its original
multiset coefficient \(\prod_u1/h_u!\).

Let \(D_j^{\rm addr}\subseteq\{0,\ldots,B_0-1\}\) be the dependent
ghost positions. The performed guard requires
\(D_j^{\rm addr}\subseteq\{0,\ldots,b-1\}\), so every admissible
batch has exactly \(r_j^{G}\) prescribed coordinates. After including
the output factor \(v\) for each fresh particle, its positive fresh
weight is
\begin{equation}\label{eq:gm-hr-ghost-fresh-fibre}
 \omega_j(p,r)
   =v|C_j(p,r)|\nu_{g(p)}(p)
   =\ind_{r=0}\frac{v}{\varrho}\eta_jm_p.
\end{equation}
In particular,
\[
 \sum_{r\bmod p}\omega_j(p,r)
     =\frac{v}{\varrho}\eta_jm_p\le\delta,
 \qquad
 \sum_{p,r}\omega_j(p,r)
     \le\Lambda_G,\qquad
 \Lambda_G=32\sum_pm_p.
\]
The factor \(V_g\) cancels in \eqref{eq:gm-hr-ghost-fresh-fibre}, and
there is one nonzero residue contribution for each tagged prime.

For fixed retained counts and batch length, integrate the ordered
fresh coordinates backwards, conditioning each time on the entire
earlier prefix and its record. A free coordinate costs at most
\(\Lambda_G\). A prescribed coordinate costs at most \(\delta\).
The resulting bound is
\[
 \sum_{u_0,\ldots,u_{b-1}}
       \ind_{\text{record tests}}\prod_{a<b}\omega_j(u_a)
       \le\delta^{r_j^{G}}\Lambda_G^{b-r_j^{G}}.
\]
It holds uniformly in the initial record, and therefore also when
a pivot belongs to an earlier position of the same batch. Keep the
original factorial and then enlarge the permitted lengths to obtain
\begin{equation}\label{eq:gm-hr-batch-factorial}
 \sum_{b\ge r_j^{G}}\frac{\delta^{r_j^{G}}\Lambda_G^{b-r_j^{G}}}{b!}
  =\delta^{r_j^{G}}\sum_{h\ge0}\frac{\Lambda_G^h}{(h+r_j^{G})!}
  \le\delta^{r_j^{G}}e^\Lambda_G.
\end{equation}
All prescribed positions are fixed potential addresses in this sum.

Finally, the retained-particle sum is the binomial identity
\begin{align}
 \sum_{0\le k\le s}|\mathcal B_j(s,k)|v^{|k|}
   &=\prod_u\bigl(A_j(u)v+|D_j(u)|\bigr)^{s_u}
     \le v^{|s|}.                                      \label{eq:gm-hr-retention}
\end{align}
For nonzero residues the factor in parentheses is \(v\). At zero,
\(1-\eta_j\le1/16\), and hence
\[
 A_j(p,0)v+|D_j(p,0)|
   =\frac{1-\eta_j}{\varrho^2}v+\frac{\eta_j}{\varrho}
   \le\frac{1/16}{(1/2)^2}\,16+2=6\le16.
\]
Equations \eqref{eq:gm-hr-batch-factorial} and
\eqref{eq:gm-hr-retention}, applied first with the common cutoff in
\eqref{eq:gm-hr-ordered-ghost-action}, give
\begin{equation}\label{eq:gm-hr-complete-ghost-row}
 \sum_{c\in\mathcal C_{G_j}(x)}
   \mathcal G_{G_j}(x,\mathcal R,c)\,
   |a_{G_j}(x,c)|\,\mathfrak w(x_j')
 \le G_+\delta^{r_j^{G}}\mathfrak w(x),\qquad
 G_+=\exp\!\left(32\sum_pm_p\right).
\end{equation}

\paragraph{Conditional multiplication along the original histories.}
List the \(2n+1\) operations in their chronological order. For
operation \(o\), denote its full original coefficient by
\(a_o(x,c)\), its next state by \(x_o'(x,c)\), and its deterministic
record update by \(U_o(\mathcal R,c)\). The coefficient includes its
original cutoff, compatibility and eligibility guards.
For a fixed root \(z\), define recursively
\[
 F_{2n+1}(x,\mathcal R)=|R_z(x)|,
\]
\[
 F_o(x,\mathcal R)=
  \sum_{c\in\mathcal C_o(x)}
   |a_o(x,c)|\mathcal G_o(x,\mathcal R,c)
   F_{o+1}\bigl(x_o'(x,c),U_o(\mathcal R,c)\bigr).
\]
These are finite sums over the original source-dependent choices.
The terminal bound is \(F_{2n+1}\le\mathfrak w\). If the future
function satisfies \(F_{o+1}(x,\mathcal R)\le C\mathfrak w(x)\)
for every state and every record, then
\eqref{eq:gm-hr-complete-edge-row} or
\eqref{eq:gm-hr-complete-ghost-row} gives the same bound at operation
\(o\), multiplied by its local constant and prescribed-draw factor.
This induction applies with all correlations in the target choices
and in the record present.

Along a history with nonzero coefficient and \(\Delta_\sigma=1\),
all conditional guards equal one. Taking absolute values in the original finite history
sum and using \eqref{eq:gm-hr-owner-count} therefore gives
\begin{equation}\label{eq:gm-hr-root-row-product}
 |W_\sigma(z)|
 \le\left(\prod_{i=0}^{n-1}E_i\right)G_+^{n+1}
       \delta^{r(\sigma)}\sum_x|L_z(x)|.
\end{equation}
The record is a deterministic function of the exposed prefix, so
the induction introduces no sum over possible records. The case
of a dependent initial address already has value zero.
The initial pending multiset is empty, so \(\mathfrak w(x)=1\)
on the support of \(L_z\). This gives the initial sum in
\eqref{eq:gm-hr-root-row-product}.

By the exact boundary normalization in
\eqref{eq:gm-normalized-rank} and \eqref{eq:gm-boundary},
\[
 \beta\frac{\tau_S}{Q_S}\sum_{0\le z<Q_S}\sum_x|L_z(x)|
 \le S_0.
\]
In particular, the original lifespan baseline \(\beta\), the small
physical mass \(\tau_S\), and the inverse period \(Q_S^{-1}\) have
all been included. Summing \eqref{eq:gm-hr-root-row-product} gives
\begin{equation}\label{eq:gm-hr-normalized-row-product}
 |w_\sigma|\le S_0
   \left(\prod_{i=0}^{n-1}E_i\right)G_+^{n+1}
   \left(\frac{64}{P_*}\right)^{r(\sigma)}.
\end{equation}

\paragraph{The uniform polynomial factor.}
The complete coefficient budget is
\(\sum_\nu K_i(\nu)\le1+L^{C_1}\). Define
\[
 C_e=\max(0,C_1)+1+\frac9{100}\log(47/15)
                         +\frac7{100}\log K_{T_0}.
\]
The group counts in \eqref{eq:gm-group-data} and
\eqref{eq:gm-hr-complete-edge-row} imply \(E_i\le L^{C_e}\) for
\(L\ge2\). Also
\[
 \sum_pm_p\le2\sum_{g\in\BB}V_g\le3s_B,
 \qquad
 G_+\le\exp(96s_B)\le L^7.
\]
For fixed \(J\), the full initial mass satisfies
\[
 S_0\le
 \left(1+\frac{2(n+1)}{P_*}\right)^{Ms_B}
 \le\exp\!\left(\frac{2Ms_B(n+1)}{P_*}\right)\le2
\]
once \(L\) is sufficiently large. The last assertion uses
\(n=2\lceil L^{52/100}\rceil\), \(s_B=O(\log L)\), and
\(P_*=\exp(L^{39/100})\).
Choose \(C_a\ge C_e\) and put \(C_h=C_a+8\). Equation
\eqref{eq:gm-hr-normalized-row-product} now yields
\[
 |w_\sigma|
 \le2L^{C_en+7(n+1)}
       \left(\frac{64}{P_*}\right)^{r(\sigma)}
 \le2L^{C_h(n+1)}
       \left(\frac{64}{P_*}\right)^{r(\sigma)}.
\]
The exponents \(C_e,C_a,C_h\) depend on the fixed replacement
bound and coefficient budget. They are independent of \(J\).
The final threshold is allowed to depend on the fixed \(J\).
Every displayed local estimate is uniform in the original phases,
translations, target choices and incoming record. This proves
\eqref{eq:gm-high-rank}.

For the second estimate, choose a sign function \(\epsilon_a\) on
the finite alphabet of tagged primes and unused symbols for every
potential address \(a\). All signs \(\epsilon_a(u)\), indexed by the
pairs \((a,u)\), are independent and uniform in \(\{-1,1\}\).
For two values \(u,v\),
\(\E\epsilon_a(u)\epsilon_a(v)=\ind_{u=v}\). Consequently
\(\Delta_\sigma\) is the average of a product of local phases of
absolute value one. At address \(a\), the local factor is
\(\epsilon_a(\widehat p_h(a))
  \epsilon_{\sigma^{-1}a}(\widehat p_h(a))\).
It is \(1\) at every fixed address.
The support of \(\sigma\) has size at most \(2r(\sigma)\), so at most
\(2r(\sigma)\) edge operations acquire a phase.
The original signed sum over edge choices is retained at every
unaffected operation.

An unchanged edge has norm at most \(L^{-G}\).
For a changed edge, the weighted row and reversed column Schur
estimates give norm at most \(L^{C_a}\), even for these
choice-dependent phases. The phases on initial addresses multiply
the initial boundary vector by a function of modulus one.

We also give the two-sided ghost estimate. Fix the active arrays
and the small physical vertex. For \(u=(p,r)\), write
\(\lambda_u=\nu_{g(p)}(p)\). The absolute ghost kernel is bounded
by the product of the one-coordinate kernels
\[
 H_{j,u}(a,b)=\sum_{h=0}^{\min(a,b)}
   \binom ah A_j(u)^h|D_j(u)|^{a-h}
     \frac{(|C_j(u)|\lambda_u)^{b-h}}{(b-h)!}.
\]
Expanding the ordered births and collecting equal entries gives
exactly this expression. Arbitrary local phases have modulus one
and obey the same absolute bound. For the weight \(v^{|s|}\),
the unrestricted row sum is
\[
 \exp\!\left(v\sum_u|C_j(u)|\lambda_u\right)
       \prod_u\bigl(A_j(u)v+|D_j(u)|\bigr)^{s(u)}.
\]
The exact factorial balance is
\[
 \pi(s)H_{A,|D|,|C|}(s,t)
       =\pi(t)H_{A,|C|,|D|}(t,s).
\]
It follows by writing the term with retained multiplicity \(h\)
as
\[
 \frac{\lambda_u^{a+b-h}A_j(u)^h
                  |D_j(u)|^{a-h}|C_j(u)|^{b-h}}
      {h!(a-h)!(b-h)!}
\]
in each coordinate. The reversed-column sum therefore has the
same row formula with \(C_j\) and \(D_j\) interchanged.
At zero residue,
\[
 A_j=4(1-\eta_j)\le\frac14,\qquad
 |D_j|=2\eta_j\le2,\qquad
 |C_j|=2\eta_jV_g\le4.
\]
At a nonzero residue \(A_j=1\) and \(C_j=D_j=0\).
Both \(A_j+|D_j|/16\le1\) and
\(A_j+|C_j|/16\le1\) hold. The weighted row and column
constants can thus be taken to be
\[
 R_j=\exp\!\left(16\sum_u|C_j(u)|\lambda_u\right),\qquad
 C_j^{\rm Schur}=\exp\!\left(16\sum_u|D_j(u)|\lambda_u\right).
\]
Deleting terms to impose the common total cutoff preserves these
positive bounds. The fixed active-array and small-vertex factor
in the state mass cancels in the reversed-column calculation.
Schur's inequality gives, for each ghost with any of the phases,
\[
 \|G_j\|\le\sqrt{R_jC_j^{\rm Schur}}
 \le\exp\!\left(48\sum_{g\in\BB}\sum_{p\in\PP_g}\nu_g(p)\right)
 \le e^{96s_B}\le L^8.
\]
Only the zero residue contributes to the sums in the exponent.

Apply Cauchy--Schwarz to the boundary vectors and multiply these
operator norms in chronological order. Equations
\eqref{eq:gm-boundary} and \eqref{eq:gm-initial-two} give
\[
 |w_\sigma|
 \le2L^{8(n+1)}L^{-Gn}
                 \left(L^{G+C_a}\right)^{2r(\sigma)}.
\]
Since \(2\le L\), this is \eqref{eq:gm-low-rank}.

The phase-modified Schur exponent is bounded by
\[
 C_\ell=\max(0,C_1)+1+\frac15+
            \frac7{100}T_0\log\bigl(68(T_0+16)\bigr).
\]
Taking \(C_a=\max(0,C_e,C_\ell)\) establishes the asserted
independence from \(J\).
\end{proof}

\subsection{Summation of ranks and transfer to the physical graph}

Continue to use these values of \(R\) and \(n\), and set
\[
 B_0=\lceil L^2\rceil,\qquad U=\lfloor e^L\rfloor,
\]
\begin{equation}\label{eq:gm-window}
 H=nU^{\,2Ms+1},\qquad
 \mathcal W=[-H,-H+2Q_S)\cap\Z.
\end{equation}
For fixed \(J\), \eqref{eq:gm-group-data} implies
\[
 |\mathcal I|=Ms_B+nMs_B+(n+1)B_0\le L^4
\]
eventually. The first big group has at least \(P_*/2\) primes, so
the capacity \(B_0\) is available.
The first small group likewise gives
\(\log Q_S\ge\tfrac12e^{L^{27/100}}L^{27/100}\).
It follows that
\begin{equation}\label{eq:gm-period-buffer}
 2H\le Q_S,\qquad 2X\le Q_S
 \quad\text{whenever}\quad
 e^{3L/4}\le X\le e^{5L/4}.
\end{equation}
If \(|k|\le U\), every path of \(n\) edges starting in
\([X,2X)\) remains in \(\mathcal W\), because each displacement
has absolute value at most \(U^{2Ms+1}\).

The number of permutations of \(\mathcal I\) having rank \(r\)
is at most \(|\mathcal I|^{2r}\).
One proof chooses a transposition decomposition with
\(r\) factors by opening the cycles. There are at most
\(|\mathcal I|^2\) choices for each transposition.
Fix \(E>0\), take \(G=E+9\), and put
\begin{equation}\label{eq:gm-rank-threshold}
 r_0=\left\lceil
       \frac{2(C_h+E+5)(n+1)\log L}{L^{39/100}}\right\rceil .
\end{equation}
For large \(L\),
\[
 |\mathcal I|^2\frac{64}{P_*}
       \le256L^8e^{-L^{39/100}}
       \le e^{-L^{39/100}/2}\le\frac12.
\]
The geometric sum and \eqref{eq:gm-high-rank} therefore give
\[
 \sum_{r(\sigma)\ge r_0}|w_\sigma|
 \le4L^{C_h(n+1)}
            e^{-r_0L^{39/100}/2}
 \le L^{-En}.
\]
For \(r<r_0\), \eqref{eq:gm-low-rank} gives
\[
 \sum_{r(\sigma)<r_0}|w_\sigma|
 \le r_0L^{(-G+8)n+9+
                     \{8+2(G+C_a)\}r_0}\le L^{-En}.
\]
The last inequality uses \(r_0/n\longrightarrow0\) and
\(G-8=E+1\). Thus
\begin{equation}\label{eq:gm-signed-peak-bound}
 |\mathfrak p_n|\le2L^{-En}.
\end{equation}

We state the two approximation bounds used at this final step.
Let \(\mathfrak m_n\) be the independent-residue average of the
original alternating path expansion. Uniformly for
\(|k|\le U\), \(p\nmid k\) for every group prime, and
\(e^{3L/4}\le X\le e^{5L/4}\), every fixed \(E>0\) gives
\begin{align}
 \left|\sum_{z\in[X,2X)\cap\Z}
     \ip{u_z}{(\mathcal A_k^{\zeta,\theta}
                    (\mathcal A_k^{\zeta,\theta})^*)^Ru_z}
                 -X\mathfrak m_n\right|&\le XL^{-En},       \label{eq:gm-crt-error}\\
 |\mathfrak m_n-\mathfrak p_n|&\le L^{-En}.                 \label{eq:gm-peak-error}
\end{align}
For \eqref{eq:gm-crt-error}, fix all path choices. The active
congruences have modulus with logarithm \(O_J(nT L^{46/100})=o(L)\).
Only compatible active congruences contribute.
Factor out their deterministic damping factors. The remaining
independent-residue mean is at least
\(q_{\rm act}^{-1}\exp(-C nT)\), where \(q_{\rm act}\) is the
active modulus. Each remaining prime has hit probability at most
\((n+1)/p=o(1)\), and the sum of these probabilities is \(O(nT)\).
Expand the remaining damping products by two adjacent
Bonferroni truncations at order \(C_E nT\).
Their gap is bounded by the corresponding exponential-series tail,
since the total reciprocal-prime intensity is \(O(nT)\).
Increasing \(C_E\) gives relative error \(L^{-En}\).
Every retained term is a CRT condition with modulus and total
number of terms \(\exp(O_E(nT L^{46/100}))=\exp(o(L))\).
Counting such a condition in an interval of length \(X\) has
absolute error at most one. The resulting normalized error is
\(\exp(-3L/4+o(L))\).
The absolute row majorants sum the path choices at cost
\(L^{O(n)}\), which this error absorbs. Coprimality makes
multiplication by \(k\) bijective in every prime residue space.
The buffer \eqref{eq:gm-period-buffer} supplies the stated
position window for all these paths.

For \eqref{eq:gm-peak-error}, apply the positive doubled row
estimates with the weight \(16^{|\mathrm{pending}|}\).
The visit factors satisfy \(1-\eta_j\le1/16\).
A history exceeding \(B_0\) particles has at least
\(B_0+1-nMs\) excess births after its possible edge stores.
Since every group prime is at most \(U\), the doubled absolute
edge row is bounded by
\[
 L^{C_1}(2048U^4)^{Ms}.
\]
The ordered ghost factorials bound the remaining birth sums by
\(\exp(192s)\) per visit. With the same boundary calculation
\eqref{eq:gm-boundary} and \(S_0\le2\), the total discarded
normalized mass is therefore at most
\[
 2\cdot2^{-B_0-1+nMs}
       \exp\!\bigl(192(n+1)s\bigr)
       \left\{L^{C_1}(2048U^4)^{Ms}\right\}^{n}.
\]
In particular it is bounded by
\[
 2^{-B_0-1+nMs}\exp\!\bigl(O_{m,C_1,J}(nLT)\bigr).
\]
Since \(B_0\asymp L^2\), \(nLT=O(L^{38/25}\log L)=o(L^2)\),
and \(nMs=O_J(L^{13/25}\log L)\), this bound is at most
\(L^{-En}\) for every fixed \(E\).

\begin{theorem}[Physical moment transference]\label{thm:gm-transference}
Fix \(A>0\), \(m\ge1\) and \(C_1\ge0\).
There is \(J_0\ge m\) such that for every fixed \(J\ge J_0\),
and then for all sufficiently large \(L\), the following holds.
Let a finite pattern family satisfy
\[
 C_{\nu,g}=\varnothing\ (g\in\SSS),\qquad
 |C_{\nu,g}|\le m\ (g\in\BB),\qquad
 \sum_\nu\norm{c_\nu}_\infty\le L^{C_1}.
\]
If
\[
 \sup_{\Theta\in\R}\norm{\mathcal T_\zeta(\Theta)}
                                    \le L^{-(A+13)},
\]
then, with \(\mathcal W\) as in \eqref{eq:gm-window},
for every \(\theta\in\R\), every integer \(k\) satisfying
\[
 |k|\le\lfloor e^L\rfloor,\qquad
 p\nmid k\quad(p\in\textstyle\bigcup_g\PP_g),
\]
and every natural \(X\) with \(e^{3L/4}\le X\le e^{5L/4}\),
\begin{equation}\label{eq:gm-physical-moment}
 \sum_{z\in[X,2X)\cap\Z}
     \ip{u_z}{(\mathcal A_k^{\zeta,\theta}
                 (\mathcal A_k^{\zeta,\theta})^*)^Ru_z}
       \le X\bigl(L^{-A}\bigr)^{2R}.
\end{equation}
\end{theorem}

\begin{proof}
Take \(E=A+1\) and \(G=E+9=A+10\).
Choose \(J_0\) by \eqref{eq:gm-good-edge}, using ideal precision
\(G+3=A+13\).
Lemma~\ref{lem:gm-rank-bounds} and
\eqref{eq:gm-rank-threshold} give
\eqref{eq:gm-signed-peak-bound}.
Combining \eqref{eq:gm-crt-error},
\eqref{eq:gm-peak-error} and
\eqref{eq:gm-signed-peak-bound} bounds the left side of
\eqref{eq:gm-physical-moment} by \(4XL^{-(A+1)n}\).
Since \(n=2R\ge2\) and \(L\ge4\), this is at most \(XL^{-An}\).

The alternating path expansion here closes the integer position.
Its initial and terminal label arrays are summed independently.
Expanding the row action of
\((\mathcal A_k^{\zeta,\theta}
(\mathcal A_k^{\zeta,\theta})^*)^R\) gives exactly these paths,
with the initial vertex mass \(\tau\) once. This proves that the
quantity just bounded is the displayed physical root moment.
\end{proof}

\begin{theorem}[The constructed physical moment]\label{thm:gm-constructed-moment}
For every \(A>0\), there exist \(m\ge1\) and positive
\(q_*,h_*,x_*,C_1\), followed by an integer \(J_0\ge m\), with
the following property.
For every fixed \(J\ge J_0\) and all sufficiently large \(L\),
there is a partition \(\BB=\BB_1\sqcup\BB_2\) and the actual
coefficient family \eqref{eq:gm-signed-coefficient} such that
\eqref{eq:gm-physical-moment} holds simultaneously for
\[
 |\zeta|\le L^2,\quad \theta\in\R,\quad
 |k|\le\lfloor e^L\rfloor,\quad
 p\nmid k\ (p\in\textstyle\bigcup_g\PP_g),\quad
 e^{3L/4}\le X\le e^{5L/4},\quad X\in\N.
\]
The family is chosen before \(\zeta,\theta,k,X\).
\end{theorem}

\begin{proof}
Apply Theorem~\ref{thm:gm-ideal} with \(D=A+13\).
Its \(m,q_*,h_*,x_*,C_1\) are fixed before \(J\).
Choose \(J_0\) large enough for
Theorem~\ref{thm:gm-transference} and for \(J_0\ge m\).
For each fixed \(J\ge J_0\), choose the threshold in \(L\)
after these fixed parameters. The partition and the coefficients
then satisfy the complete ideal estimate for all the displayed
frequencies. Theorem~\ref{thm:gm-transference} gives the conclusion.
\end{proof}

For an integer \(N>1\), the substitution \(L=\log N\) gives
\(\lfloor e^L\rfloor=N\). Hence \(k=-N\) is included whenever
the group primes are coprime to \(N\).
The residue changes and the position buffer used above apply to
this value of \(k\), with the same family and the same moment bound.
\section{Reciprocal character energy}
\label{ce:section}

In this section the exponent of the center cutoff from
Section~\ref{pc:section} is denoted by $d_0$. Thus
\[
 L=\log N,\qquad Q=\exp(L^{d_0}),\qquad y=\exp(\varepsilon L),
 \qquad 0<\varepsilon<\tfrac14,\quad 0<d_0<\tfrac12.
\]
This notation permits $d$ to retain its meaning as an endpoint of a
prime-group range. Fix $0<\kappa<d_0$ and a prime interval
\[
 \PP_0=(a,b]\cap\mathbb P,\qquad
 e^{L^\kappa}\le a<b\le Q,\qquad
 V=\sum_{p\in\PP_0}\frac1p\ge\frac12.
\]
Let $r\ge1$ satisfy $r\le L^D$, and suppose that $N$ has no prime
divisor at most $e^{\eta L}$, where $D$ and $\eta>0$ are fixed.
All powers of $L$ below have fixed exponents. Every auxiliary finite set
and every coefficient array may depend on $L$.

Write $F(n)$ for the invariant center of Section~\ref{pc:section}.
For sufficiently large $N$ it satisfies
\begin{equation}\label{ce:center}
 |F(n)|\le1,\qquad F(vw)=F(v)
 \quad\text{if every prime divisor of $w$ is at most $Q$}.
\end{equation}
The other marked groups are disjoint from $\PP_0$ and contain only
primes at most $Q$. Their coupled
coefficient is denoted by $O(n)$. With damping $0\le\vartheta\le1/2$,
at most $T$ marks in each group, group masses at least $1/2$, at most
$2\log L$ groups, and label coefficients of absolute value at most
$L^E$, the factorial marked-weight bound gives
\begin{equation}\label{ce:other-cap}
 |O(n)|\le L^{C_0},\qquad
 C_0=E+2\log(T!4^T).
\end{equation}
Indeed, the contribution of a group with $m\le T$ marks is at most
\[
 \frac{m!}{(1-\vartheta)^m V_g^m}\le T!4^T.
\]
Summing the coupled label coefficients once and multiplying these
group bounds proves \eqref{ce:other-cap}. Both $C_0$ and $T$ are
independent of the number of prime groups.

\subsection{Supported parts and the reduced modulus}

Define
\[
 u_r(n)=\prod_{p\mid r}p^{v_p(n)}.
\]
Every positive integer has the unique factorization $n=uv$ in which
$u=u_r(n)$ and $(v,r)=1$. If $(n,N)=1$ and $(N,r)=1$, this becomes
$(v,Nr)=1$. Put
\begin{equation}\label{ce:quotient}
 g=(u,r),\qquad q=N\frac r g,\qquad qg=Nr.
\end{equation}
For $u$ supported on the primes dividing $r$, the integer $u/g$ is
coprime to $q$. Its residue $\upsilon$ is therefore a unit modulo $q$.
For every integer $m$ and every $h$ modulo $qg$,
\begin{equation}\label{ce:phase-quotient}
 e\!\left(\frac{umh}{qg}\right)
 =e\!\left(\frac{\upsilon mh}{q}\right).
\end{equation}
The expression on the right depends only on $h\bmod q$, so a sum of
its squared absolute value over $h\bmod qg$ is exactly $g$ times
the corresponding sum over $h\bmod q$.

For completeness, the coprimality assertion follows prime by prime.
A prime dividing both $u/g$ and $r/g$ would occur in $u$ and $r$
to exponents both exceeding their minimum, which is impossible.
Also $(u,N)=1$, since every prime divisor of $u$ divides $r$ and
$(N,r)=1$.

\subsection{The selected-prime arrays}

Let $\psi\in C_c^\infty((0,\infty))$ have support in $[1/2,2]$
and $|\psi|\le1$. We use the reciprocal physical weight
\begin{equation}\label{ce:physical-weight}
 W_{\beta,\zeta}(n)=
 \frac1n\psi(n/Z)e(\beta n)n^{i\zeta}\qquad(n\ge1).
\end{equation}
It satisfies $|W_{\beta,\zeta}(n)|\le2/Z$.
Set $H_0=\lfloor8Z\rfloor$ and use the clipped dyadic intervals
\[
 a_j=\max(a,2^j),\qquad b_j=\min(b,2^{j+1}),\qquad
 \PP_j=(a_j,b_j]\cap\mathbb P\quad(0\le j<K),
\]
where $b\le2^K$. These intervals partition $\PP_0$ with their
open-left, closed-right endpoints retained, and $b_j\le2a_j$.
For a positive supported part $u$, put
\begin{equation}\label{ce:residual-sets}
 \ell_j=\left\lfloor\frac{\lfloor H_0/u\rfloor}
                              {\lfloor a_j\rfloor+1}\right\rfloor,
 \qquad
 \mathcal V_j=\{1\le v\le\ell_j:(v,Nr)=1\}.
\end{equation}
The same set $\mathcal V_j$ is used for every prime in $\PP_j$.
It contains every positive unit $v$ for which
$\psi(upv/Z)\ne0$. In fact $upv\le2Z$, while
$p\le b_j\le2a_j$ gives
\[
 (\lfloor a_j\rfloor+1)uv\le2puv\le4Z\le H_0
 \qquad(Z\ge1).
\]
Additional terms introduced by \eqref{ce:residual-sets} have zero
physical weight. Also
\begin{equation}\label{ce:geometry}
 \ell_j\le\frac{8Z}{ua_j}.
\end{equation}
We use the physical height condition
\begin{equation}\label{ce:square-height}
 p^2uNr\le H_0\qquad(p\in\PP_0).
\end{equation}
For a nonempty $\PP_j$, it implies $a_juq\le8Z$.
Thus both $q$ and $\ell_j$ are at most $8Z/(ua_j)$.

All selected primes are coprime to $Nr$ for large $N$. They exceed
$e^{L^\kappa}>r$, and their upper bound $Q$ is smaller than
$e^{\eta L}$. Consequently they are also coprime to $u$.
Suppose that $u$ is $Q$-smooth and that the residual scales satisfy
\begin{equation}\label{ce:scale-band}
 e^{3L/4}\le\frac Z{up}\le e^{5L/4}
 \qquad(p\in\PP_0).
\end{equation}
The common residual coefficient is
\[
 R_u(v)=\vartheta^{\omega_{\PP_0}(v)}O(uv),
 \qquad |R_u(v)|\le L^{C_0}.
\]
It depends on the $Q$-smooth part of $v$.

For a Dirichlet character $\chi$ modulo $q$, define
\begin{equation}\label{ce:character-slice}
 S_{u,j}(\chi)=\frac1V\sum_{p\in\PP_j}\sum_{v\in\mathcal V_j}
 F(v)R_u(v)\,
 \frac{\psi(upv/Z)}{upv}\,e(\beta upv)(upv)^{i\zeta}
 \chi(p)\chi(v).
\end{equation}
The denominator $V$ in every slice is the mass of the complete group
$\PP_0$.

\subsection{Exact additive and multiplicative energy}

Define the corresponding additive polynomial on $\mathbb Z/qg\mathbb Z$
by
\[
 A_u(h)=\frac1V\sum_{j<K}\sum_{p\in\PP_j}\sum_{v\in\mathcal V_j}
 F(v)R_u(v)W_{\beta,\zeta}(upv)
 e\!\left(\frac{\upsilon pvh}{q}\right).
\]
The factors $p$ and $v$ are units modulo $q$. Collecting all triples
$(j,p,v)$ with the same product residue gives a function $c$ on
$(\mathbb Z/q\mathbb Z)^\times$. Repeated products contribute to
the same value of $c$, with their coefficients added. Additive
orthogonality, multiplication by the unit $\upsilon$, and character
orthogonality on the unit group give, successively,
\begin{align}
 \sum_{h\bmod qg}|A_u(h)|^2
 &=gq\sum_{x\in(\mathbb Z/q\mathbb Z)^\times}|c(x)|^2\notag\\
 &=\frac{gq}{\varphi(q)}
   \sum_{\chi\bmod q}\left|\sum_{j<K}S_{u,j}(\chi)\right|^2\notag\\
 &=\frac{gq}{\varphi(q)}
   \left\{\left|\sum_{j<K}S_{u,j}(\chi_0)\right|^2+
   \sum_{\chi\ne\chi_0}\left|\sum_{j<K}S_{u,j}(\chi)\right|^2\right\}.
 \label{ce:exact-energy}
\end{align}
This identity includes all cross terms between slices and between
repeated product residues. For $q=1$, its nonprincipal sum is empty.

\subsection{Mellin separation and the nonprincipal contribution}

We use the strong zero-free theorem of OpenAI,
\cite[Theorem~1.1]{qrh}, that the Dirichlet $L$-function of every
character has no zero in $\operatorname{Re}s>7/8$, with the principal
pole at $s=1$ excluded. The modulus is unrestricted.
The logarithmic derivative and a smoothed Perron integral in this
fixed half-plane give the following uniform prime estimate.
For $q\le e^{2L}$, $|\tau|\le e^{3L}$, and $a_j\ge e^{L^\kappa}$,
\begin{equation}\label{ce:prime-saving}
 \left|\sum_{p\in\PP_j}\chi(p)p^{i\tau}\right|
 \ll a_j\exp(-L^\kappa/512)
 \qquad(\chi\ne\chi_0).
\end{equation}
One way to obtain this form is first to prove
\[
 \left|\sum_{a<p\le b}\frac{\chi(p)p^{i\tau}}p\right|
 \ll\bigl(1+\log((q+2)(|\tau|+3))\bigr)a^{-1/256},
\]
and then to apply partial summation on $a_j<p\le b_j\le2a_j$.
The constants are uniform in the character, the modulus, and the
twist in these ranges.

Put $\widetilde\psi(x)=\psi(x)/x$ and
\[
 \Phi_w(x)=\widetilde\psi(e^x)e(we^x),\qquad
 \widehat\Phi_w(t)=\int_{\R}\Phi_w(x)e(-tx)\,dx.
\]
Fourier inversion in the logarithmic coordinate gives the exact formula
\begin{align}
 S_{u,j}(\chi)
 =\frac1Z\int_{\R}\widehat\Phi_{\beta Z}(t)
 Z^{-2\pi it}u^{i(\zeta+2\pi t)}
 &\left(\frac1V\sum_{p\in\PP_j}p^{i(\zeta+2\pi t)}\chi(p)\right)\notag\\[-2mm]
 &\cdot\left(\sum_{v\in\mathcal V_j}
 F(v)R_u(v)v^{i(\zeta+2\pi t)}\chi(v)\right)\,dt.
 \label{ce:mellin}
\end{align}
The outside factor $1/Z$ follows from
$\psi(upv/Z)/(upv)=Z^{-1}\widetilde\psi(upv/Z)$.
The factors involving only $u$ and $Z$ in the integrand have absolute
value one. All sums are finite and $\widehat\Phi_{\beta Z}$ is integrable,
so the interchanges in \eqref{ce:mellin} are justified directly.

For coefficients $b_v$ of absolute value at most $L^{C_0}$ on an interval
of length $\ell$, unit-group orthogonality gives
\begin{equation}\label{ce:interval-orthogonality}
 \sum_{\chi\bmod q}\left|\sum_v b_v\chi(v)\right|^2
 \le\varphi(q)(1+\ell/q)\ell L^{2C_0}.
\end{equation}
Indeed, each residue contains at most $1+\ell/q$ interval points,
and Cauchy--Schwarz applies separately in each residue.
Using \eqref{ce:geometry} and the height condition gives
\[
 (q+\ell_j)\ell_j\le
 2\left(\frac{8Z}{ua_j}\right)^2.
\]
Together with \eqref{ce:prime-saving}, this bounds the nonprincipal
energy of the integrand in \eqref{ce:mellin}, after multiplication by
$gq/\varphi(q)$, by
\[
 \frac g{u^2}\,
 L^{2C_0}V^{-2}\,O\!\left(\exp(-L^\kappa/256)\right).
\]
The factors $a_j^2$ and $Z^2$ cancel against the interval length and
the outside reciprocal normalization, respectively.
Applying Cauchy--Schwarz to the sum of $K$ slices costs at most $K^2$.

Enlarge the fixed exponent bounds to take $K_0,B_0\ge0$, with
$K\le L^{K_0}$, $|\beta|Z\le L^{B_0}$ and
$|\zeta|\le L^{B_0}$. Choose a fixed $D_0>B_0+1$ and split the integral
at $|t|=L^{D_0}$. On the central interval,
$|\zeta+2\pi t|\le e^{3L}$ for sufficiently large $L$.
For every integer $k\ge2$, compact support and differentiation give
\[
 \int_{|t|>T}|\widehat\Phi_w(t)|\,dt
 \ll_k (1+|w|)^k T^{1-k},\qquad
 \int_{\R}|\widehat\Phi_w(t)|\,dt\ll(1+|w|)^2.
\]
Thus the tail has any prescribed negative power of $L$ after $k$ is
chosen sufficiently large. In the tail estimate use
$|\sum_{p\in\PP_j}\chi(p)p^{i\tau}|\le2a_j$ and
\eqref{ce:interval-orthogonality}. The same cancellation of the
physical length factors applies. Minkowski's inequality in the finite
character space, followed by the displayed Fourier bounds, proves
\begin{equation}\label{ce:nonprincipal}
 \frac{gq}{\varphi(q)}
 \sum_{\chi\ne\chi_0}
 \left|\sum_{j<K}S_{u,j}(\chi)\right|^2
 \ll_A\frac g{u^2}L^{-A}
 \qquad(A>0).
\end{equation}
The choices of $D_0$, $k$, and the threshold for $L$ precede all
finite coefficient and residue data.

\subsection{The principal character and the total residue bound}

For $p\in\PP_j$ put $Z_p=Z/(up)$. The principal summand in
\eqref{ce:character-slice} can be written as
\[
 \frac{(up)^{i\zeta}}Z
 \sum_{\substack{v\ge1\\(v,Nr)=1}}
 F(v)R_u(v)\widetilde\psi(v/Z_p)e(\beta upv)v^{i\zeta}.
\]
The positive unit indices at which the cutoff is nonzero lie in
$\mathcal V_j$, as proved above. The principal cancellation theorem
of Section~\ref{pc:section} applies with scale $Z_p$.
Its test has bounded support and polynomially bounded amplitude and
variation, uniformly in $p$, by \eqref{ce:scale-band} and the fixed
bounds on $\beta Z$ and $\zeta$. Its smooth-part coefficient is
$R_u$, whose bound is \eqref{ce:other-cap}.
Increasing the accuracy in that theorem yields, for every $A_0>0$,
a bound $L^{-A_0}/(up)$ for the absolute value of the last display.
Consequently
\begin{equation}\label{ce:principal}
 |S_{u,j}(\chi_0)|
 \ll_{A_0}\frac{L^{-A_0}}u
 \frac1V\sum_{p\in\PP_j}\frac1p
 \le\frac{L^{-A_0}}u.
\end{equation}
Since $(N,r)=1$, the roughness of $N$ gives
\[
 \frac q{\varphi(q)}
 \le\frac N{\varphi(N)}\,\frac{r/g}{\varphi(r/g)}
 \le2r\le2L^D
\]
for sufficiently large $N$. Combining \eqref{ce:principal},
$K\le L^{K_0}$, and \eqref{ce:nonprincipal} in the exact identity
\eqref{ce:exact-energy}, with $A_0$ chosen after the desired accuracy,
proves the local estimate
\begin{equation}\label{ce:total-residue}
 \boxed{\displaystyle
 \sum_{h\bmod Nr}|A_u(h)|^2\ll_A\frac{(u,r)}{u^2}L^{-A}.}
\end{equation}
All powers lost in the principal and nonprincipal estimates are fixed
before $L$ tends to infinity.

\subsection{Aggregation and the deleted parts}

Let $U>0$ and suppose that the smoothness of $u$,
\eqref{ce:square-height}, and \eqref{ce:scale-band} hold uniformly
for every supported part $u\le U$ retained in the physical sum.
Sum over these supported parts. By the triangle
inequality in $\ell^2(\mathbb Z/Nr\mathbb Z)$,
\begin{equation}\label{ce:outer-energy}
 \left(\sum_{h\bmod Nr}\left|\sum_u A_u(h)\right|^2\right)^{1/2}
 \ll_A L^{-A/2}\sum_{\substack{u\ge1\\p\mid u\Rightarrow p\mid r}}
                 \frac{\sqrt{(u,r)}}u.
\end{equation}
The last sum has a convergent Euler product. If $p^a\parallel r$,
its local factor is
\[
 \sum_{k=0}^{a}p^{-k/2}+
 p^{a/2}\sum_{k>a}p^{-k}\le p^{2a}.
\]
For $p\ge3$ this follows by extending the first geometric sum to
infinity and comparing with $p^2$. For $p=2,a=1$ the factor is
$1+\sqrt2<4$, and for $a\ge2$ it is bounded by
$1/(1-2^{-1/2})<16\le2^{2a}$.
Thus the product is at most $r^2$, and
\begin{equation}\label{ce:retained-residue}
 \sum_{h\bmod Nr}\left|\sum_u A_u(h)\right|^2\ll_A r^4L^{-A}.
\end{equation}

The discarded terms are controlled in physical coefficient space.
Fix $M\ge0$ and $C\in\R$, independently of $L$.
For a coefficient sequence $c_n$ supported on $1\le n\le H_0$ with
$|c_n|\le M L^C/Z$, Parseval gives
\begin{align}
 \int_{\R/\Z}\left|\sum_{\substack{n\le H_0\\(n,N)>1}}
 c_ne(n\theta)\right|^2d\theta
 &\le\frac{M^2L^{2C}}{Z^2}
       H_0\sum_{p\mid N}\frac1p\ll_A Z^{-1}L^{-A},
 \label{ce:nonunit-delete}\\
 \int_{\R/\Z}\left|\sum_{\substack{n\le H_0\\u_r(n)>U}}
 c_ne(n\theta)\right|^2d\theta
 &\le\frac{M^2L^{2C}}{Z^2}H_0U^{-1/2}r^2.
 \label{ce:large-delete}
\end{align}
For the first estimate use $\sum_{p\mid N}p^{-1}\le
\omega(N)e^{-\eta L}$. For the second, Rankin's inequality and the
same supported-factor decomposition give
\[
 \#\{n\le H_0:u_r(n)>U\}
 \le H_0\sum_{\substack{u>U\\p\mid u\Rightarrow p\mid r}}\frac1u
 \le H_0U^{-1/2}\prod_{p\mid r}(1-p^{-1/2})^{-1}
 \le H_0U^{-1/2}r^2.
\]
Taking $U=\exp(L^c/4)$ with fixed $c>0$ makes
\eqref{ce:large-delete} at most $Z^{-1}L^{-A}$ for every fixed $A$,
after its threshold is increased. These estimates are uniform in
the phases of the original coefficients.

\subsection{Returning to the original selected mark}

The selected first-order weight is
\[
 w_0(n)=\frac{\omega_{\PP_0}(n)
                  \vartheta^{\omega_{\PP_0}(n)-1}}{V},
\]
with the value zero when $\omega_{\PP_0}(n)=0$.
The original endpoint coefficient is
\[
 c_n=F(n)w_0(n)O(n)W_{0,\zeta}(n).
\]
Expanding the mark, and then using the invariance of $F$, gives
\[
 c_n=\frac{W_{0,\zeta}(n)}V
       \sum_{\substack{p\in\PP_0\\p\mid n}}
 F(n/p)\vartheta^{\omega_{\PP_0}(n)-1}O(n).
\]
If $p^2\nmid n$, disjointness of the other prime groups gives
$O(n)=O(n/p)$, and
$\omega_{\PP_0}(n)-1=\omega_{\PP_0}(n/p)$.
Replacing the residual factor by
$\vartheta^{\omega_{\PP_0}(n/p)}O(n/p)$ therefore changes only the
terms with $p^2\mid n$. The resulting common coefficient is the
one used in \eqref{ce:character-slice}.

This replacement is valid with every retained mask inside the energy.
Here is a direct quantitative bound. Write the selected-prime average
with probability weights $1/(Vp)$, and consider its fixed-$p$ error.
Its absolute value is at most $4pL^{C_0}/Z$, it is supported on
multiples of $p^2$, and $(p^2,Nr)=1$. Among these multiples, each
residue modulo $Nr$ occurs at most $1+H_0/(p^2Nr)$ times.
By \eqref{ce:square-height}, this is at most $2H_0/(p^2Nr)$.
Cauchy--Schwarz in each residue and then additive orthogonality give
a fixed-$p$ residue energy at most
\[
 \frac{32H_0^2L^{2C_0}}{p^2Z^2}
 \le\frac{2048L^{2C_0}}{p^2}.
\]
Jensen's inequality for the probability weights $1/(Vp)$ bounds the
energy of the full replacement by
\begin{equation}\label{ce:replacement}
 \frac{4096L^{2C_0}}{P_{\min}^2},\qquad
 P_{\min}=\min\PP_0\ge e^{L^\kappa}.
\end{equation}
The argument also applies after an additive modulation and after
multiplication by any mask of absolute value at most one.
Thus \eqref{ce:replacement} has arbitrary logarithmic saving.
The elementary inequality $|z+w|^2\le2|z|^2+2|w|^2$, together with
\eqref{ce:retained-residue} at a higher accuracy, transfers the retained
residue estimate to the original marked endpoint.

Finally, $w_0(n)\le4$ follows from $V\ge1/2$ and
$0\le\vartheta\le1/2$, so $|c_n|\le8L^{C_0}/Z$.
The deletion estimates \eqref{ce:nonunit-delete} and
\eqref{ce:large-delete} consequently apply to this original endpoint.
Let $\mathfrak M_r$ be the union of the neighborhoods of radius
$\Delta_r$ about the rationals with denominator $Nr$. For the
retained coefficient, integrating the complete residue estimate over
$|\beta|\le\Delta_r$ bounds its energy on $\mathfrak M_r$ by
$4\Delta_r E_r$, where $E_r$ is the uniform residue-energy bound.
Write $c_{\mathrm{ret},r}$, $c_{\mathrm{bad}}$, and
$c_{\mathrm{large},r}$ for the three coefficients in the exact
decomposition $c=c_{\mathrm{ret},r}+c_{\mathrm{bad}}+
c_{\mathrm{large},r}$. Subadditivity over denominator sets and the
three-term square inequality give
\[
 \int_{\bigcup_{r\le R}\mathfrak M_r}|\widehat c(\theta)|^2\,d\theta
 \le 12\sum_{r\le R}\Delta_r E_r
       +3R E_{\mathrm{bad}}+3\sum_{r\le R}E_{\mathrm{large},r}.
\]
Here each deleted term is restricted to the whole set
$\mathfrak M_r$ before its integral is bounded by its full-circle
energy. This uses no multiplicity factor from the individual
rational neighborhoods. With $R$ and $Z\Delta_r$ bounded by fixed
powers of $L$, increasing the local accuracies proves an upper bound
$Z^{-1}L^{-A}$ for every prescribed $A>0$.
\section{The comparison terms and the centered correlation}
\label{ca:section}

Throughout this section, $L=\log N$, the integer $N$ is $N^\varepsilon$-rough,
and $0<\varepsilon<1/4$ is fixed. We use the groups and the signed family of
Section~\ref{sec:graph-moment}. Write $\vartheta=1/256$ for the damping
parameter, $Q=\exp(L^{.49})$ for the smoothness threshold, and
\[
 Q_0=\lceil L^{q_*}\rceil,\qquad h=L^{-h_*},\qquad \xi=L^{-x_*}
\]
for the parameters of the product-cell kernels. The function $F_0$ is the
real invariant center of Section~\ref{pc:section}. In particular,
$|F_0|\le1$ and $F_0(dn)=F_0(n)$ for every positive integer $n$ and
every positive $Q$-smooth integer $d$.

All prime labels below have their original probability weights
$\mu_g(p)=1/(V_gp)$. Every sum over free labels includes repeated primes.
The injectivity condition on an active endpoint is retained until the
explicit restriction estimate below. We extend a function on positive
integers to the negative endpoint by putting $\widetilde H(-n)=H(n)$ for
$n>0$ and $\widetilde H(n)=0$ for $n\ge0$.

\subsection{A common target and the reciprocal normalization}

Let $X=2Y$ be an even positive integer and put
\[
 T_X=[-6X,-1]\cap\Z.
\]
We take a real smooth function $\psi$, supported in $(1/2,2)$, with
$|\psi|\le1$. The soft source is
$F_0(x)\psi(x/X)$ for $x>0$. Its two hard source intervals are
$[Y,2Y)$ and $[X,2X)$, and both use the target $T_X$.

If $x>0$, $\chi(x/(x-y))\ne0$, and
$\operatorname{supp}\chi\subset[1/4,3/4]$, then $y<0$ and $|y|\le3x$.
Consequently $x<2X$ implies $y\in T_X$. Thus the projection to $T_X$
may be inserted into every cutoff pairing on this soft source. This
projection is kept in the ensuing frequency integrals. For a hard source
scale $Y$ it has radius $12Y$, and for scale $X$ it has radius $6X$.

For a single pattern $\nu$, write $\mathcal R_{\nu,X}(\zeta)$ for its
normalized physical pairing, with step $-N$, additive parameter zero,
source
\[
 d_\vartheta(x)\frac{X}{x}F(x),
 \qquad F(x)=F_0(x)\psi(x/X)(x/N)^{i\zeta},
\]
and target $d_\vartheta(y)\ind_{T_X}(y)\widetilde H(y)$. The pairing is
divided by $X$. Inner products are conjugate-linear in the first variable.
The definitions also apply to a hard source restriction of $F$.
For $\zeta=-2\pi t$ this is the frequency that occurs in the Mellin
formula below.

Fix a comparison pattern $\nu=(A,B)$. In group $g$, put
\[
 s_g=|S_{\nu,g}|,\qquad c_g=|C_{\nu,g}|,\qquad
 t_g=1+c_g=M-s_g.
\]
A shared tuple $\mathbf s$ has product $D$ and probability
\begin{equation}\label{ca:shared-law}
 D=\prod_{g,i\in S_{\nu,g}}s_{g,i},\qquad
 \mu_{\rm sh}(\mathbf s)
   =\prod_{g,i\in S_{\nu,g}}\frac1{V_gs_{g,i}}
   =\frac{\sigma_\nu}{D},\qquad
 \sigma_\nu=\prod_gV_g^{-s_g}.
\end{equation}
The empty tuple has product and probability one. The two free tuples
$\alpha,\beta$ occupy $A,B$, have their product laws $\mu_A,\mu_B$, and
have products $a=a(\alpha)$ and $b=b(\beta)$. These two tuples exhaust the
replaced coordinates. Therefore the edge equations are exactly
\begin{equation}\label{ca:residual-edge}
 x=Dn,\qquad y=D(n-Nab).
\end{equation}

For an integer $n\ne0$, let $\Lambda_\nu(n)$ be the finite set of ordered
lists which choose, in each group $g$, $t_g$ distinct primes dividing
$|n|$. For a function $E$ of those lists, define
\begin{equation}\label{ca:marked-endpoint}
 \mathcal G_E(n)=
 \sum_{\lambda\in\Lambda_\nu(n)}
 E(\lambda)\prod_g\frac{\vartheta^{\omega_g(n)-t_g}}{V_g^{t_g}}.
\end{equation}
An empty list sum is zero. Equivalently, one can sum over the fixed finite
space of all ordered distinct prime lists and insert the condition that
every label divides $|n|$. This equivalence will permit us to take the
complete endpoint sum before a square norm.

Here is the normalization in the change of variables. Suppose the shared
labels are distinct and are coprime to both residual endpoints. The
number of group-$g$ prime factors of $Dn$ is $s_g+\omega_g(n)$, and the
corresponding statement holds at $D(n-Nab)$. The two damping factors
from the test vectors and the two from the edge give
\[
 \vartheta^{\sum_g(\omega_g(n)-t_g)}
 \vartheta^{\sum_g(\omega_g(n-Nab)-t_g)}.
\]
The mass and the edge normalization satisfy
\begin{equation}\label{ca:normalization}
 \prod_g V_g^{-M}V_g^{-t_g}
   =\sigma_\nu\prod_gV_g^{-2t_g}.
\end{equation}
The reciprocal source then gives the exact identity
\begin{equation}\label{ca:reciprocal}
 \frac1X\sigma_\nu\frac{X}{Dn}
       =\frac{\mu_{\rm sh}(\mathbf s)}n.
\end{equation}
In particular, the residual source carries $1/n$.

The physical endpoint lists decompose uniquely into their prescribed
shared coordinates and their residual ordered lists. Conversely, these
data reconstruct the two physical endpoint lists whenever the shared
labels are distinct, are coprime to the residual endpoints, and the free
labels avoid both endpoint lists. These are precisely the good-label
conditions in this reindexing. The coefficient in
\eqref{eq:gm-signed-coefficient} becomes
\begin{equation}\label{ca:coefficient-dictionary}
 -(-1)^{|A|+|B|}
 \mathcal K_A\bigl(a,P_A(\lambda_{\rm target})\bigr)
 \mathcal K_B\bigl(b,P_B(\lambda_{\rm source})\bigr).
\end{equation}
The first kernel is evaluated at the target list, and the second at the
source list. The remaining phase is $(Dab)^{i\zeta}$.

These identities apply to the endpoint-permutation averages as well.
Changing variables by a slot permutation preserves the physical vertex
set, its mass, and both endpoint functions, which depend only on the
integer position. Hence each permuted pairing equals its unpermuted
counterpart.

\subsection{Removing the finite restrictions}

We record bounds that apply to a hard source $[X,2X)$, then add the two
hard pieces of a soft source. Set
\[
 \mathcal E_\nu=
 \prod_g\frac{t_g!}{(1-\vartheta)^{t_g}V_g^{t_g}},\qquad
 S_\nu=\sum_gs_g,\qquad C_\nu=\sum_gc_g.
\]
The total absolute residual list weight at either endpoint is at most
$\mathcal E_\nu$. Indeed,
\[
 (w)_t\vartheta^{w-t}
 =t!\binom wt\vartheta^{w-t}
 \le\frac{t!}{(1-\vartheta)^t}
 \quad(w\ge t),
\]
by the binomial theorem. Here $(w)_t=w(w-1)\cdots(w-t+1)$.

Let $P$ be a common lower bound for the primes and $D_{\max}$ an upper
bound for every shared product. Suppose the two kernel factors are
bounded by $M_A,M_B$ and the two position functions by $B_F,B_H$.
Before division by $X$, the difference between the retained residual sum
and the unrestricted residual sum has absolute value at most
\begin{align}
 &\mathcal E_\nu^2 B_FM_AM_BB_H
 \left\{(C_\nu+2S_\nu)
       \left(\frac{2X}{P}+D_{\max}\right)
    +2X\sum_g\frac{s_g^2+s_gc_g}{PV_g}\right\}.
 \label{ca:finite-restrictions}
\end{align}
The unrestricted sum includes every shared tuple with the law
\eqref{ca:shared-law}, and every free tuple with its original law.

To see the terms in \eqref{ca:finite-restrictions}, fix the shared and
free tuples. A forbidden incidence at either residual endpoint imposes
one congruence modulo a prime $p\ge P$ on an interval of length at most
$2X/D$. Its number of solutions is at most $2X/(Dp)+1$. The absolute
summand, after the reciprocal is bounded on the hard source, is at most
$D B_FM_AM_BB_H\mathcal E_\nu^2$. Thus one such incidence contributes
at most the common factor times $(2X/P+D)$. There are at most
$C_\nu+2S_\nu$ incidences of this kind. A coincidence between prescribed
labels has probability at most
\[
 \sum_{p\in\PP_g}\mu_g(p)^2
 \le\frac1{PV_g}.
\]
Summing over the possible shared--shared and shared--free pairs gives
the last term of \eqref{ca:finite-restrictions}. A union bound is valid
when several of the incidences occur simultaneously.

There is also the part of the physical pairing in which a shared prime
divides a residual endpoint. Its normalized absolute value is
\begin{equation}\label{ca:overlap-bound}
 \ll M_AM_B B_FB_H\,T_\nu\sqrt{\Delta_\nu},
 \qquad
 \Delta_\nu=
 \sum_g\frac{s_g}{V_g}\sum_{p\in\PP_g}\frac1{p^2}
 \le\frac{S_\nu}{P},
\end{equation}
where $T_\nu$ is the physical row bound for this pattern. For completeness,
the squared mass of the source restricted to these incidences is at
most a fixed multiple of $B_F^2X\Delta_\nu$. This follows by
counting the multiples of the shared label once in the shared harmonic
average and once in the position sum. The same assertion holds for the
target. Apply Cauchy--Schwarz to the source-incidence and target-incidence
parts separately, use the row bound for the edge, and add them. The
unrestricted source and target squared masses are bounded by fixed
multiples of $X$, which proves \eqref{ca:overlap-bound}.

For the actual family, $t_g\le m+1$, $V_g\ge1/2$ and
$|G|\le2\log L$. Thus $\mathcal E_\nu$ and $T_\nu$ are bounded by fixed
powers of $L$. Also $M_A,M_B\le Q_0^2/\xi$,
$S_\nu\le2J\log L$, $C_\nu\le m|\BB|$, and, for every fixed $J$,
\begin{equation}\label{ca:product-bounds}
 P\ge\exp(L^{.27}),\qquad
 1\le D\le D_{\max}\le\exp(L^{.60})
\end{equation}
eventually. Divide \eqref{ca:finite-restrictions} by $X$, and use
$X\ge\exp(.75L)$. Together with \eqref{ca:overlap-bound}, this gives
\begin{equation}\label{ca:restriction-saving}
 |\mathcal R_{\nu,X}-\mathcal U_{\nu,X}|
 \le C_J L^{C_*}
 \left\{\exp\bigl(-\tfrac12L^{.27}\bigr)
             +\exp(L^{.60}-.75L)\right\}.
\end{equation}
Here $\mathcal U_{\nu,X}$ is the normalized unrestricted expression,
$C_*$ depends only on the fixed construction parameters, and $C_J$ may
depend on $J$. In particular the error is $O(L^{-A})$ for every fixed
$A$. For the raw branch the same reindex uses empty selected sets and
auxiliary kernel factors $-1$ and $1$. Their product with
$-(-1)^0$ is the raw coefficient one. Thus the same conclusion holds
for that branch. Both estimates hold uniformly in $\zeta$.

\subsection{Finite features and complete endpoint sums}

For a nonempty selected set $C$, let $\mathscr F_C$ consist of the pairs
$(j,\chi)$ such that $j$ is an occupied original product cell and
$\chi\in\mathcal C(Q_0)$. Define
\begin{align}
 u_{C,j,\chi}(v)&=\ind_{j(v)=j}\overline{\chi(v)},\notag\\
 v_{C,j,\chi}(v)&=
 \ind_{j(v)=j}\ind_{\nu_{C,j}\ge\xi}\nu_{C,j}^{-1}\chi(v).
 \label{ca:features}
\end{align}
Terms with $\nu_{C,j}=0$ are zero. Then
\begin{equation}\label{ca:feature-expansion}
 \mathcal K_C(d,v)=\sum_{\lambda\in\mathscr F_C}
             u_{C,\lambda}(d)v_{C,\lambda}(v),\qquad
 |u_{C,\lambda}|\le1,\quad |v_{C,\lambda}|\le\xi^{-1}.
\end{equation}
This is a finite identity obtained directly from
\eqref{eq:gm-cell-kernel}.

For $\lambda\in\mathscr F_A$ and $\rho\in\mathscr F_B$, form the
complete endpoints
\[
 G_{A,\lambda}(n)=\mathcal G_{v_{A,\lambda}\circ P_A}(n),
 \qquad
 G_{B,\rho}(n)=\mathcal G_{v_{B,\rho}\circ P_B}(n).
\]
Fix a shared tuple, put $Z=X/D$, and set
\begin{align}
 f_{\rho,D}(n)&=
 \frac{\overline{F(Dn)}}n G_{B,\rho}(n),\notag\\
 g_{\lambda,D}(r)&=
 G_{A,\lambda}(r)\ind_{T_X}(Dr)\widetilde H(Dr).
 \label{ca:complete-endpoints}
\end{align}
The source is supported in $(Z/2,2Z)$, and the target in $[-6Z,0)$.
For a pair of features define
\begin{align}
 \mathcal C_{D,\lambda,\rho}
  =\sum_{\alpha,\beta}\mu_A(\alpha)\mu_B(\beta)
     a^{i\zeta}u_{A,\lambda}(a)
     b^{i\zeta}u_{B,\rho}(b)
     \sum_n f_{\rho,D}(n)g_{\lambda,D}(n-Nab).
 \label{ca:product-correlation}
\end{align}
The coefficient dictionary, the two finite feature expansions, and
\eqref{ca:reciprocal} give
\begin{equation}\label{ca:unrestricted-identity}
 \mathcal U_{\nu,X}(\zeta)
 =-(-1)^{|A|+|B|}
   \sum_{\mathbf s}\mu_{\rm sh}(\mathbf s)D^{i\zeta}
     \sum_{\lambda\in\mathscr F_A,\,\rho\in\mathscr F_B}
       \mathcal C_{D,\lambda,\rho}.
\end{equation}
All rearrangements here are finite. In particular,
$G_{A,\lambda}$ and $G_{B,\rho}$ include every residual label before
any analytic estimate is applied.

We will use their full square masses. Put
\[
 C_m=(m+1)!4^{m+1},\qquad
 B_2=2x_*+2\log C_m+1.
\]
For any endpoint feature $E$ with $|E|\le\xi^{-1}$, let $W_\nu(n)$ be
the endpoint sum \eqref{ca:marked-endpoint} with $E=1$. The binomial
bound gives $W_\nu(n)\le C_m^{|G|}$ and
$|\mathcal G_E(n)|\le\xi^{-1}W_\nu(n)$. Moreover, for $T\ge1$,
\begin{equation}\label{ca:marked-first-moment}
 \sum_{0<|n|\le T}W_\nu(n)\le2T.
\end{equation}
Indeed, after fixing a distinct list with product $d$, its multiples
contribute at most $2T/d$, and its damping is at most one. Summing
$1/d$ over the lists gives at most $\prod_gV_g^{t_g}$, cancelling the
normalizing denominator. Consequently
\[
 \sum_{0<|n|\le T}|\mathcal G_E(n)|^2
 \le2T\xi^{-2}C_m^{|G|}.
\]
Since $1/n\le2/Z$ on the source, this proves, for sufficiently large $L$,
\begin{equation}\label{ca:endpoint-energies}
 \sum_n|f_{\rho,D}(n)|^2\le Z^{-1}L^{B_2},\qquad
 \sum_r|g_{\lambda,D}(r)|^2\le ZL^{B_2}.
\end{equation}
For example, bounding the positive source height by $3Z$ gives
$24\xi^{-2}C_m^{|G|}/Z$, and bounding the target height by $7Z$ gives
$14\xi^{-2}C_m^{|G|}Z$. The extra power in $B_2$ absorbs these constants.

Choose one group $\PP_0$ in the low block. It is untouched by every
comparison pattern, so $t_0=1$, and neither endpoint feature depends on
its label. The complete source factors as
\begin{equation}\label{ca:selected-low-group}
 G_{B,\rho}(n)=w_0(n)O_\rho(n),\qquad
 w_0(n)=\frac{\omega_{\PP_0}(n)
                 \vartheta^{\omega_{\PP_0}(n)-1}}{V_0}.
\end{equation}
The coefficient $O_\rho$ keeps all the remaining group sums together.
It depends only on the $Q$-smooth part of $n$ and is bounded by a fixed
power of $L$. By the invariance of $F_0$, the source in
\eqref{ca:complete-endpoints} is, up to a constant of modulus one,
\begin{equation}\label{ca:arithmetic-source}
 F_0(n)w_0(n)O_\rho(n)\frac{\psi(n/Z)}n n^{i\tau},
 \qquad |\tau|\le L^2.
\end{equation}
The selected-prime expansion in Section~\ref{ce:section} therefore has
dilation one. All other marked factors remain in $O_\rho$.

\subsection{The product dyads and their major and minor arcs}

Partition the free product values into intervals $[U,2U)$ and $[V,2V)$,
where $U,V$ are powers of two. Every summand of
\eqref{ca:product-correlation} in such a pair has
$n\in(Z/2,2Z)$ and $n-Nab\in[-6Z,0)$. Hence a nonzero product dyad
satisfies
\begin{equation}\label{ca:product-dyad-geometry}
 \frac Z8<NUV<8Z.
\end{equation}
For example, $Nab=n-(n-Nab)$ lies between $Z/2$ and $8Z$, while
$UV\le ab<4UV$. Every dyad failing \eqref{ca:product-dyad-geometry}
contributes zero.

Both $A$ and $B$ are nonempty and belong to the high groups. Thus each
sampled free product is at least $\exp(L^{.39})$. For a fixed
$c_f<.39$, say $c_f=3/8$, eventually
\begin{equation}\label{ca:free-product-ranges}
 U,V\ge\exp(L^{c_f}),\qquad ab\le\exp(L^{.60}),\qquad
 1+\log(2UV)\le L^{d_f},\quad d_f=.48.
\end{equation}
The upper bounds follow from at most $m$ selected slots in each high
group and $\log p\le L^{.46}$. They are uniform over the selected sets.
The same estimates for the shared product put
$Z=X/D$ in $[\exp(.75L),\exp(1.25L)]$ whenever the physical soft scale
is in $[\exp(.9L),\exp(1.1L)]$.

There is a fixed $C_a\ge0$, depending on $m$, such that the original
product distributions satisfy
\begin{equation}\label{ca:product-atoms}
 \sum_{\alpha:\,a(\alpha)=a}\mu_A(\alpha)\le\frac{L^{C_a}}a,
 \qquad
 \sum_{\beta:\,b(\beta)=b}\mu_B(\beta)\le\frac{L^{C_a}}b.
\end{equation}
Unique factorization determines the multiset in each group from the
product. At most $m!$ assignments yield this multiset, and their mass
is at most $2^m$ times the reciprocal of its product. Since
$|\BB|\le.07\log L$, one can take any
$C_a>.07\log(m!2^m)$. This argument includes products with repeated
prime factors. Restriction to a product dyad gives atom bounds
$L^{C_a}/U$ and $L^{C_a}/V$, and total masses at most one.

Fix a desired minor-arc exponent $B>0$ and put
\begin{equation}\label{ca:major-parameters}
 \Gamma=2C_a+2B+8,\qquad R_0=\lceil L^\Gamma\rceil,
 \qquad S=L^{d_f+\Gamma},\qquad
 \Delta_r=\frac{S}{NrUV}\quad(1\le r\le R_0).
\end{equation}
Let $\mathfrak M$ be the union, on $\R/\Z$, of the arcs of radius
$\Delta_r$ around every rational with denominator $Nr$, for
$1\le r\le R_0$. The free-label multiplier of the dyad is
\[
 M(\theta)=\sum_{\alpha,\beta}\mu_A(\alpha)\mu_B(\beta)
       a^{i\zeta}u_{A,\lambda}(a)b^{i\zeta}u_{B,\rho}(b)
       e(-Nab\theta),
\]
where the two sums are restricted to their dyads. Its absolute value
is at most one everywhere.

\begin{lemma}\label{ca:minor-multiplier}
For sufficiently large $L$, $|M(\theta)|\le L^{-B}$ on
$\mathfrak M^c$, uniformly in both endpoint features and $\zeta$.
\end{lemma}

\begin{proof}
Put $T=UV/S$, which tends to infinity. Dirichlet approximation gives
coprime integers $a_0,r$, with $1\le r\le T$, such that
\[
 |N\theta-a_0/r|\le\frac1{rT},\qquad
 |N\theta-a_0/r|\le\frac1{r^2}.
\]
If $r\le R_0$, division by $N$ puts $\theta$ in the arc of radius
$S/(NrUV)$ about $a_0/(Nr)$. Hence $r>R_0$ on the minor arcs.

We recall the elementary weighted bilinear bound in this normalization.
For product distributions of mass at most one, supported in
$[U,2U)$ and $[V,2V)$, with atoms at most $K/U$ and $K/V$, and for unit
coefficients, a reduced approximation $|\alpha-a_0/r|\le r^{-2}$ gives
\begin{equation}\label{ca:bilinear-bound}
 \left|\sum_{a,b}c_ad_b e(\alpha ab)\right|
 \le4K\left\{\frac1V+\frac1r+
       \frac{1+\log(2r)}U+
       \frac{r(1+\log(2r))}{UV}\right\}^{1/2}.
\end{equation}
One obtains this by Cauchy--Schwarz in the $a$ variable. Expanding the
square in $b$, the geometric sum in $a$ is bounded by
$\min(2U,\|\alpha(b-b')\|^{-1})$. Sorting the differences modulo $r$
and summing the reciprocal distances $j/r$ gives the last three terms
in braces. The diagonal gives $1/V$. The atom bounds supply the two
factors of $K$ before the square root. The same proof first groups
the original tuples by product, so it applies to our distributions.

Apply \eqref{ca:bilinear-bound} with $\alpha=-N\theta$ and
$K=L^{C_a}$. The two terms involving $1/U$ or $1/V$ are smaller than
every fixed negative power of $L$. The other terms are bounded by
$L^{-\Gamma}$, since $r>R_0$, $r\le UV/S$, and
$1+\log(2r)\le L^{d_f}$. The margin eight in $\Gamma$ absorbs the
constant and proves the claim.
\end{proof}

\begin{lemma}\label{ca:major-energy}
For every fixed $A_1>0$, the complete source in
\eqref{ca:arithmetic-source} satisfies
\begin{equation}\label{ca:major-energy-bound}
 \int_{\mathfrak M}|\widehat f_{\rho,D}(\theta)|^2\,d\theta
       \le Z^{-1}L^{-A_1}
\end{equation}
for sufficiently large $L$, uniformly in the shared tuple, the two
features, the retained product dyad, and $|\zeta|\le L^2$.
\end{lemma}

\begin{proof}
We verify the parameters for the complete selected-mark estimate in
Section~\ref{ce:section}. The chosen low group has
\[
 V_0\ge\tfrac12,\qquad
 \exp(L^{.27})\le p\le\exp(L^{.36})\quad(p\in\PP_0).
\]
All its primes are coprime to $Nr$, since $N$ is $N^\varepsilon$-rough
and $r\le R_0$ is bounded by a fixed power of $L$. Keep the canonical
$r$-supported part $u$ only when
$u\le U_0=\exp(L^{.39}/4)$. With $H_0=\lfloor8Z\rfloor$, we have
\begin{equation}\label{ca:height-check}
 p^2uNr\le H_0.
\end{equation}
Indeed $NUV<8Z$ by \eqref{ca:product-dyad-geometry}, whereas
$p^2ur/(UV)$ tends to zero uniformly. The sharper lower bound
$UV\ge\tfrac14\exp(2L^{.39})$ bounds its logarithm by
$2L^{.36}-\tfrac74L^{.39}+O(\log L)$, which tends to minus infinity.
Thus the left side of
\eqref{ca:height-check} is eventually at most $4Z$, and its
integrality gives the displayed inequality. Likewise
$Z/(up)\in[\exp(.75L),\exp(1.25L)]$ eventually, after using the
interior physical scale and \eqref{ca:product-bounds}.

Delete the $N$-nonunits and the terms whose $r$-supported part exceeds
$U_0$. Their full-circle energies are $Z^{-1}L^{-A'}$ for every fixed
$A'$, by \eqref{ce:nonunit-delete} and \eqref{ce:large-delete}.
The coefficient cap required there follows from
\eqref{ca:selected-low-group}. These deletions occur in the complete
source coefficient.

For a retained $u$, write the positive source integer as $upv$, with
$(v,Nr)=1$, and set $g=(u,r)$ and $q_r=N(r/g)$. Since $(N,r)=1$, the
integer $u/g$ is a unit modulo $q_r$, and
\[
 e\left(\frac{upva_0}{Nr}\right)
       =e\left(\frac{(u/g)pva_0}{q_r}\right).
\]
Every residue modulo $q_r$ occurs $g$ times as $a_0$ runs modulo $Nr$.
The exact character identity \eqref{ce:exact-energy} therefore has
the factor $gq_r/\varphi(q_r)$. The principal character is bounded by
Theorem~\ref{pc:principal-unit-cancellation} and
Corollary~\ref{pc:oscillatory-tests}, with dilation one. The remaining
coefficient is the entire $O_\rho$. For a nonprincipal character, use
the dyadic prime slices and the reciprocal Mellin identity
\eqref{ce:mellin}. Its external factor is $1/Z$. The original $V_0$
normalizes every slice. Corollary~\ref{ai:twisted-ranges} applies
because $q_r\le e^{2L}$ and the truncated frequencies are at most
$e^{3L}$. The fixed smooth profile has arbitrarily rapid Fourier-tail
decay. The residual orthogonality estimate
\eqref{ce:interval-orthogonality} controls that tail with the same
quotient factor.

It follows from \eqref{ce:total-residue} that the complete residue
energy for this $u$ is at most $(u,r)u^{-2}L^{-A'}$ for any prescribed
$A'$. Minkowski and \eqref{ce:outer-energy} give the full retained
energy at most $r^4L^{-A'}$. The selected-prime square replacement is
valid with both deletion masks inside its coefficient, by
\eqref{ce:replacement} and \eqref{ca:height-check}.

Finally, \eqref{ca:product-dyad-geometry} and
\eqref{ca:major-parameters} give $Z\Delta_r\le8S/r$. Thus both $R_0$
and $Z\Delta_r$ have fixed polynomial bounds. The major-set cover and
the three-part deletion inequality at the end of
Section~\ref{ce:section}, with $A'$ increased, prove
\eqref{ca:major-energy-bound}. This accounts for the full residue
multiplicity, the totient factor, and every prime slice.
\end{proof}

For finite sequences use the Fourier convention
$\widehat f(\theta)=\sum_nf(n)e(n\theta)$. Finite orthogonality gives
the exact identity
\begin{equation}\label{ca:fourier-comparison}
 \mathcal C_{D,\lambda,\rho}^{U,V}
  =\int_{\R/\Z}\widehat f_{\rho,D}(\theta)
          \widehat g_{\lambda,D}(-\theta)M(\theta)\,d\theta.
\end{equation}
The superscript denotes restriction to the two free product dyads.
Apply Cauchy--Schwarz on $\mathfrak M$ and $\mathfrak M^c$, using
$|M|\le1$ on the former and Lemma~\ref{ca:minor-multiplier} on the
latter. Parseval and \eqref{ca:endpoint-energies} yield
\begin{equation}\label{ca:one-feature-bound}
 |\mathcal C_{D,\lambda,\rho}^{U,V}|
 \le L^{(B_2-A_1)/2}+L^{B_2-B}.
\end{equation}
Both exponents can be made arbitrarily negative after the kernel
parameters have been fixed.

\subsection{Summing every feature and every comparison pattern}

For a selected product, $\log a\le C_m'\log L\,L^{.46}$. It follows
that the number of occupied product dyads is at most $L^{1.46}$.
The number of occupied logarithmic cells is at most
$C_m'\log L\,L^{.46}/h+2$. Since
$|\mathcal C(Q_0)|\le Q_0^2$, eventually
\begin{equation}\label{ca:feature-count}
 |\mathscr F_C|\le L^{h_*+2q_*+.46+4}.
\end{equation}
These counts are for the full product spaces. The mass threshold
$\xi$ only removes terms from the endpoint features.

Put
\[
 C_{\rm sum}=2m\log2+
       2(h_*+2q_*+.46+4)+2(1.46)+1.
\]
The number of nonraw patterns is at most
$2^{m|\BB|}\le L^{2m\log2}$. Thus the product of this count, both
feature counts, and both dyad counts is at most $L^{C_{\rm sum}-1}$.
Given $A>0$, choose $B\ge B_2+A+C_{\rm sum}+3$ and
$A_1\ge B_2+2(A+C_{\rm sum}+3)$ in
\eqref{ca:one-feature-bound}. Sum it over all features and all retained
product dyads. Then average over the shared law, whose mass is exactly
one. The phase $D^{i\zeta}$ and the sign in
\eqref{ca:unrestricted-identity} have modulus one. This proves
\begin{equation}\label{ca:all-comparisons}
 \sum_{\nu\ne0}|\mathcal U_{\nu,X}(\zeta)|\le L^{-A-1}
\end{equation}
eventually. Adding \eqref{ca:restriction-saving} for the two hard
source pieces and all patterns gives
\begin{equation}\label{ca:physical-comparisons}
 \sum_{\nu\ne0}|\mathcal R_{\nu,X}(\zeta)|\le L^{-A}
 \qquad(|\zeta|\le L^2).
\end{equation}
All choices in this summation occur after $m,q_*,h_*,x_*$ and $J$.
They change the arithmetic precision and its threshold. The graph
family and its frequency range stay fixed.

\subsection{Using the full physical moment}

We spell out the moment-to-pairing step with the common target. Let a
finite weighted graph have integer positions, and suppose every edge
has displacement $kd$ with $k\ne0$ and $|d|\le\mathcal B$. For its
position roots $u_n$, let
$T_R=\sum_{n\in I}\langle u_n,(AA^*)^Ru_n\rangle$.
If $f=\sum_{n\in I}a_nu_n$ and $|a_n|\le1$, then
\begin{equation}\label{ca:lattice-pairing}
 |\langle f,Ag\rangle|
 \le\sqrt3\,(\mathcal B+2)^{1/(2R)}
       \|g\|\,\|f\|^{1-1/R}T_R^{1/(2R)}.
\end{equation}
To prove this, partition each residue class modulo $|k|$ into successive
blocks of $b=\lceil\mathcal B\rceil$ positions. Write $f_j$ for the
source in a block and restrict $g$ to that block and its two neighbors.
Every coordinate of $g$ belongs to at most three such neighborhoods.
Spectral H\"older for the positive operator $AA^*$ gives
\[
 \|A^*f_j\|\le\|f_j\|^{1-1/R}
        \langle f_j,(AA^*)^Rf_j\rangle^{1/(2R)}.
\]
Cauchy--Schwarz in the at most $b$ roots of a block bounds its last
quadratic form by $b$ times the sum of its individual root moments.
H\"older in the blocks, with exponents $2$, $2R/(R-1)$ and $2R$,
now proves \eqref{ca:lattice-pairing}. Orthogonality of the position
fibers gives $\sum_j\|f_j\|^2=\|f\|^2$, and the three-neighborhood
overlap gives the factor $\sqrt3$.

Apply this to a hard source $[Z_0,2Z_0)$ of the actual physical graph.
The root coefficient is
$d_\vartheta(n)(Z_0/n)F(n)$, of modulus at most one on the physical
vertices. Counting the ordered endpoint labels by their products gives
source and common-target squared masses at most $24Z_0$. Thus both
norms are at most $5\sqrt{Z_0}$. The constructed moment theorem gives
$T_R\le Z_0(L^{-E})^{2R}$. Substitution into
\eqref{ca:lattice-pairing}, followed by division by $Z_0$, yields
\begin{equation}\label{ca:hard-physical-response}
 |\mathcal R_{{\rm full},Z_0}(\zeta)|
 \le25\sqrt3\,(\mathcal B+2)^{1/(2R)}L^{-E}.
\end{equation}
Here $R=\lceil L^{.52}\rceil$ and
$\log\mathcal B=O_J(L^{.46}\log L)$, so the middle factor is at most
two eventually. The powers of $Z_0$ cancel exactly.

For the soft source, add the estimates at $Z_0=Y$ and $Z_0=X$, using
$T_X$ in both. The identities
$Y^{-1}(Y/x)=X^{-1}(X/x)=1/x$ show that their sum is the original
normalized soft pairing. In particular,
\begin{equation}\label{ca:soft-full-response}
 |\mathcal R_{{\rm full},X}(\zeta)|\le100\sqrt3 L^{-E}
 \qquad(|\zeta|\le L^2).
\end{equation}
The source cutoff in the arithmetic argument is still $\psi(x/X)$.
The two hard restrictions have been summed before
\eqref{ca:arithmetic-source} is used.

Choose $E=30$ before invoking
Theorem~\ref{thm:gm-constructed-moment}. That theorem chooses the
kernel parameters and then a lower bound for $J$. Fix $J$ afterward.
Equation~\eqref{ca:soft-full-response} is then at most $L^{-27}$
eventually. Put $C=2m\log2$, and choose the arithmetic precision so
that every comparison term is at most $L^{-(27+C)}$. There are at
most $L^C$ such terms, so their sum is at most $L^{-27}$. Choose each
of the two hard raw restriction errors at precision $L^{-27}$ as well.
The full graph is the sum of its raw and comparison branches. Hence
the normalized unrestricted raw expression satisfies
\begin{equation}\label{ca:raw-low-frequency}
 |\mathcal U_{0,X}(-2\pi t)|\le4L^{-27}\le L^{-26}
 \qquad(|t|\le L)
\end{equation}
for sufficiently large $L$. The fixed choice $|t|\le L$ is valid
because $2\pi L\le L^2$ eventually.

\subsection{Mellin inversion and the global dyadic sum}

Put
\begin{equation}\label{ca:one-mark}
 W(n)=\prod_g\frac{\omega_g(n)\vartheta^{\omega_g(n)-1}}{V_g}
 \quad(n\ge1),
\end{equation}
where a factor with $\omega_g(n)=0$ is zero. The raw branch has no
free labels and has $t_g=1$ in every group. Its unrestricted expression
therefore simplifies to
\begin{align}
 \mathcal U_{0,X}(-2\pi t)
  =\sum_{\mathbf s}\mu_{\rm sh}(\mathbf s)
       \sum_{n\ge1}&\frac{W(n)W(|n-N|)}n F_0(n)
             \psi(Dn/X)\ind_{T_X}(D(n-N))\notag\\
       &\quad\cdot\widetilde H(D(n-N))e\bigl(t\log(n/N)\bigr).
 \label{ca:raw-frequency-identity}
\end{align}
The value at $n=N$ is zero. In obtaining this identity, the shared
factor $D^{-2\pi it}$ multiplies the conjugated source phase
$(Dn/N)^{2\pi it}$, giving $(n/N)^{2\pi it}$.

Let $\chi$ be a fixed real smooth function supported in $(1/4,3/4)$,
and put
\begin{equation}\label{ca:mellin-profile}
 \Phi(u)=e^u\chi(e^u),\qquad
 \widehat\Phi(t)=\int_\R\Phi(u)e(-tu)\,du.
\end{equation}
This is a smooth compactly supported function on $\R$. Fourier
inversion gives
\[
 \int_\R\widehat\Phi(t)e\bigl(t\log(n/N)\bigr)\,dt
       =\frac nN\chi(n/N).
\]
Multiplying \eqref{ca:raw-frequency-identity} by $\widehat\Phi(t)$ and
integrating is legitimate because its sums are finite. On the support
of the resulting expression, $N/4<n<3N/4$, and
$\psi(Dn/X)\ne0$ implies $Dn<2X$. Hence
$-6X<D(n-N)<0$, so the common-target indicator is one. If $H$ is
$Q$-smooth-invariant, then $H(D(N-n))=H(N-n)$ as well. We obtain
\begin{align}
 \int_\R\widehat\Phi(t)\mathcal U_{0,X}(-2\pi t)\,dt
 =\frac1N\sum_{0<n<N}&\chi(n/N)W(n)W(N-n)F_0(n)H(N-n)\notag\\
 &\quad\cdot\sum_{\mathbf s}\mu_{\rm sh}(\mathbf s)\psi(Dn/X).
 \label{ca:raw-mellin}
\end{align}
This also proves directly why the positive-ratio profile is
$v\chi(v)$.

We bound the complementary frequencies using the same raw expression.
Let $M_1=4^{|G|}$, so that $W(n)\le M_1$. For fixed $D$, the nonzero
source integers lie in $(Z/2,2Z)$, where $1/n\le2/Z$. There are at most
$2Z$ such positive integers when $Z\ge1$. The shared law has total
mass one, and consequently
\begin{equation}\label{ca:raw-all-frequency}
 |\mathcal U_{0,X}(-2\pi t)|\le4M_1^2
       \le L^{4\log4+2}\quad(t\in\R).
\end{equation}
For every integer $K\ge0$,
\[
 \int_{|t|>L}|\widehat\Phi(t)|\,dt
 \le L^{-K}\int_\R |t|^K|\widehat\Phi(t)|\,dt.
\]
The last integral is finite. Therefore the tail in
\eqref{ca:raw-mellin} is smaller than any prescribed negative power of
$L$ after choosing $K$. This choice follows the fixed kernel and $J$.
Only its constant and the final threshold depend on $K$.

The low-frequency bound \eqref{ca:raw-low-frequency} is $L^{-26}$. Its integral
against $|\widehat\Phi|$, and the tail just estimated, give
\begin{equation}\label{ca:one-soft-dyad}
 \left|\int_\R\widehat\Phi(t)
                \mathcal U_{0,X}(-2\pi t)\,dt\right|
       \le L^{-24}
\end{equation}
for every active soft source scale.

Choose $\psi$ to be a smooth dyadic partition. More explicitly, let
$\eta$ be smooth, equal to one on $(-\infty,1]$, equal to zero on
$[2,\infty)$, and valued in $[0,1]$, and set
$\psi(v)=\eta(v)-\eta(2v)$. For $2\le x\le2^K$,
\begin{equation}\label{ca:dyadic-partition}
 \sum_{j=1}^K\psi(x/2^j)
       =\eta(x/2^K)-\eta(x)=1.
\end{equation}
Take $K=1+\lceil2L/\log2\rceil$ and $X_j=2^j$. Every shared product
satisfies $D\le\exp(L^{.60})\le\exp(L/20)$ eventually. On the support of $\chi(n/N)$ this
puts $Dn$ in $[2,e^{2L}]$ eventually, so
\eqref{ca:dyadic-partition} applies. If the $j$th summand is nonzero,
\[
 \frac N8<X_j<\frac32N\exp(L/20).
\]
Thus every contributing scale lies in
$[\exp(.9L),\exp(1.1L)]$ for large $L$. At each such scale the two
hard source scales lie in the moment range. Every other scale gives
zero in \eqref{ca:raw-mellin} after inversion.

Sum \eqref{ca:raw-mellin} over $j$. The dyadic partition is applied
for each shared tuple, after which
$\sum_{\mathbf s}\mu_{\rm sh}(\mathbf s)=1$. Since $K\le L^2$
eventually, \eqref{ca:one-soft-dyad} proves the following statement.

\begin{proposition}[Centered marked correlation]\label{ca:raw-correlation}
Fix $0<\varepsilon<1/4$ and a real smooth cutoff $\chi$ supported in
$(1/4,3/4)$. Choose the graph construction at the precision above, and
then fix $J$ at least its prescribed lower bound. For all sufficiently
large $N$ which are $N^\varepsilon$-rough, every real function $H$ on
the positive integers satisfying
\[
 |H(n)|\le1,\qquad H(dn)=H(n)
 \quad(d\text{ positive and }Q\text{-smooth},\ n\ge1)
\]
satisfies
\begin{equation}\label{ca:raw-correlation-bound}
 \left|\frac1N\sum_{0<n<N}
   \chi(n/N)W(n)W(N-n)F_0(n)H(N-n)\right|\le L^{-22}.
\end{equation}
The threshold is uniform over these functions $H$. The construction
parameters precede $J$, and $J$ precedes the final threshold in $N$.
\end{proposition}

\begin{proof}
Sum \eqref{ca:raw-mellin} over the $K\le L^2$ dyads in
\eqref{ca:dyadic-partition} and apply \eqref{ca:one-soft-dyad}. All
endpoint bounds used above depend only on $|H|\le1$ and its stated
invariance, so the threshold is uniform in $H$.
\end{proof}

The two applications use the smoothness indicator and the invariant
principal model for $H$. Their common weight is
$\chi(n/N)W(n)W(N-n)/N$. The positive baseline and the final implication
from these centered estimates are given in
Proposition~\ref{pos:fixed-exponent}.
\section{Positive correlation and smooth summands}\label{sec:positivity}

Fix $0<\varepsilon<1/4$, put $L=\log N$ and $y=N^\varepsilon$, and use
the prime groups $\PP_g$ of Section~\ref{sec:graph-moment}. Throughout
this section
\[
 q=\frac1{256},\qquad d_0=\frac{49}{100},\qquad Q=\exp(L^{d_0}).
\]
Write $s=|\SSS|+|\BB|$, and retain the notation
$V_g=\sum_{p\in\PP_g}p^{-1}$ and $\mu_g(p)=(V_gp)^{-1}$.
For positive integers $n$, define the original one-mark weights by
\begin{equation}\label{pos:one-mark-weight}
 \omega_g(n)=|\{p\in\PP_g:p\mid n\}|,\qquad
 w_g(n)=\frac{\omega_g(n)q^{\omega_g(n)-1}}{V_g},\qquad
 W(n)=\prod_g w_g(n).
\end{equation}
The value of $w_g(n)$ is zero when $\omega_g(n)=0$.
In particular all these weights are nonnegative. The group estimates
\eqref{eq:gm-group-data} imply, for large $L$,
\begin{equation}\label{pos:group-bounds}
 s\le2\log L,\qquad \frac12\le V_g\le\frac32,\qquad
 e^{L^{27/100}}<p\le e^{L^{46/100}}\quad(p\in\PP_g).
\end{equation}
These bounds involve no slot parameter $J$.

\subsection{The original marked mass}

\begin{lemma}[Uniform marked CRT interval bound]\label{pos:crt-interval}
Suppose that $N$ is coprime to every group prime. For sufficiently large
$L$, uniformly over integer intervals $I\subseteq[1,N)$ with
$|I|\ge e^{L/2}/2$,
\begin{equation}\label{pos:interval-bound}
 \sum_{n\in I}W(n)W(N-n)\ge |I|L^{-15}.
\end{equation}
\end{lemma}

\begin{proof}
We give the interval comparison with its original harmonic
normalizations. Expand each factor in \eqref{pos:one-mark-weight} by
choosing a marked prime $p_g\mid n$ and a marked prime $r_g\mid N-n$.
The choice $p_g=r_g$ contributes zero, since $p_g\nmid N$.
For a fixed choice with $p_g\ne r_g$ in every group, put
\[
 A=\prod_g p_gr_g,\qquad
 \mathcal P'=\left(\bigcup_g\PP_g\right)
                     \setminus\{p_g,r_g:g\}.
\]
The marked congruences specify a single residue $z\pmod A$. Their
contribution before the factors $V_g^{-2}$ are inserted is
\begin{equation}\label{pos:marked-tuple-sum}
 \sum_{n\in I}\ind_{n\equiv z\bmod A}
 \prod_{p\in\mathcal P'}
 \left(1-(1-q)(\ind_{p\mid n}+\ind_{p\mid N-n})\right).
\end{equation}
The two residue classes in each parenthesis are distinct. Thus its loss
lies in $[0,1]$, and its uniform residue mean is
\[
 \delta_p=\frac{2(1-q)}p.
\]
Set $\mu=\prod_{p\in\mathcal P'}(1-\delta_p)$.
We claim that \eqref{pos:marked-tuple-sum} is at least
\begin{equation}\label{pos:tuple-half-mean}
 \frac{|I|}{2A}\mu.
\end{equation}

Let $K$ be the least odd integer at least $40\log L$. The odd
Bonferroni truncation of the product in \eqref{pos:marked-tuple-sum}
is a pointwise lower bound. For a subset of $j$ unmarked primes, the
Chinese remainder theorem gives $2^j$ distinct residue classes modulo
$A$ times their product. Each class contains
$|I|/(A\prod p)$ integers of $I$, with error at most one.
Consequently the sum of the truncated product differs from
\[
 \frac{|I|}{A}\sum_{j=0}^{K}(-1)^j e_j((\delta_p)_{p\in\mathcal P'})
\]
by at most the following quantity, where $e_j$ denotes the elementary
symmetric polynomial of degree $j$,
\begin{equation}\label{pos:crt-boundary-error}
 B_K=\sum_{j=0}^{K}2^j\binom{|\mathcal P'|}{j}
 \le(K+1)\bigl(2(|\mathcal P'|+1)\bigr)^K.
\end{equation}
The coefficients $(1-q)^j$ only decrease this error.

By \eqref{pos:group-bounds},
\[
 \sum_{p\in\mathcal P'}\delta_p
 \le2\sum_gV_g\le3s\le6\log L.
\]
Writing $e=\exp(1)$, the discarded mean terms satisfy
\begin{align*}
 \sum_{j>K}e_j((\delta_p)_p)
 &\le e^{-K}\prod_{p\in\mathcal P'}(1+e\delta_p)\\
 &\le\exp\!\left(-K+e\sum_{p\in\mathcal P'}\delta_p\right)
 \le L^{-22}.
\end{align*}
For large $L$, every $\delta_p\le1/2$. The inequality
$\log(1-t)\ge-2t$ for $0\le t\le1/2$ gives
\begin{equation}\label{pos:tuple-mean-lower}
 \mu\ge\exp\!\left(-2\sum_{p\in\mathcal P'}\delta_p\right)
       \ge L^{-12}.
\end{equation}
Also
\[
 \log A\le2sL^{46/100}\le4L^{46/100}\log L,
 \qquad |\mathcal P'|\le e^{L^{46/100}},
\]
so \eqref{pos:crt-boundary-error} gives
$B_K\le\exp(O(L^{46/100}\log L))$.
The lower truncation therefore bounds \eqref{pos:marked-tuple-sum}
from below by
\[
 \frac{|I|}{A}(\mu-L^{-22})-B_K.
\]
Since $|I|\ge e^{L/2}/2$, it follows uniformly in the marked primes,
the target residue and the interval that
\[
 L^{-22}\le\frac\mu4,
 \qquad B_K\le\frac{|I|\mu}{4A}
\]
for all sufficiently large $L$. The lower Bonferroni bound, the mean
tail estimate and these two inequalities prove
\eqref{pos:tuple-half-mean}.

Sum \eqref{pos:tuple-half-mean} over the marked choices with their
original coefficient $\prod_gV_g^{-2}$. The mean factors across groups.
Its factor for a group $g$ is
\begin{equation}\label{pos:group-mean}
 \beta_g=\sum_{\substack{p,r\in\PP_g\\p\ne r}}
    \mu_g(p)\mu_g(r)
    \prod_{\ell\in\PP_g\setminus\{p,r\}}
       \left(1-\frac{2(1-q)}\ell\right).
\end{equation}
The same logarithmic inequality shows that the product in this sum is
at least $e^{-4V_g}$. Moreover,
\[
 \sum_{\substack{p,r\in\PP_g\\p\ne r}}\mu_g(p)\mu_g(r)
 =1-\sum_{p\in\PP_g}\mu_g(p)^2
 \ge1-\frac1{V_g\min\PP_g}\ge\frac12
\]
eventually. Hence $\beta_g\ge\tfrac12e^{-4V_g}$, and therefore
\begin{equation}\label{pos:interval-half-model}
 \sum_{n\in I}W(n)W(N-n)
 \ge\frac{|I|}{2}\prod_g\beta_g
 \ge |I|\,2^{-(s+1)}\exp\!\left(-4\sum_gV_g\right).
\end{equation}
Here the reciprocal factor $A^{-1}$ in the CRT mean has supplied one
factor $p^{-1}$ for each marked prime. In combination with $V_g^{-2}$,
these are exactly the harmonic probabilities in \eqref{pos:group-mean}.

Finally, $\sum_gV_g\le3s/2$, $s\le2\log L$ and $L\ge e$ give
\[
 2^{-(s+1)}\exp\!\left(-4\sum_gV_g\right)
 \ge e^{-7s-1}\ge e^{-14\log L-1}\ge L^{-15}.
\]
This proves \eqref{pos:interval-bound}.
\end{proof}

Let $\chi$ be the fixed smooth cutoff used in the comparison section.
We use
\begin{equation}\label{pos:cutoff-properties}
 \begin{gathered}
 0\le\chi\le1,\qquad \chi(1-t)=\chi(t),\\
 \chi(t)=0\quad(t\notin(1/4,3/4)),\qquad
 \chi(t)=1\quad(1/3\le t\le2/3).
 \end{gathered}
\end{equation}

\begin{lemma}\label{pos:marked-pair-mass}
For every sufficiently large $N$ that is $N^\varepsilon$-rough,
\begin{equation}\label{pos:marked-pair-lower}
 \sum_{0<n<N}\chi(n/N)W(n)W(N-n)
       \ge\frac N4L^{-15}.
\end{equation}
\end{lemma}

\begin{proof}
Every group prime is at most $\exp(L^{46/100})<N^\varepsilon$ for
large $N$, so roughness gives $p\nmid N$ for every such prime.
Put $h=\lfloor N/3\rfloor$ and
\[
 I=[h+1,2h)\cap\Z.
\]
For $N\ge24$, this interval lies in $[N/3,2N/3]$, has
$|I|=h-1\ge N/4$, and consequently has
$|I|\ge\sqrt N/2=e^{L/2}/2$.
Apply Lemma~\ref{pos:crt-interval}. On $I$ the cutoff equals one,
while all summands outside $I$ are nonnegative. This proves
\eqref{pos:marked-pair-lower}.
\end{proof}

\subsection{The principal baseline}

Use the extension $\mathcal M$ from \eqref{pc:model-extension} and put
\begin{equation}\label{pos:model-endpoints}
 m(n)=\mathcal M(n^\sharp),\qquad
 F_0(n)=f_y(n)-m(n)\quad(n\ge1),\qquad
 c_\varepsilon=\frac12\rho(2/\varepsilon)>0.
\end{equation}
Since $Q\le y$ for large $N$, this $F_0$ is the centered function $F$
in \eqref{pc:model-extension}.

\begin{lemma}\label{pos:model-positive}
For sufficiently large $N$,
\[
 c_\varepsilon\le\mathcal M(x)\le1\qquad(x>0),
 \qquad c_\varepsilon\le m(n)\le1\qquad(n\ge1).
\]
Both $f_y$ and $m$ are invariant under multiplication by a positive
$Q$-smooth integer.
\end{lemma}

\begin{proof}
For $e^{L/2}\le x\le e^{2L}$,
Lemma~\ref{pc:model-properties} gives
\[
 \mathcal M(x)
 =\rho\!\left(\frac{\log x}{\varepsilon L}\right)
       +O_\varepsilon\bigl(L^{-1/50}(\log L)^2\bigr).
\]
The argument of $\rho$ is at most $2/\varepsilon$, and $\rho$ is
nonincreasing. The error is eventually at most
$\rho(2/\varepsilon)/2$, so $\mathcal M(x)\ge c_\varepsilon$.
The upper bound on this interval is also part of
Lemma~\ref{pc:model-properties}. Outside the interval,
$\mathcal M(x)=\rho(1/\varepsilon)$, which belongs to
$[\rho(2/\varepsilon),1]$. This proves both displayed bounds.

If $D$ is $Q$-smooth, then $(Dn)^\sharp=n^\sharp$, so
$m(Dn)=m(n)$. Since every prime factor of $D$ is at most $Q\le y$,
the integer $Dn$ is $y$-smooth exactly when $n$ is $y$-smooth.
Thus $f_y(Dn)=f_y(n)$ as well.
\end{proof}

For real functions $F,G$ on the positive integers, write
\begin{equation}\label{pos:correlation}
 \mathcal C_N(F,G)=\frac1N\sum_{0<n<N}
       \chi(n/N)W(n)W(N-n)F(n)G(N-n).
\end{equation}

\begin{lemma}\label{pos:model-baseline}
For every sufficiently large $N$ that is $N^\varepsilon$-rough,
\begin{equation}\label{pos:baseline-lower}
 \mathcal C_N(m,m)\ge\frac{c_\varepsilon^2}{4}L^{-15}.
\end{equation}
\end{lemma}

\begin{proof}
Each factor $m(n)m(N-n)$ in \eqref{pos:correlation} is at least
$c_\varepsilon^2$. The remaining weight is nonnegative.
Apply Lemma~\ref{pos:marked-pair-mass} and divide by $N$.
\end{proof}

\subsection{The fixed-exponent implication}

The universal raw-correlation estimate supplied by the comparison
section, \eqref{ca:raw-correlation-bound}, has the following precise form.
For every fixed $0<\varepsilon<1/4$ and all sufficiently large
$N^\varepsilon$-rough targets $N$,
\begin{equation}\label{pos:raw-hypothesis}
 |\mathcal C_N(F_0,H)|\le L^{-22}
\end{equation}
for every real function $H$ on the positive integers satisfying
\begin{equation}\label{pos:admissible-endpoint}
 |H(n)|\le1,\qquad H(Dn)=H(n)
 \quad(n\ge1,\ D\text{ a positive }Q\text{-smooth integer}).
\end{equation}
The function $H$ may be chosen after $N$ and its prime groups.
The graph construction and its constants are fixed before that choice.

\begin{proposition}[Fixed-exponent implication]\label{pos:fixed-exponent}
Fix $0<\varepsilon<1/4$ and assume
\eqref{pos:raw-hypothesis} for the functions
\eqref{pos:admissible-endpoint}. Every sufficiently large
$N^\varepsilon$-rough integer $N$ is a sum of two positive
$N^\varepsilon$-smooth integers.
\end{proposition}

\begin{proof}
The functions $H=f_y$ and $H=m$ satisfy
\eqref{pos:admissible-endpoint} by Lemma~\ref{pos:model-positive}.
Thus
\begin{equation}\label{pos:two-errors}
 |\mathcal C_N(F_0,f_y)|\le L^{-22},\qquad
 |\mathcal C_N(F_0,m)|\le L^{-22}.
\end{equation}
The identity
\[
 f_y(n)f_y(N-n)-m(n)m(N-n)
 =F_0(n)f_y(N-n)+m(n)F_0(N-n)
\]
is exact. Under $n\mapsto N-n$, the interval $0<n<N$ and the weight
$\chi(n/N)W(n)W(N-n)$ are unchanged. Consequently
\begin{equation}\label{pos:decomposition}
 \mathcal C_N(f_y,f_y)
 =\mathcal C_N(m,m)+\mathcal C_N(F_0,f_y)
                         +\mathcal C_N(F_0,m).
\end{equation}
This reflection uses the same normalization at both endpoints.
Equivalently, for the reciprocal cutoff $\Psi(t)=t\chi(t)$,
\[
 \frac{\Psi(n/N)}n=\frac{\chi(n/N)}N,
 \qquad \frac{t}{1-t}\Psi(1-t)=\Psi(t)
 \quad(0<t<1).
\]

Since $c_\varepsilon>0$ is fixed and $L^{-7}\longrightarrow0$,
\[
 2L^{-22}<\frac{c_\varepsilon^2}{4}L^{-15}
\]
for all sufficiently large $N$. Combining
\eqref{pos:baseline-lower}, \eqref{pos:two-errors} and
\eqref{pos:decomposition} yields
\begin{equation}\label{pos:positive-correlation}
 \mathcal C_N(f_y,f_y)>0.
\end{equation}
Every summand in this last correlation is nonnegative. Hence some
integer $n$ with $0<n<N$ satisfies $f_y(n)f_y(N-n)=1$.
The two positive integers $n$ and $N-n$ are therefore $y$-smooth and
sum to $N$, as required.
\end{proof}
\subsection*{Completion of the proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $0<\varepsilon<1/4$ and choose the smooth symmetric cutoff used in
Section~\ref{sec:positivity}. Proposition~\ref{ca:raw-correlation} supplies
\eqref{pos:raw-hypothesis} uniformly for all the endpoint functions in
\eqref{pos:admissible-endpoint}. Proposition~\ref{pos:fixed-exponent}
therefore gives the required representation for every sufficiently
large $N^\varepsilon$-rough target $N$. Lemma~\ref{lem:rough-reduction}
then gives the assertion for every fixed positive exponent and every
sufficiently large target.
\end{proof}
\section*{Acknowledgments}

AI systems developed by OpenAI assisted with mathematical exploration,
proof development, and the preparation of this manuscript.

\end{document}